\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,enumitem,xcolor,fancyhdr}
\usepackage[left=1.09in,right=1.09in,top=1.00in,bottom=1.03in,headheight=15pt,headsep=17pt]{geometry}
\definecolor{ink}{rgb}{.05,.22,.31}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 pdfauthor={Alec Shelley, Charles F. Yang, Daniel M. Tartakovsky},
 pdftitle={Sharp ionization bounds for boron, carbon, oxygen and fluorine},bookmarksnumbered=true,bookmarksopen=true,
 bookmarksopenlevel=1]{hyperref}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\newcommand{\hexagon}[1]{\href{https://hexagonmath.org/#1}{Hexagon\kern.1em #1}}
\setlist[enumerate]{leftmargin=2em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.6em,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\Id}{\mathbf 1}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\sym}{\operatorname{sym}}
\newcommand{\ee}{\mathrm e}
\newcommand{\hh}{\mathcal H}
\newcommand{\vv}{\mathcal V}
\newcommand{\pp}{\mathcal P}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\cS}{\mathcal S}
\newcommand{\Eaff}{\operatorname{EA}}
\newcommand{\nc}{N_{\mathrm c}}
\begin{document}
\thispagestyle{plain}

\pdfbookmark[0]{Sharp ionization bounds for boron, carbon, oxygen and fluorine}{start}
\begin{center}
 {\LARGE\bfseries\color{ink} Sharp ionization bounds for\\[3pt]
 boron, carbon, oxygen and fluorine\par}
 \vspace{.55em}
 {\large Alec Shelley$^{1}$, Charles F.\ Yang$^{2}$, Daniel M.\ Tartakovsky$^{3}$\par}
 \vspace{.35em}
 {\small
  $^{1}$Department of Applied Physics, Stanford University\\
  $^{2}$Department of Physics, Stanford University\\
  $^{3}$Department of Energy Science and Engineering, Stanford University\par}
 \vspace{.3em}
 {\small\itshape 30 December 2026\par}
\end{center}

\begin{abstract}
How many electrons can a nucleus bind?
In the nonrelativistic Coulomb model, Lieb proved in 1984 that a
nucleus of charge $Z$ binds fewer than $2Z+1$ electrons.
We recently obtained the sharp bounds of two electrons for helium
and four for lithium. Here we provide a computer-assisted proof that
boron, carbon, oxygen and fluorine bind at most six, seven, nine and
ten electrons, respectively. This solves the ionization problem for
these elements.
\end{abstract}

\section{Introduction}\label{sec:problem}

The atomic ionization problem asks for the maximum number $\nc(Z)$
of electrons that a nucleus of charge $Z$ can bind
\cite{NamSurvey}, \cite[Problem~9]{Simon}.
Experimentally, no isolated atom is known to bind more than one
additional electron in a stable state~\cite{Andersen}.
The ionization conjecture asks for a bound $\nc(Z)\le Z+C$ with
$C$ independent of $Z$.

Lieb's bound $\nc(Z)<2Z+1$ \cite[Theorem~1]{Lieb} is sharp for
hydrogen~\cite{Bethe,Hylleraas}, but permits ten electrons for boron
and eighteen for fluorine. Later work established asymptotic
neutrality, $\nc(Z)/Z\to1$ as $Z\to\infty$~\cite{LSST,FS,SSS},
and improved the explicit bounds for finite $Z$
\cite[Theorem~1]{Nam}, \cite[Propositions~2.4 and~2.5]{HPS}.
When binding requires a strict decrease in energy, a recent
preprint of OpenAI \cite[Theorem~1.1]{OAI} gives a universal
bound on the excess charge. This still leaves the maximum for
an individual atom to be determined.

Shelley and Tartakovsky~\cite{ST} excluded the helium dianion.
Building on that work, we recently proved that helium binds exactly
two electrons and lithium exactly four~\cite{SYT}.
Hao Liang \cite[Theorem~1.1]{Liang} independently proved that the
three-electron helium ion has no ground state. His proof reduces
the problem to a one-dimensional variational inequality.
Here we prove that each of boron, carbon, oxygen and fluorine
binds exactly one additional electron.

We consider nonrelativistic electrons of spin $1/2$ and an infinitely
heavy point nucleus. In Hartree atomic units, let $x_i\in\R^3$ be the
position of electron $i$ relative to the nucleus. On the fermionic
space $\wedge^n\hh$, where $\hh=L^2(\R^3;\mathbb C^2)$, set
\[
 h=-\tfrac12\Delta-Z/|x|,\qquad w(x,y)=|x-y|^{-1},\qquad
 H_n=\sum_{i=1}^n h_i+\sum_{i<j}w_{ij},\qquad E_n=\inf\sigma(H_n).
\]
The form domain is the antisymmetric $H^1$ space. We suppress $Z$
in $H_n$ and $E_n$ and set $E_0=0$.
The Hunziker--van Winter--Zhislin theorem (HVZ) gives
$\sigma_{\rm ess}(H_n)=[E_{n-1},\infty)$ for $n\ge2$
\cite[Theorem~XIII.17]{RS}. Thus $E_n\le E_{n-1}$.

Strict binding means $E_n<E_{n-1}$. We count a ground state at
the detachment threshold as well. Thus $\nc(Z)$ is the largest
$n$ for which $E_n$ is an eigenvalue of $H_n$. Both conventions
give the same counts in Theorem~\ref{thm:main}. Write
$\Eaff(Z)=E_Z-E_{Z+1}$ for the electron affinity.

\begin{theorem}\label{thm:main}
Let $Z\in\{5,6,8,9\}$. Then
\[
 \nc(Z)=Z+1 .
\]
The $(Z+1)$-electron ion is strictly bound. For every $n\ge Z+2$,
$E_n=E_{Z+1}$ and $H_n$ has no eigenvalue at or below $E_{n-1}$.

The constants $U_0$ and $L$ in the table below satisfy
\begin{equation}\label{eq:main}
 E_{Z+1}<U_0<L\le E_Z .
\end{equation}
\begin{center}\normalfont
\begin{tabular}{@{}lccrrr@{}}
\toprule
Element & $Z$ & $\nc(Z)$ & $U_0$ & $L$ & $\Eaff(Z)$ exceeds\\
\midrule
Boron    &5& 6  & $-24.66075$ & $-24.65930$ & $0.00145$\\
Carbon   &6& 7  & $-37.8865$  & $-37.876$   & $0.0105$\\
Oxygen   &8& 9  & $-75.1111$  & $-75.103$   & $0.0081$\\
Fluorine &9& 10 & $-99.8500$  & $-99.8139$  & $0.0361$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\noindent The last column gives the lower bound $L-U_0$ on the electron
affinity. Energies are in hartrees and lengths in bohrs. We treat
decimals in inequalities as rational numbers. Appendix~\ref{app:errors}
states the arithmetic assumptions.

\medskip
\noindent\textbf{Prior work.}
Measurements show that all four atoms have positive electron affinities~\cite{AHH}.
Kendall, Dunning and Harrison~\cite{KDH} calculated these affinities
by configuration interaction. \mbox{Strasburger}~\cite{Strasburger}
recently obtained a sharper variational upper bound for the energy of the boron
anion. For beryllium and nitrogen, even the first extra electron is
not expected to bind~\cite{AHH,Curik}. FormalChem and Hu~\cite[Theorem~1.1]{Be}
proved that beryllium binds at most six electrons.

\medskip
\noindent
We chose boron, carbon, oxygen and fluorine because their electron
counts are small enough to make the matrix calculations feasible
and their measured affinities suggest a positive energy gap.

To prove that one extra electron binds, we need to determine the
sign of $E_Z-E_{Z+1}$. Upper bounds on both energies alone cannot
do this. As in our proof for lithium~\cite{SYT}, we compare a
variational upper bound $U_0$ for the ion with a lower bound $L$
for the neutral atom.

To rule out a second extra electron, it is not enough to show that
$E_{Z+2}=E_{Z+1}$. At certain critical nuclear charges, a
square-integrable ground state exists at the detachment
threshold~\cite[Theorem~1.1]{BFLSe}. We exclude a ground state for
each $n\ge Z+2$ without assuming that binding is monotone in $n$.

For the helium and lithium dianions we used a quadratic weight
in the removal argument of Lieb and Nam~\cite{Lieb,Nam,SYT}.
Here a quadratic weight excludes four or more excess electrons.
For two or three excess electrons we use a linear weight outside
a variable radius.

\medskip
\noindent
Section~\ref{sec:comp} derives Theorem~\ref{thm:main} from the energy
comparisons in Proposition~\ref{prop:tests} and the removal estimates
of Sections~\ref{sec:removal}--\ref{sec:many}.
Sections~\ref{sec:outside}--\ref{sec:exchange} reduce the lower
bounds to finite matrix inequalities. Section~\ref{sec:calculation}
explains how to reproduce the numerical checks. Appendices~\ref{app:geometry}
and~\ref{sec:nucleus} treat larger charges and the effects of
nuclear size and recoil.

\clearpage

\section{The energy comparisons}\label{sec:comp}

For the four atoms in Theorem~\ref{thm:main}, $U_0$ bounds the
energy of the singly negative ion from above. We include nitrogen
because the same argument excludes ten or more electrons for this
element. In nitrogen $U_0$ is an upper bound for the neutral atom,
so $E_8\le E_7<U_0$. In all five cases we use a slightly larger
number $U$ to allow for nuclear recoil in Appendix~\ref{sec:nucleus}.

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
 & Boron & Carbon & Nitrogen & Oxygen & Fluorine\\
\midrule
$U_0$ & $-24.66075$ & $-37.8865$ & $-54.5848$ & $-75.1111$ & $-99.8500$\\
$U$   & $-24.656$   & $-37.884$  & $-54.582$  & $-75.108$  & $-99.8466$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The other electrons}

To estimate the repulsion felt by one electron, we need to know
which orbitals the other electrons occupy. Single out electron
$i$ and call the remaining $m=n-1$ electrons the \emph{spectators}.

A primary shell $P$ consists of two radial $s$ orbitals and one
radial $p$ orbital, each with all its magnetic and spin labels.
Its dimension is ten. Put $Q=1-P$, and write $P_s$ for the
projection onto the four $s$ spin orbitals in $P$. We call the
orbitals in $Q$ virtual. For a one-electron operator $A$ write
$d\Gamma_m(A)=\sum_{i=1}^m A_i$. Let
\[
 N_Q=d\Gamma_m(Q),\qquad N_s=d\Gamma_m(P_s).
\]
Thus $N_Q$ counts the virtual electrons and $4-N_s$ counts the
vacant $s$ spin orbitals. The choice of $P$ may vary between
comparisons. We use the same $P$ for the energy of the spectators
and their repulsion of electron $i$.

For example, in fluorine the ten spectators can fill $P$ exactly.
Each vacancy then costs at least $0.0991$ in the lower bound
\begin{equation}\label{eq:f10preview}
 H_{10}\ge -99.947+0.0991\,N_Q .
\end{equation}
This is the fluorine case of \eqref{eq:tilt} below.

\begin{proposition}[Energy comparisons]\label{prop:tests}
There is a trial state of energy below $U_0$ with $Z+1$ electrons
in B, C, O and F and with $Z$ electrons in N. For B, C, O and F
the neutral Hamiltonian satisfies $H_Z\ge L$ with the values of
Theorem~\ref{thm:main}.

Each row satisfies \eqref{eq:tilt}. All rows except nitrogen
also satisfy \eqref{eq:boost}.
\begin{align}
 H_m&\ge U-\Delta+dN_Q+k(4-N_s),\label{eq:tilt}\\
 H_n+d\Gamma_n(g_n+\mathcal R_n)&\ge U .
 \label{eq:boost}
\end{align}
Here $g_n$ is the step potential in \eqref{eq:gF} or \eqref{eq:g}.
For eleven-electron fluorine $\mathcal R_n=0$.
In the other cases $\mathcal R_n$ is the nonnegative kinetic
energy form on an annulus defined in \eqref{eq:defR}.
\begin{center}\normalfont
\begin{tabular}{@{}lccrrr@{}}
\toprule
Element & $n$ & $m$ & $\Delta$ & $d$ & $k$\\
\midrule
Boron &7&6&0.125&0.078&0.032\\
Carbon & 8 & 7 & 0.118 & 0.081 & 0.047\\
       & 9 & 8 & 0.267 & 0.083 & 0\\
Nitrogen &9&8&0.174&0.108&0.056\\
Oxygen &10 & 9 & 0.177 & 0.115 & 0.062\\
       &11 &10 & 0.280 & 0.085 & 0\\
Fluorine &11 &10 & 0.1004 & 0.0991 & 0\\
\bottomrule
\end{tabular}
\end{center}
For $Z=5,7,9$ and $n=Z+3$ the perturbation depends on the
spectators. Put $r_i=|x_i|$ and let $\Pi_{i,j}$ project onto
exactly $j-1$ virtual spectators of electron $i$. With
$j_0=\max\{1,n-10\}$ and $g_j^{(Z)}$ from \eqref{eq:gj} we have
\begin{equation}\label{eq:twelve}
 H_n+\sum_{i=1}^n\sum_{j=j_0}^n g_j^{(Z)}(r_i)\Pi_{i,j}\ge U.
\end{equation}
\end{proposition}

The spectators occupy $n-j\le10$ primary spin orbitals.
Hence $\sum_{j=j_0}^n\Pi_{i,j}=I$, and each projection
commutes with $r_i$. Section~\ref{sec:calculation} specifies
the orbitals.

\subsection{From these comparisons to the sharp counts}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:tests}
and the removal estimates below]
The trial and neutral comparisons give \eqref{eq:main}.
By HVZ this proves strict binding at $Z+1$.
The inequality $E_{Z+1}<U$ holds also for nitrogen since
$E_8\le E_7$ there.

For each case with a section reference in the table below, write
\eqref{eq:boost} or \eqref{eq:twelve} as $H_n+\mathcal G\ge U$.
If $H_n$ has a normalized ground state $\Psi$, the indicated
section gives $\av{\Psi,\mathcal G\Psi}\le0$ for the same
perturbation. Taking the expectation in $\Psi$ gives the contradiction
\[
 U\le E_n+\av{\Psi,\mathcal G\Psi}\le E_n\le E_{Z+1}<U .
\]
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
 & $n=Z+2$ & $n=Z+3$\\
\midrule
Fluorine & \S\ref{sec:fluorine}, \eqref{eq:boost} & \S\ref{sec:three}, \eqref{eq:twelve}\\
Boron & \S\S\ref{sec:open}--\ref{sec:rsquare}, \eqref{eq:boost} & \S\ref{sec:three}, \eqref{eq:twelve}\\
Carbon and oxygen & \S\S\ref{sec:open}--\ref{sec:rsquare}, \eqref{eq:boost} & \S\S\ref{sec:open}--\ref{sec:rsquare}, \eqref{eq:boost}\\
Nitrogen & --- & \S\ref{sec:three}, \eqref{eq:twelve}\\
\bottomrule
\end{tabular}
\end{center}
For $n\ge Z+4$, Proposition~\ref{prop:highcounts} excludes a
ground state directly. At every excluded count, $E_n<E_{n-1}$
would make $E_n$ a discrete eigenvalue by HVZ. Hence
$E_n=E_{n-1}$ and no eigenvalue lies at or below this threshold.
Iterating gives $E_n=E_{Z+1}$ for the four atoms in the theorem
and $E_n=E_9$ for $n\ge10$ in nitrogen.
\end{proof}

For nine-electron nitrogen \eqref{eq:tilt} gives only a
constraint on the eight spectators. A companion note~\cite{Nfour}
excludes a nine-electron ground state for a fixed point nucleus
using a modified radial potential and a fourth virtual electron.
The eight-electron case remains open in our analysis.

\section{Repulsion and the tail of a bound electron}\label{sec:removal}

Fix $n=Z+2$ or $Z+3$. Throughout this section suppose
$H_n\Psi=E\Psi$ for a normalized ground state. We use both
$E\le E_{Z+1}<U$ and
\[
 H_m-E\ge0,\qquad m=n-1,
\]
on the spectators. The latter follows from HVZ and holds at
threshold. First we derive a radial inequality that still
contains the spectator coordinates. Then we use the energy of
the spectators to remove those coordinates from the estimate.

\subsection{A radial inequality without a decay assumption}

Let $r$ and $e$ denote the radius and direction of the selected
electron, and $y_1,\ldots,y_m$ the positions of the spectators.
In reduced radial coordinates set
\[
 u(r)=r\Psi(re,\ldots),\qquad W(r)=\norm{u(r)}^2,\qquad
 \int_0^\infty W(r)\dd r=1 .
\]
The norm integrates the direction $e$, all spectator variables
and every spin. By permutation symmetry $n W(r)\dd r$ is the
expected number of electrons in a spherical layer.

We test the equation with the weight $r q(r)$ on each electron.
Fix $b>0$. Let $q$ be bounded, nonnegative, nondecreasing and
zero below $b$. We use both steps and continuous piecewise smooth
functions. For a unit vector $e$ and $0\le x\le1$, put
\begin{equation}\label{eq:direction}
 V_x(y)=
 \begin{cases}
  |e-xy/b|^{-1},& |y|< b,\\
  1/2,& |y|\ge b ,
 \end{cases}
 \qquad x=b/r.
\end{equation}
This replacement for the repulsion distinguishes two situations.
If both electrons are outside the ball, share their repulsion.
For any two radii $r,t\ge b$,
\[
 \frac{r q(r)+t q(t)}{|r e-t e'|}
 \ge \frac{r q(r)+t q(t)}{r+t}
 \ge \frac{q(r)+q(t)}2 .
\]
If $t<b\le r$, only the outer electron carries weight and the
left side equals $q(r)V_{b/r}(te')$. Thus the inner electron
contributes its full directional potential.

Test the eigenvalue equation against $\sum_i r_i q(r_i)\Psi$.
Multiplying by $2/n$ and using the pair estimate and permutation
symmetry gives
\begin{align}
 0&\ge -\re\int_b^\infty r q(r)\av{u,u''}\dd r
 +\int_b^\infty q(r)\left(
 \frac{\norm{\nabla_{S^2}u}^2}{r}
 +2\av{u,L_b(r)u}\right)\dd r,\label{eq:weighted}\\
 L_b(r)&=r(H_m-E)+\sum_{a=1}^m V_{b/r}(y_a)-Z.\nonumber
\end{align}
For a step $q=\Id_{[s,\infty)}$, $s\ge b$, the boundary terms
of the radial integration by parts are important. Since
$W'=2\re\av{u,u'}$, the result is
\begin{equation}\label{eq:fluxstep}
 0\ge \tfrac{s}2 W'(s)-\tfrac12 W(s)
  +\int_s^\infty \left(r\norm{u'}^2+
     \frac{\norm{\nabla_{S^2}u}^2}{r}
     +2\av{u,L_b(r)u}\right)\dd r .
\end{equation}

\paragraph{Justification at threshold.}
The half-line starts at $b>0$. Coulomb eigenfunctions belong
to $H^2$. In particular $u,u',u''$ are square integrable on
$[b,\infty)$ with values in the remaining Hilbert space.
For finite $T$ we may multiply the strong equation by the
bounded weight $r q(r)\Id_{\{r\le T\}}$ and take the real part.
Integrate first up to $T>2b$ and choose $T\to\infty$ along a
sequence with $T(W(T)+\norm{u'(T)}^2)\to0$. Otherwise the
integral of $W+\norm{u'}^2$ would diverge logarithmically.
In the pair estimate we may discard the original nonnegative
terms of pairs crossing $T$. For a retained radius with a
partner beyond $T$ the claimed replacement is bounded by
$\norm q_\infty/2$. The resulting error tends to zero.
Interpret the integrals in \eqref{eq:weighted} after radial
integration by parts and lower bounds in the second term.
The missing kinetic flux tends to zero on the stated sequence.
All subsequent lower bounds are integrable, or have a
nonnegative part to which Fatou's lemma applies. In particular
no decay estimate enters \eqref{eq:weighted}.
The radial inequalities below use precisely these truncated
identities. In particular, taking a step in $q$ does not require
a discontinuous function to be an admissible form test.

\subsection{What an occupied orbital contributes}\label{sec:compress}

The estimate $V_x\ge1/2$ alone gives $m/2-Z$, which is negative
in our applications. On an occupied orbital concentrated well
inside the ball the contribution can be close to one. We need
a lower bound that survives interference with every orbital
outside the shell.
Choose $0<\beta<1/2$ and set
\[
 D(x)=P(V_x-\beta)^{-1}P\big|_P .
\]
For \eqref{eq:boost} use the shell of its spectator
bound \eqref{eq:tilt}. For \eqref{eq:twelve} use the shell
of that comparison. Completing a square gives
\begin{equation}\label{eq:charge}
 V_x\ge\beta+P D(x)^{-1}P.
\end{equation}
Indeed, for any vector $\phi$ in the form domain the form of $V_x-\beta$
dominates $2\re\av{z,P\phi}-\av{z,D(x)z}$ for every $z\in P$.
Maximizing over $z$ gives \eqref{eq:charge}.

For $|y|<b$ the inverse multiplier is $D_* /(1-\beta D_*)$ with
$D_*=|e-xy/b|\le2$. This is convex in $x$, since $D_*$ is convex
and $t/(1-\beta t)$ is convex and increasing. It is constant
in $x$ for $|y|\ge b$. Consequently for upper matrices
$D_0\ge D(0)$, $D_1\ge D(1)$,
\[
 D(x)^{-1}\ge \overline D(x)^{-1},\qquad \overline D(x)=(1-x)D_0+xD_1.
\]
The spectrum of $\overline D(x)$ is independent of $e$ by rotation.
We choose the polar axis along $e$ and work with five spatial
orbitals, each repeated twice for spin.

We will use the affine lower bound
\begin{equation}\label{eq:invline}
 \overline D(x)^{-1}\ge X+X^*-X^*\overline D(x)X
\end{equation}
for any matrix $X$. It follows by completing a square.

\subsection{Eleven electrons in fluorine}\label{sec:fluorine}

Take $R=b=6$, $\beta=0.49$ and the ten-electron shell from
\eqref{eq:f10preview}. Ten spectators can fill the shell
exactly. This identifies its number of vacancies with $N_Q$.

\begin{lemma}[Repulsion in fluorine]\label{lem:fluorine}
For $r\ge R$ the spectator operator satisfies
\begin{equation}\label{eq:G11}
 \sum_a V_{R/r}(y_a)-9
 \ge 0.842-0.5946\,d\Gamma_{10}(Q).
\end{equation}
\end{lemma}
\begin{proof}
In \eqref{eq:charge} replace $D(x)^{-1}$ by $\overline D(x)^{-1}$. On $p$
occupied primary orbitals the sum of these operators is at least
the sum of the $p$ smallest eigenvalues of $\overline D(x)^{-1}$, including
spin multiplicities. This follows by expanding in its eigenbasis.
With the endpoint matrices of Appendix~\ref{app:direction},
the program \code{annulus.py} checks
$D_0,D_1\ge I/0.5946$ and, on one spin copy,
\[
 10\beta-9+2\Tr(\overline D(x)^{-1})\ge0.842.
\]
For the trace we use a single matrix $X$ with dyadic entries
in \eqref{eq:invline} at both endpoints. The bound extends
to the full interval by linear interpolation. Each unoccupied spin orbital loses at most
$0.5946$ from the sum over the full shell. This proves
\eqref{eq:G11}.
\end{proof}

As $H_{10}-E\ge0$, the coefficient of this operator in
$L_R(r)$ can be reduced from $r$ to $6$. The two vacancy
terms then cancel exactly,
\begin{align*}
 L_R(r)&\ge 6(-99.947-E+0.0991 N_Q)+0.842-0.5946 N_Q\\
       &\ge 0.842-6(99.947-99.8466)=0.2396 .
\end{align*}
This positive constant is the gain from keeping track of
occupation. Use $\nu=0.239$ below.

\paragraph{From repulsion to a probability bound.}
Dropping the angular kinetic energy in \eqref{eq:fluxstep} gives
\[
 \int_s^\infty \big(r\norm{u'}^2+2\nu\norm u^2\big)\dd r
 + s\re\av{u(s),u'(s)}-\tfrac12\norm{u(s)}^2\le0 .
\]
Set $h_0=0.225$ and $\eta(r)=\sqrt{2\nu/r}+h_0/r$.
For $r\ge R$ we have
\[
 r\eta^2-(r\eta)'=2\nu+
 \frac{(2h_0-1/2)\sqrt{2\nu r}+h_0^2}{r}\le2\nu .
\]
Completing the square with $u'+\eta u$ gives a lower bound
$s\eta(s)W(s)$ on the integral. The boundary term at infinity
vanishes along the sequence used in \eqref{eq:fluxstep} since
$r\eta(r)=O(\sqrt r)$. Hence
\[
 W'(s)+(2\eta(s)-1/s)W(s)\le0.
\]
The positive solution of the equality is a multiple of
$a(r)=r^{1-2h_0}\exp(-\sqrt{32\nu r})$. Thus $W/a$ is
nonincreasing, including at zeros of $W$.

For the lower bound \eqref{eq:boost} we use the step potential
\begin{equation}\label{eq:gF}
 g_{11}(r)=-0.02\,\Id_{[6,12.5)}(r)+0.18\,\Id_{[12.5,\infty)}(r).
\end{equation}

Write $g=g_{11}$. The integral of $a$ above $12.5$ is less than
a tenth of its integral above $6$. To see this, change variables to
$z=\sqrt{32\nu r}$. With $p=2.1$ the tail integral is proportional
to $\int_z^\infty t^p e^{-t}\dd t$. After division by $z^p e^{-z}$
it lies between
\[
 1+\frac pz+\frac{p(p-1)}{z^2}
 \quad\text{and}\quad
 1+\frac pz+\frac{p(p-1)}{z^2}+\frac{p(p-1)(p-2)}{z^3}
\]
by integration by parts. Use the upper bound at $z=9.777$
for the numerator and the lower at $z=6.775$ for the denominator,
including the factors $z^p e^{-z}$. The routine \code{check_ratio}
checks the strict inequality with the Taylor polynomial of
degree $31$ as a lower bound for $e^{9.777-6.775}$.
Hence $\int_R^\infty ga\dd r\le0$. Since $W/a$ is nonincreasing,
$gW\le ga\,W(12.5)/a(12.5)$ on both sides of the sign change.
Let $M(t)=11\int_t^\infty W(r)\dd r$ be the expected number of
electrons at distance at least $t$ from the nucleus. Integrating
and summing over the eleven electrons gives
\begin{equation}\label{eq:Fmass}
 \av{\Psi,d\Gamma_{11}(g)\Psi}
   =0.20 M(12.5)-0.02 M(6)\le0 .
\end{equation}
Thus $M(12.5)\le M(6)/10$. Taking the expectation in
\eqref{eq:boost} now gives the contradiction
\[
 -99.8466\le E_{11}\le E_{10}<-99.8500 .
\]

\section{Vacancies and the kinetic energy in an annulus}\label{sec:vacancies}
\subsection{When the spectators need not fill the shell}\label{sec:open}

Consider carbon with eight electrons. Even if all seven
spectators lie in $P$, three of the ten spin orbitals are
unoccupied. The estimate
\[
 H_7\ge U-0.118+0.081N_Q+0.047(4-N_s)
\]
distinguishes a vacant $s$ orbital from a vacant $p$ orbital.
There is a second difference from fluorine. We retain part
of the kinetic energy when completing the radial square.
This gives a stronger constraint on the possible ground state
than a bound on its probability alone.

For the rows of \eqref{eq:tilt} with $Z<9$ take
\begin{equation}\label{eq:g}
 g_n(r)=\begin{cases}
 0,&r<R,\\
 -q_0,&R\le r<S,\\
 p_0,&r\ge S .
 \end{cases}
\end{equation}
The radii and the two weights are given below. We also give the
end $T$ of the mesh used for $b$ and the last radius $T'$ used
to complete a square. Radii are in bohrs.
\begin{center}
\begin{tabular}{@{}lcrrrrrr@{}}
\toprule
Element &$n$& $R$ & $S$ & $q_0$ & $p_0$ & $T$ & $T'$\\
\midrule
Boron &7&9.2&20.2&0.012&0.121&30&65\\
Carbon &8 &7.5&15.9&0.015&0.151&25&55\\
       &9 &8&16.9&0.015&0.151&25&55\\
Nitrogen &9&6&15.9&0.020&0.175&24&54\\
Oxygen &10&5.55&13.65&0.024&0.192&22.05&45.05\\
       &11&6.25&13.65&0.024&0.192&22.05&44.15\\
\bottomrule
\end{tabular}
\end{center}
Our goal is
\begin{equation}\label{eq:goalflux}
 \av{\Psi,d\Gamma_n(g_n+\mathcal R_n)\Psi}\le0 .
\end{equation}
Since $\mathcal R_n\ge0$, this bounds the probability beyond
$S$ by $q_0/(q_0+p_0)$ times the probability beyond $R$.
The extra term in \eqref{eq:goalflux} also limits the radial
and angular derivatives of the state between $R$ and $T$.

\begin{lemma}[Cost of vacancies]\label{lem:direction}
Assume the spectator inequality \eqref{eq:tilt} with $d>0$,
$k\ge0$ and $E<U$. Use the associated primary shell to define
the matrices of Section~\ref{sec:compress}.
Let $a\in[0,bd]$ and suppose that a Hermitian spatial
matrix $F$ on $P$ satisfies, at $x=b/r$,
\[
 F\le \overline D(x)^{-1},\qquad
 F\le a(I+(k/d)P_s).
\]
Then
\begin{equation}\label{eq:pay}
 L_b(r)\ge m\beta-Z+2\Tr F-(10-m+\Delta/d)a .
\end{equation}
\end{lemma}
\begin{proof}
Lift the spatial matrix $F$ to both spins. On the full shell
the sum of its eigenvalues is $2\Tr F$. To estimate the loss on
unoccupied orbitals use
\[
 d\Gamma_m(PFP)\ge
 2\Tr F-a\big(10-m+N_Q+(k/d)(4-N_s)\big).
\]
More precisely, the difference of the two sides is the full
spin trace of the positive matrix $a(I+(k/d)P_s)-F$ minus its
occupation sum. That difference is nonnegative by the exclusion
principle. Since $H_m-E\ge0$ and $r\ge a/d$, we may replace
$r$ by $a/d$ in the first term of $L_b(r)$. Now \eqref{eq:tilt}
and $E<U$ cancel both occupation terms. Apply \eqref{eq:charge}
to get \eqref{eq:pay}.
\end{proof}
The term $10-m$ in \eqref{eq:pay} counts the vacancies left
even when $N_Q=0$. The contribution from additional vacancies
has been absorbed by the energy of the spectators.

We apply the lemma with $b=b_i=R+i/10$, $0\le i\le J$, where
$b_J=T$. At each $b_i$, the script \code{flux.py} gives
rational $v_0\ge v_1$ with $v_0>0$ such that
\begin{equation}\label{eq:affine}
 L_{b_i}(r)\ge \nu_i(r):=v_0+(v_1-v_0)b_i/r,\qquad r\ge b_i .
\end{equation}
The values $v_0,v_1$ may change with $i$. In these and the
subsequent checks, dyadic numbers are integers divided by
powers of two. Split $0\le x\le1$ into eighths. On
each eighth use one dyadic $X$ in \eqref{eq:invline}. At each
endpoint take $F$ equal to the right side of \eqref{eq:invline}
for $m=9$. In all other cases choose
$F=a(I+(k/d)P_s)-YY^*$ with a dyadic matrix $Y$.
Verify the two matrix comparisons, $0\le a\le b_i d$ and the
lower bound on \eqref{eq:pay}. For $m=9$ the positivity tests
reduce to two scalar entries and a $3$ by $3$ block checked by
principal minors. The other cases use a Gram matrix with a
rational bound on the residual. Interpolate $F,a$ linearly to
cover the entire eighth.
Appendix~\ref{app:direction} gives the choices of $\beta$
and the endpoint integrals for the directional potential.

\subsection{The radial differential inequality}

We first specify what a radial square must accomplish.
For each $b_i$ choose a continuous piecewise linear function
$p_i$ on $[b_i,\infty)$ satisfying
\begin{equation}\label{eq:riccati}
 p_i^2-rp_i'\le 2r\nu_i(r).
\end{equation}
If $\nu_i$ were constant, this would be the inequality used
for $p_i=r\eta$ in fluorine. The form in \eqref{eq:affine}
makes $2r\nu_i(r)$ affine in $r$.
Use a mesh of step $1/10$ up to $T'$. After the last knot take $p_i$ constant. The script
works backwards, choosing a terminal value by a square root
rounded down and a value at each previous knot for which both
endpoint inequalities hold. These rational checks suffice since
the left side minus the right side is convex in each cell, and
the right side increases beyond the last knot.

Complete a square in \eqref{eq:fluxstep} with
$u'+p_i u/r$. The mixed term integrates to
$-p_i(s)W(s)-\int_s^\infty p_i'W\dd r$ since $p_i$ is bounded
and $W$ tends to zero. Equations \eqref{eq:affine}
and~\eqref{eq:riccati} give, for $s\ge b_i$,
\begin{align}
 W'(s)+\frac{2p_i(s)-1}{s}W(s)
 &\le-\frac{2}{s}\int_s^\infty A_i(r)\dd r,\label{eq:drift}\\
 A_i(r)&=r\norm{u'(r)+p_i(r)u(r)/r}^2+
             \frac{\norm{\nabla_{S^2}u(r)}^2}{r} .\nonumber
\end{align}
In particular $Y=\inf_{r\ge T}p_J(r)>1$ by the program's knot
test, so $s^{2Y-1}W(s)$ is nonincreasing on $s\ge T$. Thus
\begin{equation}\label{eq:tailprob}
 \int_T^\infty W(s)\dd s\le \frac{T W(T)}{2Y-2}.
\end{equation}

\subsection{Choosing the weight to produce the desired potential}

To obtain $g_n$ after integration by parts in \eqref{eq:drift},
we need the adjoint of the first-order operator on the left.
In each cell $I_i=[b_i,b_{i+1}]$, $0\le i<J$, take
$\lambda_i$ to be the smaller endpoint value of
$(2p_i(s)-1)/s$. This is its minimum there. Define the continuous
function $B$ by
\[
 B(R)=0,\qquad B'=\lambda_i B-g_n\quad\text{on }I_i.
\]
The endpoint tests give
\begin{equation}\label{eq:envelope}
 B(s)\ge0\quad (R\le s\le T),\qquad
 B(T)\ge\frac{p_0 T}{2Y-2}.
\end{equation}
These bounds imply
\[
 (BW)'(s)\le -g_n(s)W(s)
   -\frac{2B(s)}s\int_s^\infty A_i(r)\dd r\qquad(s\in I_i)
\]
almost everywhere. The boundary value $B(T)W(T)$ dominates
$p_0\int_T^\infty W$ by \eqref{eq:tailprob}. Thus
\begin{equation}\label{eq:integral}
 \int_R^\infty g_n W\dd r+
 \sum_{i=0}^{J-1}\int_{I_i}\frac{2B(s)}s
       \int_s^\infty A_i(r)\dd r\,\dd s\le0.
\end{equation}

\paragraph{Verification of \eqref{eq:envelope}.}
Since the coefficients in the equation for $B$ are constant on
each cell, the sign of $B'$ is constant there.
The endpoint recursion is
\[
 B(b_{i+1})=B(b_i)+\frac{\lambda_i B(b_i)-g_n(b_i)}{10}
 \sum_{j=0}^\infty\frac{(\lambda_i/10)^j}{(j+1)!}.
\]
This expression increases with its input $B(b_i)$. For
$z=\lambda_i/10\in(-1/4,1/4)$ keep $j=0,\ldots,9$ and bound the
remainder between zero and $2z^{10}/11!$. For negative $z$ this
follows from the alternating series estimate. Use the endpoint giving
a lower bound and round the output down to a multiple of $2^{-70}$.

\subsection{The term retained from the square}\label{sec:rsquare}

The double integral in \eqref{eq:integral} gives the extra
kinetic energy in the perturbation. To write it as a single
one-electron form, exchange the integrals and use positivity.
For $r\in I_j$, $2\le j<J$, retain only the inner contributions
from whole earlier cells $I_i$, $i<j$. Use
\[
 0\le \eta_i\le\frac{2\min\{B(b_i),B(b_{i+1})\}}{10 b_{i+1}}
    \le\int_{I_i}\frac{2B(s)}s\dd s .
\]
The program takes the middle expression with the endpoint lower
bounds just described and rounds it down in units of $2^{-60}$.
Put
\[
 J_j=\sum_{i<j}\eta_i>0,\qquad P_j(r)=\frac1{J_j}\sum_{i<j}\eta_i p_i(r).
\]
Each $P_j$ is affine on $I_j$. Define $\mathcal R_n$ in reduced
radial coordinates, with the angular and spin labels included,
by
\begin{equation}\label{eq:defR}
 \mathcal R_n[u]=\sum_{j=2}^{J-1}J_j\int_{I_j}
 \left(r\norm{u'+P_j(r)u/r}^2+
          \frac{\norm{\nabla_{S^2}u}^2}{r}\right)\dd r .
\end{equation}
This form is continuous on the original one-electron form domain
because its support stays in a compact annulus. Convexity of the
squared norm gives $\int g_n W\dd r+\mathcal R_n[u]\le0$ from
\eqref{eq:integral}, with the form integrated over all spectators.
Summing over the selected label proves \eqref{eq:goalflux}.
For the nitrogen row this is a necessary condition only.

\subsection{Three excess electrons in boron, nitrogen and fluorine}\label{sec:three}

For these three tests it is useful to keep a different radial
potential for each possible number of virtual spectators.
Use one cutoff $b=R$ in \eqref{eq:charge} and the primary shell
from \eqref{eq:twelve}. The last column sets the size of the
radial multiplier.
\begin{center}
\begin{tabular}{@{}lcrrr@{}}
\toprule
Element & $n$ & $R$ & $\beta$ & $\lambda$\\
\midrule
Boron &8&9.9&0.486&0.165\\
Nitrogen &10&7.5&0.490&0.172\\
Fluorine &12&6&0.490&0.145\\
\bottomrule
\end{tabular}
\end{center}
On the spectators of electron $i$, for $r\ge R$ we have
\begin{equation}\label{eq:G12}
 \sum_a V_{R/r}(y_a)-Z
 \ge \sum_{j=j_0}^n\nu_j(r)\Pi_{i,j}.
\end{equation}
Appendix~\ref{app:direction} tabulates the step functions
$\nu_j$. To see how occupation enters, the range of $\Pi_{i,j}$
has $p=n-j$ primary spectators. After applying \eqref{eq:charge},
the primary contribution is at least the sum of the $p$ smallest
eigenvalues of $\overline D(x)^{-1}$ with both spin copies, by the
Pauli principle. This step does not require the original
repulsion to commute with the projections.

For \eqref{eq:G12} put $p=n-j$. For $p=0$ the bound is
$(n-1)\beta-Z$. For $1\le p\le n-j_0$, the routine
\code{check_gains} in \code{profiles.py} or, for fluorine,
\code{twelve.py} subdivides the $x$ interval into hundredths
and chooses a common $X$
in \eqref{eq:invline} for each subinterval. At each endpoint
the program verifies that the affine lower bound on a spin
copy is at least $cI-YY^*$ for a dyadic scalar $c$ and matrix
$Y$. Thus the sum in question is at least $pc-2\Tr(YY^*)$.
The minimum of the trace of an affine matrix over rank $p$
projections is concave in $x$. Hence both endpoint bounds
extend to the interval.

Here we may discard $r(H_{n-1}-E)\ge0$ in \eqref{eq:weighted}.
The occupation information in \eqref{eq:G12} remains useful.
With $\lambda$ from the table put
\[
 q(r)=\lambda\min\{1,(r-R)_+/R\}^2,\qquad v=\sqrt q\,u .
\]
The radial kinetic term of \eqref{eq:weighted} becomes
\[
 \int_R^\infty
 \left(r\norm{v'}^2-r|(\sqrt q)'|^2\norm u^2-\tfrac12 q'\norm u^2\right)
 \dd r .
\]
The last term comes from differentiating the factor $r$.
Since $v(R)=0$, Cauchy--Schwarz gives
\[
 \int_R^{2R}\frac{q'}2\norm u^2\dd r
 =\int_R^{2R}\frac{\norm v^2}{r-R}\dd r
 \le R\int_R^{2R}\norm{v'}^2\dd r
 \le\int_R^{2R}r\norm{v'}^2\dd r .
\]
Therefore the remaining lower bound in the integrand is the
sum over occupations of
$2q(r)\nu_j(r)-r|(\sqrt q)'|^2$ times the corresponding
projected squared norm. Dividing the inequality by two gives
the required nonpositive expectation in \eqref{eq:twelve} for
\begin{equation}\label{eq:gj}
 g_j^{(Z)}(r)=
 \begin{cases}
 0,&r<R,\\
 \lambda\big((r-R)^2\nu_j(r)-r/2\big)/R^2,&R\le r<2R,\\
 \lambda\nu_j(2R),&r\ge2R .
 \end{cases}
\end{equation}
Some of these functions are negative even at large radius.
The lower bound in \eqref{eq:twelve} must take account of the
cost of leaving primary orbitals unoccupied in precisely those
sectors.

\section{Excluding four or more extra electrons}\label{sec:many}

A large excess allows us to dispense with orbital data.
We use the geometry of the electron positions and the
kinetic energy required by antisymmetry.
\begin{proposition}\label{prop:highcounts}
If $1\le Z\le9$ is real and $n\ge Z+4$, then $H_n$ has
no normalized ground state, including at threshold.
\end{proposition}

First take integer $Z$ and assume there is such a state $\Psi$. Let $T$ and $W$ be its
mean kinetic energy and repulsion. Write $r_i=|x_i|$,
$d_{ij}=|x_i-x_j|$ and
\[
 S=\sum_i r_i,\qquad V=\sum_{i<j}\frac{r_i^2+r_j^2}{d_{ij}} .
\]
A quadratic weight in the removal argument \cite[Section 2]{Nam},
\cite{SYT} gives, for $u=\chi_R\Psi$,
\begin{equation}\label{eq:quad}
 \frac12\sum_i\|r_i\nabla_i u\|^2+
 \int(V-ZS-\tfrac32 n)|u|^2\le o(1).
\end{equation}
Here $\chi_R$ is a smooth radial cutoff in configuration space,
one inside radius $R$ and zero outside $2R$, with gradient
$O(R^{-1})$. Test the eigenvalue equation against
$\chi_R^2\sum_i r_i^2\Psi$ and integrate by parts. For the $i$th
term the other electrons have energy at least $E_{n-1}\ge E_n$
on $r_i u$. Derivatives of the cutoff leave an error bounded by
a constant times the probability of its transition region.
This needs no moment assumption.

\subsection{The geometric estimate}

The pointwise estimate we need is
\begin{equation}\label{eq:manygeo}
 V-ZS\ge \delta S,\qquad
 \delta=0.822816(n-1)-0.872481-Z .
\end{equation}
In particular $\delta=0.001311$ at $n=13$, $Z=9$.
The estimate holds for every configuration. Its proof uses a
polynomial lower bound on each pair interaction, chosen so that
the angular terms give a positive semidefinite kernel in the
directions and the logarithms of the radii. On omitting the
diagonal of this kernel we lose $0.872481 S$. The details
and the polynomial checks are in Appendix~\ref{app:geometry}.

There are two ways to use the small positive remainder
$\delta S$. First, \eqref{eq:quad} bounds the mean total radius,
which in turn forces a minimum Coulomb repulsion. For the last
four cases we need the additional kinetic energy of the occupied
radial states.
\subsection{The energy comparison}

Let $D_n$ be the sum of $1/(2k^2)$ over the first $n$ hydrogenic
spin orbitals, with $2k^2$ states of principal quantum number $k$
\cite[Theorem~10.9]{Teschl}.
Then $D_n\le(n+26)/18$, the affine bound through $D_{10}=2$.
Minimizing the expectation under dilations gives
$2T+W=Z\av{\sum_i 1/r_i}$ and $T=-E_n$. At any auxiliary
charge $a>0$, hydrogenic filling gives
$T-a\av{\sum_i1/r_i}\ge-a^2D_n$.
Optimizing in $a$ bounds the attraction by
$\av{\sum_i1/r_i}\le2\sqrt{D_nT}$. Hence
\begin{equation}\label{eq:manyW}
 T\le Z^2D_n,\qquad
 W\le 2\sqrt T(Z\sqrt{D_n}-\sqrt T)\le Z^2D_n/2.
\end{equation}
By \eqref{eq:quad}, $\|r_i\nabla_i u\|^2\ge(9/4)\|u\|^2$
and Fatou's lemma, $\delta\av S\le 3n/8$ when $\delta>0$.
Since $\sum_{i<j}d_{ij}\le(n-1)S$, Cauchy--Schwarz gives
\[
 W\ge\frac{\binom n2^2}{(n-1)\av S}
 \ge \tfrac23 n(n-1)\delta.
\]
This exceeds $Z^2(n+26)/36$ at $n=Z+5$ for $1\le Z\le9$ and
at $n=Z+4$ for $1\le Z\le5$, by substitution. The ratio only
increases with $n$.

\subsection{The logarithmic radius}

It remains to handle $n=Z+4$ with $6\le Z\le9$. Add $1/500$
of the ordinary kinetic energy to \eqref{eq:quad}. By Hardy's
inequality this adds the potential $1/(4000r^2)$ per electron
as a lower bound. Its total cost is $T/500+o(1)$. In the
unitary coordinate $y=\log r$ multiply each radial wave function
by $r^{3/2}$. The weighted kinetic operator in \eqref{eq:quad}
becomes $-\partial_y^2/2+9/8-\Delta_{S^2}/2$. Thus the sum of the
first $n$ spin-inclusive spectral values of
\[
 A=-\tfrac12\partial_y^2-\tfrac12\Delta_{S^2}
         +\frac1{4000r^2}+\delta r,\qquad r=\exp y,
\]
is at most $3n/8+Z^2(n+26)/9000$. Indeed, apply the fermionic
variational principle to $u$ and send $R$ to infinity.

Place Neumann boundaries at $r=1/64$ and $r=b$. Take $(b,L)=(6,6)$
for $Z\le8$ and $(800,11)$ for $Z=9$. The potential is at least
one on the two exterior intervals. The central interval has length
$\log(64b)<L$ in $y$. Dropping its potential gives levels bounded
below by $9.8m^2/(2L^2)+\ell(\ell+1)/2$, $m,\ell=0,1,\ldots$,
with multiplicity $2(2\ell+1)$. Only $\ell=0$ contributes below
one. The sums of the first $n$ levels are therefore at least
$193/36,229/36,265/36,657/121$ for $Z=6,7,8,9$ respectively.
Each exceeds the upper bound just obtained. This proves
Proposition~\ref{prop:highcounts}.

The same proof gives the exclusion whenever $1\le Z\le9$
is real and $n\ge Z+4$. Indeed for each fixed $n$ the numerical
inequalities used above are weakest at the largest such charge,
$\min\{9,n-4\}$, which is an integer.

For larger charges the same logarithmic coordinate converts
a purely geometric bound into an electron count with an
exponentially small error. We give the general statement and
additional examples in Appendix~\ref{sec:anyz}.

\section{A lower bound on the full electron space}\label{sec:outside}

An upper bound allows us to restrict the wave function to any
finite space. For a lower bound, a vector may have components
in every omitted orbital. Even a lower bound on the entire
omitted space taken separately would leave the interaction
between the two spaces uncontrolled.

We treat all the lower bounds in Proposition~\ref{prop:tests}
by the same reduction. We keep finitely many orbitals, estimate
the one-electron terms on the full space and recover part of the
repulsion from every pair involving an omitted orbital. Once
these estimates are combined, only the \emph{number} of electrons
in omitted orbitals is needed.

\subsection{Which electrons are counted?}

Choose a finite space $A$ containing the primary shell $P$.
We use the same symbols for subspaces and their orthogonal
projections, and extend operators by zero on complements. Write
\[
 \hh=\underbrace{P\oplus V}_{A}\oplus B,\qquad Q=V\oplus B.
\]
Thus $P$ contains the ten primary spin orbitals, $V$ the
retained virtual orbitals and $B$ all omitted orbitals.
The dimension of $A$ is 364, 372 or 384, depending on the
test. All finite-rank projections used here preserve the form
domain. Operator inequalities are quadratic form inequalities.

We now use $n$ for the number of electrons on the left of an
energy comparison. The label of a comparison includes the
element and whether the bound refers to \eqref{eq:tilt},
\eqref{eq:boost} or \eqref{eq:twelve}. For each comparison
we aim to prove
\begin{equation}\label{eq:common}
 \sum_i(\tilde h_{j,i}-\delta Q_i)+\sum_{i<l}w_{il}\ge E_* .
\end{equation}
Here $\tilde h_{j,i}$ denotes $\tilde h_j$ acting on electron $i$.
To obtain the first row below, move both occupation operators
in \eqref{eq:tilt} to the left.
\[
\begin{array}{c|ccc}
 & \tilde h_j & \delta & E_* \\ \hline
 \eqref{eq:tilt} & h+kP_s & d & U-\Delta+4k\\
 \eqref{eq:boost} & h+g_n+\mathcal R_n & 0 & U\\
 \eqref{eq:twelve} & h+g_j^{(Z)}&0&U\\
 Z=n=5 & h & 0 & L .
\end{array}
\]
The last line treats neutral boron directly. For the other
neutral atoms we give a deduction at the end of this section.
Each comparison uses a single fixed shell. There can be two
different choices of orbitals at the same electron count.

The index $j$ permits one- and two-electron estimates to
depend on the number of virtual spectators. A single rule
applies throughout,
\begin{center}
\begin{tabular}{@{}lcc@{}}
\toprule
Term & Labels acted on & Virtual electrons among all other labels\\
\midrule
One-electron & 1 & $j-1$\\
Two-electron & 2 & $j-2$\\
\bottomrule
\end{tabular}
\end{center}
In both cases multiply by the spectator projection and sum
over all its possible values. The convention is unambiguous
even for terms that change the number of virtual electrons.
The operators on the selected labels commute with the
spectator projections.

For \eqref{eq:twelve} this rule gives $\Pi_{i,j}$ directly.
For fluorine the one-body choice $j=1$ is absent there since eleven electrons
cannot fit in $P$. Where data with this index are needed for an
empty component of a pair formula, we copy those for $j=2$.
For example, three virtual electrons in total give index $3$
for a pair of virtual electrons, $4$ for a mixed pair and $5$
for a primary pair. Only the spectators need a definite occupation.

\subsection{Assigning part of the kinetic energy to pairs}

Fix $c_j\in\R$. We seek a matrix $u_j$ on $A$, bounded
operators $M_j,\widehat M_j$ on $B$ and two nonnegative
one-electron forms $L_{j,1},L_{j,2}$ annihilating $P$ such that
\begin{equation}\label{eq:h}
 \tilde h_j\ge u_j-c_j B-(n-j)M_j-(j-1)\widehat M_j+L_{j,1}+L_{j,2}.
\end{equation}
An electron in $B$ has $n-j$ primary partners and $j-1$
virtual partners. We have subtracted $M_j$ for each primary
partner and $\widehat M_j$ for each virtual partner. We
will recover these contributions from the corresponding
pairs, up to explicit errors.

For this purpose distribute each $L_{j,a}$ among the partners.
The two forms allow different distributions for low and high
radial components. Appendix~\ref{sec:radial} constructs them.
For each $a$ choose $0\le t_{j,a}\le1$, with $t_{1,a}=0$ and
$t_{n,a}=1$. For $2\le j\le n$ put
\begin{equation}\label{eq:alpha}
 \alpha_{j,a}=\frac{1-t_{j-1,a}}{n+1-j},\qquad
 \beta_{j,a}=\frac{t_{j,a}}{j-1}.
\end{equation}
Let $\cS(X\otimes Y)=X\otimes Y+Y\otimes X$ and set
\[
 \mathcal L_j=\sum_{a=1}^2\cS\big(
 \alpha_{j,a}L_{j-1,a}\otimes P+\beta_{j,a}L_{j,a}\otimes Q\big).
\]
Here $\cS$ acts linearly. The pair sum of $\mathcal L_j$ is the
one-body sum of the two $L_{j,a}$. Indeed, on the support of
$L_{v,a}$ there are $v$ virtual electrons in total, since it
annihilates $P$. Its $n-v$ primary partners receive a fraction
$1-t_{v,a}$ in total and its $v-1$ virtual partners a fraction
$t_{v,a}$. At the endpoints the absent group receives zero.

\subsection{What must be recovered from a pair?}

Let $S_j$ act diagonally with respect to the allocation
of both electrons to $P,V,B$, and vanish on $A\otimes A$.
We need Hermitian $W_j$ supported on $\wedge^2 A$ satisfying
\begin{equation}\label{eq:w}
 \sum_{\rm pairs}(w+\mathcal L_j)\ge
 \sum_{\rm pairs}(W_j+S_j).
\end{equation}
The spectator projections are included. We prove this on each
antisymmetric pair separately, except in the eleven-electron
test for fluorine at $j=3$. There we will use antisymmetry with
the single virtual spectator as well.
For each $j$ let $D_j^V$ be a matrix on $V$ and $b_j^B$ a
number such that $S_j$ satisfies
\begin{align}
 (S_j)_{PB}&=P\otimes M_{j-1},\notag\\
 (S_j)_{VB}&\ge V\otimes\widehat M_j-D_j^V\otimes B,
       \label{eq:screen}\\
 (S_j)_{BB}&\ge B\otimes\widehat M_j+
        \widehat M_j\otimes B-2b_j^B B\otimes B.\notag
\end{align}
The first two lines stand also for their transposes under
exchange. These are inequalities on ordered coordinates.

\subsection{Counting the remaining costs}

In the rest of this section and the two that follow, $r$ counts
electrons in $B$, and $k$ counts electrons in $V$. We no longer
use $r$ for a radial variable or $k$ for the energy of an $s$
vacancy in \eqref{eq:tilt}. There are $s=n-r$ retained electrons.
For their one- and two-body terms count all $r$ omitted electrons
as virtual spectators. The remaining costs act diagonally in
the total virtual occupation $j=r+k$. Put
\begin{equation}\label{eq:debit}
 D_{r,j}=r\big(c_j+\delta+(r-1)b_j^B\big),\qquad
 T_{r,j}=\delta V+rD_j^V .
\end{equation}
Use $D_{0,j}=0$ and omit terms on absent spaces.

\begin{proposition}[Reduction to the retained space]\label{prop:outside}
Assume \eqref{eq:h}, \eqref{eq:w} and \eqref{eq:screen} with the
allocation \eqref{eq:alpha}. For each $0\le r\le n$
on $\wedge^s A$ consider the test
\begin{equation}\label{eq:finite}
 \sum_{\rm retained}u_j+
 \sum_{\rm retained\ pairs}W_j
 -\left(E_*+D_{r,j}+\sum_{\rm retained}T_{r,j}\right)\ \ge\ 0 .
\end{equation}
Use the spectator rules in the first two sums. Inside the
parentheses the index is the \emph{total} virtual occupation
$j=r+k$. If these tests hold for all $r$, \eqref{eq:common} follows. At $s=0$ the only test is
$0\ge E_*+D_{n,n}$.
\end{proposition}

\begin{proof}
After combining \eqref{eq:h} and \eqref{eq:w}, the lower
operator preserves $r$. On
$\wedge^s A\otimes\wedge^r B$ all terms involving $B$ also
preserve $k$. Work just in these terms at fixed $j=r+k$.
Each electron
in $B$ carries $-c_j-\delta$ and has $n-j$ primary partners.
Their contributions in \eqref{eq:screen} return exactly
$(n-j)M_j$. Each of the $j-1$ virtual partners returns
$\widehat M_j$ at a cost of $D_j^V$ on that partner if it
lies in $V$, or $b_j^B$ per ordered pair if it lies in $B$.
Summing these costs and including $-\delta V$ gives
\eqref{eq:debit}. The retained terms can still change $k$.
The resulting operator is bounded below by the left side
of \eqref{eq:finite} tensored with the identity on $\wedge^r B$.
\end{proof}

For example, with just one omitted electron the scalar cost
is $c_j+\delta$ and the cost on each retained virtual
orbital is $\delta V+D_j^V$. Dropping repulsion involving $B$ would leave a
negative contribution from every one of the $n-1$ partners. The pair estimate in Appendix~\ref{sec:dual}
ensures that the two costs control the full operator,
including transitions into and out of that space.

\subsection{The neutral atom from the same pair estimates}

To deduce a neutral lower bound from a calculation for the
anion we must allow for one missing partner. We need only
a scalar bound $\widehat M_j\le f_j(\omega_j) B$.
Here $\omega_j$ is a positive cap on $M_j$ and $f_j$ is the
nondecreasing function in Appendix~\ref{sec:radial}.
For carbon and oxygen let $n=Z+1$ and apply the inequalities
of the $n$-electron comparison \eqref{eq:tilt} to $Z$ electrons
by including one extra virtual spectator in every count.
For a virtual electron one virtual partner is now missing, so
a nonnegative fraction of $L_{j,a}$ is unassigned and may be
discarded. Primary partners are counted exactly. For a label
in $B$ we must allow for one missing contribution $\widehat M_j$,
which is at most $f_j(\omega_j)B$. Thus the finite tests apply
with $1\le r\le n$ counting the extra spectator, $s=n-r$,
$j=r+k$, $E_*=L$ from \eqref{eq:main} and
\[
 D_{r,j}=(r-1)\big(c_j+(r-2)b_j^B+f_j(\omega_j)\big),\qquad
 T_{r,j}=(r-1)D_j^V .
\]
Here $r-1$ is the actual number of omitted electrons. Omit
the shift by $P_s$ from the one-body matrix and the term
$-\delta Q$. The $k$ in $j=r+k$ always counts labels in $V$.

For fluorine even the final finite comparisons can be reused.
The ten-electron calculation has $f_j(x)=x$, $b_j^B=\omega_j$,
$c_j\ge0.034$, $\delta=0.0991$ and $D_j^V\ge0$
by the linear construction in Appendix~\ref{sec:dual}.
With one missing partner the cost on $V$ decreases and the
scalar costs differ by
\[
 r(c_j+\delta+(r-1)\omega_j)
 -(r-1)(c_j+(r-1)\omega_j)
 =c_j+r\delta+(r-1)\omega_j\ge0.1331 .
\]
Thus \eqref{eq:finite} from \eqref{eq:tilt} with $r\ge1$
gives $H_9\ge-99.947+0.1331=-99.8139$, the lower bound in
Theorem~\ref{thm:main}.

\section{A finite test with two explicit virtual electrons}\label{sec:schur}

The finite space in Proposition~\ref{prop:outside} can still
be very large. For ten electrons in 364 spin orbitals the
unrestricted determinant count is $\binom{364}{10}$. The
method below never requires a matrix on all these determinants.

A two-electron term can change the virtual occupation by at
most two. We therefore eliminate the sectors in descending
order of that occupation. The main point is to expose just
two virtual electrons and leave all others as spectators.
This reduces the size of the matrix that must be inverted.
It also gives up some antisymmetry, a loss we address in
Section~\ref{sec:exchange}.

Fix $r$ and abbreviate $s=n-r$. Order
primary orbitals before virtual ones. Our normalization of wedge
products makes a determinant of orthonormal orbitals a unit
vector. Write
\[
 \pp_m=\wedge^m P,\qquad \vv_k=\wedge^k V,\qquad
 \wedge^s A=\bigoplus_{k=0}^s\pp_{s-k}\otimes\vv_k .
\]
A primary wedge of order above ten is the zero space. Thus
the lowest $k$ is $k_0=\max\{0,s-10\}$, which can be zero, one
or two. Empty summands in the formulas below are interpreted
as zero spaces.

For example, for $s=11$ the lowest sector contains ten primary
electrons and one virtual electron. A pair interaction can
connect that sector only to itself and the sectors with two
or three virtual electrons. Thus a lower bound on one block
of three consecutive sectors can be passed to the next
lower block.

\subsection{Removing one orbital or a pair}

Let $d_m:\pp_m\to\pp_{m-1}\otimes P$ split off one primary
orbital. On a determinant, sum over the $m$ choices with the sign
of moving the chosen orbital to the last position. Likewise let
$c_m:\pp_m\to\pp_{m-2}\otimes\wedge^2P$ split off an unordered
pair, preserving its internal order. In particular
\[
 d_m^*d_m=mI,\qquad c_m^*c_m=\binom m2 I.
\]
Let $j_V:V\otimes V\to\vv_2$ be exterior multiplication,
$j_V(x\otimes y)=x\wedge y$, so $j_Vj_V^*=2I$ on $\vv_2$.
For $m=s-k$ the two maps
\[
 D_m=d_{m+1}\otimes I_V,\qquad C_m=c_{m+2}
\]
take values in $\pp_m\otimes(P\wedge V)$ and
$\pp_m\otimes\wedge^2P$ respectively. We identify $P\otimes V$
with $P\wedge V$ by exterior multiplication.

At a step with $k\ge2$, the spectators consist of
$m=s-k$ primary electrons, $k-2$ electrons in $V$ and the $r$
omitted electrons. Thus the pair index is always $r+k$.
Decompose the \emph{effective} pair matrix $W_{r+k}$ according to
\[
 \wedge^2 A=\wedge^2P\ \oplus\ (P\wedge V)\ \oplus\ \wedge^2 V.
\]
Let $w_{ab}$ denote its block from $b$ to $a$ virtual pair
members, $0\le a,b\le2$. In this section these symbols
denote blocks, as distinct from the Coulomb multiplier $w$.
We suppress identity operators on the primary spectators.

\subsection{One step of the recurrence}

For each $m=s-k$ and $j=r+k$, initialize the primary block
\begin{equation}\label{eq:primarycost}
 B_m=d\Gamma_m((u_{j+1})_{PP})-(E_*+D_{r,j})I .
\end{equation}
The first term is zero at $m=0$. The index $j+1$ reflects
the fact that removing a primary label leaves all $j$ virtual
electrons among its spectators.
At $k=s$ set $K=J=0$. At later steps $K$ and $J$ are corrections
from the previous elimination. The following matrices collect
the diagonal and the single-creation terms, respectively.
\begin{equation}\label{eq:RF}
 \begin{aligned}
 R&=k^{-1}B_m\otimes I_V+
     I\otimes\big((u_j)_{VV}-T_{r,j}\big)+K,\\
 F&=(I\otimes(u_j)_{VP})d_{m+1}+J .
 \end{aligned}
\end{equation}
Here $K$ acts on $\pp_m\otimes V$ and $J$ maps $\pp_{m+1}$
into that space. On $\pp_m\otimes\vv_2$ set
\begin{equation}\label{eq:Ak}
 \mathcal A=\frac{G^*(R\otimes I_V)G}{k-1}+w_{22},
 \qquad G=I\otimes j_V^* .
\end{equation}
The two columns of the off-diagonal operator $\mathcal M$ have
domain $(\pp_{m+1}\otimes V)\oplus\pp_{m+2}$. Set
\begin{align}
 \mathcal M&=\left(
 w_{21}D_m+\frac{G^*(F\otimes I_V)}{k-1},\
 w_{20}C_m\right),\label{eq:off}\\
 \mathcal H_0&=
 \begin{pmatrix}
 D_m^*w_{11}D_m & D_m^*w_{10}C_m\\
 C_m^*w_{01}D_m & C_m^*w_{00}C_m
 \end{pmatrix}.\label{eq:bare}
\end{align}
In the order $k,k-1,k-2$ the block matrix for this step is
\[
 \begin{pmatrix}\mathcal A&\mathcal M\\
 \mathcal M^*&\mathcal H_0\end{pmatrix}.
\]
We check $\mathcal A>0$ and find a Hermitian lower bound
$\mathcal Z$ on its Schur complement,
\begin{equation}\label{eq:step}
 \mathcal Z\le \mathcal H_0-\mathcal M^*\mathcal A^{-1}\mathcal M .
\end{equation}
For the next step assign
\begin{equation}\label{eq:update}
 K=\mathcal Z_{11},\qquad J=\mathcal Z_{12},\qquad
 B_{m+2}\gets B_{m+2}+\mathcal Z_{22}
\end{equation}
using the two-by-two block order of \eqref{eq:bare}.
Decrease $k$ by one, increasing $m$ by one.
Stop the recurrence at $k=2$ and check the remaining sectors.
In the case $k_0\le1$, one can use \eqref{eq:update} also for
$k=2$ and compute \eqref{eq:RF} once more at $k=1$.

\begin{proposition}[Two explicit virtual coordinates]\label{prop:conditional}
For the operators of Proposition~\ref{prop:outside} at fixed $r$,
assume $s\ge1$ and $k_0\le1$. Suppose the checks
\eqref{eq:step} hold at each step $k=s,\ldots,2$ with the
updates \eqref{eq:update}. If at $k=1$ the block
\begin{equation}\label{eq:last}
 \begin{pmatrix}R&F\\F^*&B_s\end{pmatrix}
\end{equation}
is positive semidefinite, then \eqref{eq:finite} holds.
\end{proposition}

\begin{proof}
For $0\le i\le v$ let $\Delta_{v,i}$ split $i$ virtual orbitals
from a determinant and put them \emph{first}. Sum over subsets
with the permutation sign, dividing by $\sqrt{\binom vi}$.
These maps are isometries, as one sees by testing distinct
determinants. Splitting primary orbitals last and virtual orbitals
first places the selected orbitals next to each other in the
ordered determinant.

Write $x_v\in\pp_{s-v}\otimes\vv_v$ for the components of a state.
At step $k$ expose two virtual orbitals in $x_k$ and one in
$x_{k-1}$. Define
\[
 z=\sqrt{\binom{k}{2}}\,(I\otimes\Delta_{k,2})x_k,\qquad
 y=\begin{pmatrix}
 \sqrt{k-1}\,(I\otimes\Delta_{k-1,1})x_{k-1}\\
 x_{k-2}
 \end{pmatrix}.
\]
The unexposed $\vv_{k-2}$ factor is common to $z$ and both
components of $y$. In the quadratic form of the shifted
Hamiltonian, group all contributions of the pair with these
spectators. The selected pair is virtual--virtual, primary--virtual,
or primary--primary, according to which of the three components
it comes from. Its total contribution is the quadratic form
of $(w_{ij})$ in
\[
 C_m y_2,\qquad D_m y_1,\qquad z
\]
in this order, with the common spectator factor left implicit.
Indeed, expanding the determinant products gives one summand
for each choice of input and output pair, with the sign of moving
each pair past its spectators. The square roots in $z,y$ cancel
the normalizations of the two splitting maps. Every retained
two-body matrix element occurs at exactly one spectator count.

The other contributions containing $x_k$ are the one-body
terms, the energy shift, and the corrections already made in
\eqref{eq:update}. Their diagonal part is the sum of $R$ over
the $k$ virtual positions. Each position occurs $k-1$ times in
the sum over virtual pairs. For the off-diagonal part $F$, each
newly created virtual orbital can be paired with any of the
$k-1$ older ones. The map $G^*$ puts that new orbital before
the chosen older one and takes the exterior product. Moving
the older orbital into this position in both determinants gives
the same permutation sign in both. Thus both terms require the
factor $1/(k-1)$ in \eqref{eq:Ak}--\eqref{eq:off}. More explicitly,
the single-creation coupling is
\[
 \sqrt{k}\,\av{(I\otimes\Delta_{k,1})x_k,
                        (F\otimes I)x_{k-1}}
 =\frac{\av{z,G^*(F\otimes I)y_1}}{k-1}.
\]
All maps have the unexposed identity factors appropriate to
their arguments.

It follows that the grouped form is
\[
 \av{z,\mathcal A z}+2\re\av{z,\mathcal M y}
 +\av{y,\mathcal H_0 y}.
\]
Completing the square bounds this below by $\av{y,\mathcal Z y}$ even if
one forgets antisymmetry between the two exposed virtual orbitals
and the unexposed ones. Its first diagonal block sums $\mathcal Z_{11}$
over the $k-1$ virtual positions of $x_{k-1}$. Its off-diagonal
block is the one-creation coupling of $\mathcal Z_{12}$ with the required
factor $\sqrt{k-1}$. Its last diagonal block acts directly on
the primary space of $x_{k-2}$. This proves the update rule by
induction. When no pairs remain to be grouped, the remaining form
is \eqref{eq:last}.
\end{proof}

\subsection{The last two virtual electrons}
For $s=0$ we test $B_0$ directly.
At $k_0=2$ the full primary shell is occupied at $k=2$.
Only $\mathcal A$ remains there and we check it directly.
At $k_0=1$ we check the joint quadratic form on $k=2,1$
directly, adding the one-body and primary terms of $k=1$ to
the first diagonal block of $\mathcal H_0$. At $k_0=0$ we
can include the full form of the last two sectors in
$\mathcal H_0$ before the last Schur complement. In each case
$k=2$ has no unexposed virtual spectator. The necessary
additional terms are just \eqref{eq:last} formed with $K=J=0$
and the current primary blocks, including any extra terms from
Section~\ref{sec:exchange}.

\subsection{Checking a large Schur complement}

A numerical solution of $\mathcal A X=\mathcal M$ would give
only an approximate Schur complement. To certify the sign we
combine a lower bound on $\mathcal A$ with the residual of
that solution.

We first find a positive scalar lower bound on $\mathcal A$.
Choose any common one-particle matrix $H$ on $V$ and verify
\[
 R-I\otimes H\ge b_0 I,\qquad
 w_{22}+\frac{d\Gamma_2(H)}{k-1}\ge b_1 I.
\]
Since $G^*G=2I$, we then have
\begin{equation}\label{eq:floor}
 \mathcal A\ge gI,\qquad g=b_1+2b_0/(k-1).
\end{equation}
Individual $b_i$ can be negative. Varying $H$ matters when
the unfavorable directions for $R$ and $w_{22}$ are different.
We check these bounds on all sectors, including those with no
source in \eqref{eq:off}.

For $g>0$ as in \eqref{eq:floor} and a proposed solution $X$,
set $D_X=\mathcal M-\mathcal A X$. The identity
\begin{equation}\label{eq:residual}
 \mathcal M^*\mathcal A^{-1}\mathcal M
 =\mathcal M^*X+X^*D_X+D_X^*\mathcal A^{-1}D_X
\end{equation}
allows replacement of the last term by $D_X^*D_X/g$.
This requires only the application of $\mathcal A$ to $X$.
Preconditioned conjugate gradients give the proposals.
The residual is checked independently.

\subsection{Keeping selected pair variables}\label{sec:reserve}

One difficulty at $k=2$ is that \eqref{eq:floor} can fall below
zero even if the joint block is positive. The minimizing
primary configurations in the two separate tests can differ.
A small number of pair directions can then force us to keep
the entire two-electron space.

Instead choose a matrix $C$ with values in $\vv_2$ and a matrix
$\widetilde w\le w_{22}+CC^*$. Replace $w_{22}$ in
\eqref{eq:Ak} by $\widetilde w$ and introduce a free variable
$v$ in $\pp_m\otimes\operatorname{dom}C$. Add
\[
 \norm v^2+2\re\av{z,(I\otimes C)v}.
\]
At $v=-(I\otimes C^*)z$ this addition subtracts
$I\otimes CC^*$ from the pair block. Hence positivity for
all $y,z,v$ in the modified problem implies positivity in the
original one. For the new test \eqref{eq:floor} uses
$\widetilde w$. We eliminate $z$ with $v$ included among the
$y$ variables. Every column of $I\otimes C$ is included,
even on a symmetry space with no other $y$ variables.

The routine \code{reserve.py} chooses $C$ from directions
with small eigenvalues in the second test of \eqref{eq:floor}.
It then verifies the order on $\widetilde w$ and a positive
lower bound for the modified $\mathcal A$. The choice of
directions requires no spectral enclosure.

\section{Recovering antisymmetry after a pair is exposed}\label{sec:exchange}

The completion of the square in Proposition~\ref{prop:conditional}
minimizes over the exposed pair for each choice of its
spectators. On the physical space, exchanging a member of the
pair with a virtual spectator changes the sign of the wave
function. An unconstrained minimizer need not have this
property.

We use that fact twice. Before elimination we subtract a
square written with fermionic creation operators and reorder
it to expose an exchange term. After elimination we estimate
the distance between the proposed minimizer and the space of
fully antisymmetric triples. Each argument gives a lower
bound for every choice of its trial matrices.

\subsection{Normal ordering a square}

Choose an orthonormal basis of $V$. Let $a_i$ remove the $i$th
basis vector from a virtual wedge with the sign of moving it
first. Thus $a_i^*$ is exterior multiplication on the left, and
$a_i a_l^*+a_l^*a_i=\delta_{il}I$. At a step $k\ge3$, write
$\mathcal X=\pp_m\otimes V$. Take
\[
 S\ge0\ \text{on }\mathcal X,\qquad
 T:\pp_{m+1}\longrightarrow\mathcal X,\qquad
 B:\pp_{m+2}\longrightarrow\mathcal X\otimes V.
\]
In this subsection $B$ denotes the trial map, with columns
$B_l$ in its last factor. Subtract the nonnegative expression
\begin{equation}\label{eq:CAR}
 \Big\|\,(a_i x_k)_i+T x_{k-1}
        +\sum_l B_l a_l^*x_{k-2}\,\Big\|_{S\otimes I}^2
\end{equation}
from the form before the step. Here $\|v\|_S^2=\av{v,Sv}$,
and all $a_i$ act only on the virtual wedge.

To implement the subtraction, first replace
\begin{align*}
 R&\gets R-S,\qquad F\gets F-ST,\\
 B_{m+1}&\gets B_{m+1}-T^*ST,\qquad
 B_{m+2}\gets B_{m+2}-B^*(S\otimes I)B .
\end{align*}
Use the changed $R,F$ in \eqref{eq:Ak} and \eqref{eq:off}.
Also subtract $G^*(S\otimes I)B$ from the second column of
$\mathcal M$ and $(T^*S\otimes I)B$ from the upper right block
of $\mathcal H_0$, with its adjoint below. Finally add the
one-body term on the virtual coordinates of $x_{k-2}$ whose
matrix on $\pp_{m+2}\otimes V$ has entries
\begin{equation}\label{eq:crossed}
 K^{\rm ex}_{l i}=B_i^* S B_l .
\end{equation}
This last term can be added to the upper left block of
$\mathcal H_0$ at the next step.

For verification, the terms with $x_k$ in \eqref{eq:CAR}
contain one annihilation or the two successive annihilations
$a_l a_i$. The latter produce $G$ times the exposed pair,
without the divisor $k-1$ in \eqref{eq:off}. The product of
the second and third terms in the square splits one virtual
coordinate from $x_{k-1}$. This gives the stated upper right
block. For the last square, with $x=x_{k-2}$, use
\[
 \Big\|\sum_l B_l a_l^* x\Big\|_{S\otimes I}^2
 =\av{x,B^*(S\otimes I)B x}
  -\sum_{i,l}\av{a_l x,B_i^*SB_l a_i x}.
\]
This proves \eqref{eq:crossed}, including the order of the
indices. When $\dim\pp_{m+2}=1$, the matrix on the right
of \eqref{eq:crossed} is the transpose of a positive Gram
matrix and is positive. In general its sign is unrestricted.

\subsection{Testing a completed square on triples}

At a step $k\ge3$ suppose $\mathcal A\ge gI>0$. All operators
here may already contain the modifications just described.
Use $z,y$ of Proposition~\ref{prop:conditional} and put
$D_X=\mathcal M-\mathcal A X$. For $0\le\sigma<1$ the grouped
form is at least
\begin{align}
 &\av{y,\Big(\mathcal H_0-\mathcal M^*X-X^*D_X
      -\frac{D_X^*D_X}{(1-\sigma)g}\Big)y}
  +\sigma\norm{z+Xy}_{\mathcal A}^2 .
 \label{eq:reserved}
\end{align}
To prove this, expand in $z+Xy$ and absorb the mixed term
with $D_X y$ in the fraction $1-\sigma$ of the square.
We pass the first term, or a lower bound on it, to the next
step by \eqref{eq:update}. What can we retain from the second
term without keeping $z$?

Isometrically split off one more virtual coordinate from the
$\vv_{k-2}$ spectator factor. Write $\Pi$ for the projection
of $\vv_2\otimes V$ onto $\vv_3$ and extend it by the identity
on $\pp_m$. Then $\Pi z=z$. Choose any matrix $L$ with range
in $\ker\Pi$ and any positive matrix $D_0$ satisfying
\[
 D_0\ge L^*(\mathcal A^{-1}\otimes I_V)L .
\]
By Cauchy--Schwarz, with the common $\vv_{k-3}$ factor implicit,
\begin{equation}\label{eq:rank}
 \norm{z+Xy}_{\mathcal A}^2\ge
 \norm{L^*(X\otimes I_V)y}_{D_0^{-1}}^2.
\end{equation}
Use the normalized coordinates of the \emph{next} step,
denoted by $z',y'_1,y'_2$. By composing the splitting maps,
\[
 y=\frac{1}{\sqrt{k-2}}
 \begin{pmatrix}G' z'\\ y'_1\end{pmatrix},
 \qquad G'=I_{\pp_{m+1}}\otimes j_V^* .
\]
Indeed two successive single splits give a normalized pair
split followed by $G'/\sqrt2$. The factor on the first
component follows from $\sqrt{k-1}/\sqrt{\binom{k-1}{2}}$.
The second component follows by splitting $x_{k-2}$ once.
Thus add the following positive form to the next grouped matrix,
including its off-diagonal blocks,
\begin{equation}\label{eq:gain}
 \frac{\sigma}{k-2}
 \left\|L^*(X\otimes I_V)
          \begin{pmatrix}G' z'\\ y'_1\end{pmatrix}
 \right\|_{D_0^{-1}}^2.
\end{equation}
A lower bound on $D_0^{-1}$ by a positive matrix is sufficient.
Adding \eqref{eq:gain} preserves the previous lower bound on
the new diagonal block. The residual for the new step must
use the matrix with the addition included.

\paragraph{Computing the projection.}
Let $U_2$ include $\vv_2$ isometrically into $V\otimes V$.
On $\vv_2\otimes V$ set
\[
 D_3=(I\otimes U_2^*)(U_2\otimes I),\qquad
 \Pi=(4D_3^*D_3-I)/3 .
\]
For a vector antisymmetric in the first two positions, the
compression of the full antisymmetrizer is one third of the
compression of $I-(13)-(23)$, where the parentheses denote
transpositions. The two transpositions have equal compression.
Also $D_3^*D_3$ is the compression of $(I-(23))/2$. This
proves the formula. We use $L=(I-\Pi)L_0$ and enclose the
projection, since the orthogonality in \eqref{eq:rank} must
hold exactly. An upper bound $D_0$ follows from
\eqref{eq:residual} with $L$ in place of $\mathcal M$.

\paragraph{Successive steps.}
We use \eqref{eq:CAR} at $k\ge3$. For \eqref{eq:gain} we
sometimes start as high as $k=6$ and repeat the estimate at
each smaller $k$ down through $k=3$. At the intermediate steps
both the residual in \eqref{eq:reserved} and the inverse in
the condition on $D_0$ use the updated operator, including
the positive form from the previous step. The lower bound $g$
computed before the update remains valid. At $k=2$, when
using Section~\ref{sec:reserve}, the positive form
\eqref{eq:gain} acts on $z',y'_1$ and has zero rows and columns
on the additional variables $v$.

All choices respect rotations, spin and parity. Hence we may
derive two lower bounds starting with the same Hamiltonian,
using one on some total symmetry sectors and the other on
the rest. Each derivation must still keep all allowed
intermediate symmetries. This is useful when one choice of
$S,T,B$ is favorable for a closed shell and another is better
for states with a hole in that shell.

\section{Verifying the energy comparisons}\label{sec:calculation}

We describe the inputs and the sign tests for
Proposition~\ref{prop:tests}. Trial spaces and lower bounds
have different requirements. A single trial vector in one
symmetry sector suffices for an upper bound. For a lower
bound we include every total spin, orbital angular momentum
and parity. No restriction on the number of excited electrons
enters a lower bound.

\paragraph{Arithmetic.}
The computations use integers and rationals for radial integrals
and small matrix tests. Large matrix operations use enclosures
in the operator norm, under the binary64 arithmetic assumptions
of Appendix~\ref{app:errors}. We use approximate eigensolvers
and linear solvers to choose matrices and vectors. For each choice
we check the defining inequalities with the errors included.
The checks do not require convergence of the solvers.

The program requires assertions to be enabled. It constructs
the matrices from the integer data in each element's \code{rotations.py}.
No tabulated atomic energies, wave functions from an electronic
structure package or experimental inputs enter the check.
The starting orbitals were suggested by a fractional-occupation
Hartree--Fock calculation and a virtual density from pair
excitations. For the upper bounds we also rotated the orbitals
using one-particle densities of preliminary trial states.
The choice of these directions has no bearing on validity.
The radial basis consists of rotated Laguerre functions, defined
in Appendix~\ref{sec:radial}. Appendix~\ref{app:integrals}
gives their one- and two-electron integrals.

\subsection{Trial states}

Take $s=Z$ in nitrogen and $s=Z+1$ otherwise, with scale
$b=0.7Z$. Use the orbitals in \code{trial}, with two primary
$s$ radial functions and one primary $p$ function. Here are
the radial dimensions in each angular channel.
\begin{center}\small
\begin{tabular}{@{}l*{10}{r}@{}}
\toprule
$\ell$&0&1&2&3&4&5&6&7&8&9\\ \midrule
Laguerre length&24&20&16&14&12&10&9&8&7&6\\
Virtual functions&17&15&12&10&9&8&7&6&5&4\\
Triples and quadruples, $Z<9$&5&4&4&3&2&1&0&0&0&0\\
Triples and quadruples, $Z=9$&5&5&4&3&2&1&0&0&0&0\\
\bottomrule
\end{tabular}
\end{center}
Keep every sector with up to two virtual electrons. For
$k=3,4$ virtual electrons use the indicated initial segments.
Give the $i$th virtual radial function in channel $\ell$, with
$i$ starting at zero, the integer weight
$1+\lfloor\ell/2\rfloor+2i$. Cap the sum of weights for
triples and quadruples respectively by $14,14$ in boron, $11,10$ in nitrogen and oxygen,
$12,11$ in carbon and $12,12$ in fluorine. All magnetic
and spin labels are available. Removing a virtual electron
from an allowed occupation always gives another allowed
occupation. This lets us use the same contraction maps on
the selected spaces.

We compute the trial energy by extracting a pair. Write $T$
for the map from the $s$-electron space to a spectator space
and a normalized pair space, summing over unordered pairs,
with the sign of the permutation and no further normalization.
Orthogonality on determinants gives $T^*T=\binom{s}{2}I$.
With the actual compressions of $h$ and $w$ on the trial
orbitals set
\[
 J=w+\frac{h_1+h_2}{s-1}-\frac{U_0}{\binom{s}{2}}I .
\]
On a trial vector $v$ the shifted energy form is
\begin{equation}\label{eq:trial}
 \av{v,(H_s-U_0)v}=\av{Tv,(I\otimes J)Tv}.
\end{equation}
Each one-body term occurs in $s-1$ pairs. The construction
of $T$ in angular momentum coordinates is given in
Appendix~\ref{app:spin}.

Here are the trial spaces and energy thresholds $U_0$.
We give the total orbital momentum, twice the spin and parity
($1$ for odd), then the number of coupled basis vectors at
each virtual count. The verified upper bound on the shifted
form is below $-0.00004$ in every row.
\begin{center}\small
\begin{tabular}{@{}lcrrrrrr@{}}
\toprule
 & $(\Lambda,2S,p)$ & $k=0$ & 1 & 2 & 3 & 4 & $U_0$\\
\midrule
B & $(1,2,0)$ &5&585&78670&57511&245395&$-24.66075$\\
C & $(0,3,1)$ &1&182&27400&19123&50086&$-37.8865$\\
N & $(0,3,1)$ &1&182&27400&15086&28357&$-54.5848$\\
O & $(1,1,1)$ &1&231&52910&49519&170039&$-75.1111$\\
F & $(0,0,0)$ &1&49&7700&9221&91917&$-99.8500$\\
\bottomrule
\end{tabular}
\end{center}
In particular $E_{Z+1}<U_0<U$ in each element.
The perturbations in Proposition~\ref{prop:tests} do not enter
these calculations. The verification allows for errors in
computing $Tv$ and applying $J$. It requires no enclosure of an
eigenvector.

\subsection{Lower bounds}

As an example, the fluorine trial bounds $E_{10}$.
The calculation F10 gives \eqref{eq:f10preview} on ten
electrons and the neutral bound on nine. The directional
test uses the same ten-electron shell. F11 checks the energy bound
with the step potential \eqref{eq:gF},
and F12 checks \eqref{eq:twelve} with twelve electrons.
Thus a strict trial comparison and three lower-bound
calculations cover all the energy inputs for fluorine.

The following labels refer to the individual jobs. The name
following a label is the orbital choice in \code{rotations.py}.
The \code{tilt} in a job label always refers to the
$(Z+2)$-electron comparison in \eqref{eq:tilt}, even when
the orbital data are stored under a different name.
\begin{center}\small
\begin{tabular}{@{}llll@{}}
\toprule
Comparison & Carbon & Oxygen & Fluorine\\
\midrule
Neutral & C6, tilt & O8, tilt & inferred from F10\\
\eqref{eq:tilt}, $Z+1$ & C7, tilt & O9, tilt & F10, tilt1\\
\eqref{eq:tilt}, $Z+2$ & Ctilt, eight & Otilt, outer & ---\\
\eqref{eq:boost}, $Z+2$ & C8, eight & O10, ten & F11, outside\\
$Z+3$ perturbed & C9, eight & O11, outer & F12, outside\\
\bottomrule
\end{tabular}
\end{center}
In boron the neutral comparison B5 uses \code{neutral}.
For boron and nitrogen jobs B6 and N8 use \code{tilt} for
\eqref{eq:tilt}. Job B7 uses \code{boost} for \eqref{eq:boost}.
Jobs B8 and N10 use their own \code{boost} data at $Z+3$ for
\eqref{eq:twelve}. The last two jobs use the scripts in
\code{thirdcharge}, the other boron and nitrogen jobs those
in \code{secondrow}.
In each use of \eqref{eq:tilt} in Sections~\ref{sec:removal} and~\ref{sec:vacancies},
the primary orbitals for the directional test are those from
that lower bound. For \eqref{eq:twelve} they are those from
B8, N10 and F12, respectively.
The scalar inputs for these tests are in Appendix~\ref{app:parameters}.
The one-body matrix tests run separately in the fourteen angular
channels through $\ell=13$. The matrices in \eqref{eq:finalpair}
are evaluated on all coupled antisymmetric pair spaces of the auxiliary space $Y$ of Appendix~\ref{sec:radial},
including those with no retained orbital pair. The program
uses real dyadic matrices $W_j$ on $\wedge^2 A$ and explicitly
checks the difference between their extensions by zero and the
lower matrix in \eqref{eq:finalpair}.

For \eqref{eq:finite} use all $0\le r\le n$, starting at
$r=1$ only for the neutral bounds in carbon and oxygen.
For example, in O11 at $r=0$,
\eqref{eq:gain} first applies with $k=6$. The final test is on
the joint space with one and two virtual electrons. In O10 and
Otilt, for example, at $r=0$, \code{reserve.py} keeps selected pair variables.
For F11 at $r=0$ the gain from $k=4$ improves the two blocks
at $k=3$ with labels $(1,0,1)$ and $(1,2,1)$. In all cases the
inequalities are checked on the chosen directions.
The table covers 188 choices of comparison and omitted
electron count $r$, including the neutral boron test with
recoil. The two neutral tests with an extra spectator
use the convention of Section~\ref{sec:outside}.
For each comparison in the reference runs
we report the range of $r$, the value of $r$ giving the smallest
final matrix bound, and that bound multiplied by $10^6$ and rounded
down. In a test with several final matrices we take their minimum.
These numbers measure positivity after elimination. Only the
bounds in Theorem~\ref{thm:main} are used to estimate affinities
for the fixed point nucleus.
B5 with recoil is described in Appendix~\ref{sec:boronmass}.
\begin{center}\small
\begin{tabular}{@{}lrrr@{\qquad}lrrr@{}}
\toprule
Test & Range & $r$ & Bound & Test & Range & $r$ & Bound\\
\midrule
B5 & 0--5 & 0 & 143 & N8 & 0--8 & 1 & 841\\
B5 recoil & 0--5 & 0 & 188 & N10 & 0--10 & 2 & 1159\\
B6 & 0--6 & 0 & 896 & O8 & 1--9 & 1 & 2145\\
B7 & 0--7 & 0 & 5839 & O9 & 0--9 & 1 & 7811\\
B8 & 0--8 & 3 & 1698 & O10 & 0--10 & 1 & 1329\\
C6 & 1--7 & 1 & 5829 & Otilt & 0--10 & 2 & 3416\\
C7 & 0--7 & 0 & 2685 & O11 & 0--11 & 2 & 25884\\
C8 & 0--8 & 2 & 3709 & F10 & 0--10 & 1 & 1798\\
Ctilt & 0--8 & 1 & 1046 & F11 & 0--11 & 2 & 1689\\
C9 & 0--9 & 2 & 2639 & F12 & 0--12 & 3 & 30772\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Proposition~\ref{prop:tests}]
The variational checks give the strict upper bounds.
Lemma~\ref{lem:dualH} and the pair tests of
Appendix~\ref{sec:dual} prove \eqref{eq:h} and \eqref{eq:w}.
The checks of Sections~\ref{sec:schur} and~\ref{sec:exchange}
prove \eqref{eq:finite}. Proposition~\ref{prop:outside}
gives the operator inequalities. For the neutral bounds in carbon,
oxygen and fluorine use the last argument of Section~\ref{sec:outside}.
The appendices detail the verification of entries and signs.
\end{proof}

\subsection{Reproducing the checks}\label{sec:replay}

Install NumPy, SciPy, gmpy2 and Numba. From the \code{anc} directory of the extracted Hexagon archive, run
\begin{center}
\code{python3 -B -u python/verify.py}
\end{center}
Each of the twenty-six jobs runs in its own process with explicit
dot-product loops for matrix verification. Use \texttt{-{}-list} for the
names and indices. For example, \texttt{-{}-only O10} checks the perturbed
ten-electron oxygen bound and \texttt{-{}-index 0} checks the geometric
argument. For a Slurm array, \texttt{-{}-slurm} prints a sample script.
Use the same Python environment on each node. Check the exit codes
and run \texttt{-{}-check-array JOBID} with the numeric array identifier
to verify the source fingerprint and success line in every log.

The jobs \code{many} and \code{spread} include the estimates for
displaced nuclear centers. The latter also checks the directional
bounds for open shells, including the necessary condition for
nine-electron nitrogen. The modified test is in \cite{Nfour}.
See Appendix~\ref{app:errors} for the arithmetic and reference environment.

\paragraph{What carries over to another atom?}
The same occupation estimates localize the spectators and control
the cost of omitted orbitals. The orbitals themselves and the signs
of the resulting comparisons must be checked for each atom.

\clearpage
\appendix
\pdfbookmark[0]{Appendices}{appendix-list}

\section{Data for the directional estimate}\label{app:direction}

\subsection{The two endpoint matrices}
Use the notation of Section~\ref{sec:compress}.
Both matrices start with $cI$, where $c=(1/2-\beta)^{-1}$.
For $D_0$ add the compression of
$((1-\beta)^{-1}-c)\Id_{|y|<b}$. For $D_1$ set
$t=|y|/b<1$ and $z=e\cdot y/|y|$. Write $D_*=|e-y/b|$.
Substitute
\[
 D_*=1+tu,\qquad z=-u+t(1-u^2)/2,\qquad |dz|=D_*\,du .
\]
Put $b_0=\beta/(1-\beta)$. The integrand
$D_* /(1-\beta D_*)-c$ before the Jacobian is bounded above by
\[
 \frac{1}{\beta(1-\beta)}\sum_{j=0}^{h}b_0^j(tu)^j
 -\frac1\beta-c+\frac{b_0^{h+1}t^{h+1}}{\beta(1-2\beta)}.
\]
This follows by summing the absolute geometric tail.
We compress this upper multiplier, including its isotropic
last term. With angular average $dz/2$ the weights are $1$
on the $s$ block, $\sqrt3 z$ on the mixed block,
$3z^2$ on the longitudinal $p$ orbital, and
$3(1-z^2)/2$ on each transverse orbital. The resulting radial
polynomials are integrated as in Appendix~\ref{app:errors}.
Except in fluorine take $h=212$ and add $2^{-30}I$
for rounding in each endpoint matrix. For fluorine use $h=144$
and $2^{-80}I$, respectively.

\subsection{Open shells}
The choices of $\beta$ in successive ranges of $b$ are as
follows. Labels give the element and $n$. The last range extends
through $T$.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Test & Left endpoints & $1000\beta$\\
\midrule
B7 & $9.2,11,12,13,14.5,16$ & $470,480,486,490,493,496$\\
C8 & $7.5,8,9,10,10.5,11.5$ & $470,480,486,490,493,496$\\
C9 & $8,9,10,11$ & $480,490,493,496$\\
N9 & $6,7,7.7,8.2,8.8,9.5$ & $470,480,486,490,493,496$\\
O10 & $5.55,6,6.3,7$ & $480,486,493,496$\\
O11 & $6.25,7$ & $491,496$\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Repulsion with three excess electrons}
For \eqref{eq:G12} the following data use each element's own
primary shell and cutoff, as specified in Section~\ref{sec:three}.
The entries below are $1000\nu_j$ on intervals with the indicated
left endpoints. The tables are in order of increasing $Z$.
In each table the last interval extends to infinity.
\begin{center}\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}r|rrrrrrrr@{}}
\toprule
$r\backslash j$ & 1&2&3&4&5&6&7&8\\
\midrule
9.9 &1494&981&525&70&$-386$&$-842$&$-1221$&$-1598$\\
13.2 &1590&1077&610&143&$-324$&$-791$&$-1196$&$-1598$\\
16.5 &1653&1139&665&191&$-283$&$-757$&$-1179$&$-1598$\\
19.8 &1696&1183&704&225&$-254$&$-732$&$-1166$&$-1598$\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}r|rrrrrrrrrr@{}}
\toprule
$r\backslash j$ & 1&2&3&4&5&6&7&8&9&10\\
\midrule
7.5 &1738&1143&634&125&$-355$&$-834$&$-1313$&$-1793$&$-2193$&$-2590$\\
10 &1788&1217&708&199&$-288$&$-774$&$-1261$&$-1747$&$-2170$&$-2590$\\
12.5 &1822&1265&755&246&$-245$&$-736$&$-1227$&$-1717$&$-2155$&$-2590$\\
15 &1847&1298&788&279&$-215$&$-709$&$-1203$&$-1696$&$-2144$&$-2590$\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}r|rrrrrrrrrrr@{}}
\toprule
$r\backslash j$ & 2&3&4&5&6&7&8&9&10&11&12\\
\midrule
6 &1332&738&144&$-365$&$-874$&$-1357$&$-1839$&$-2321$&$-2804$&$-3207$&$-3610$\\
8 &1355&785&214&$-295$&$-805$&$-1293$&$-1782$&$-2271$&$-2759$&$-3185$&$-3610$\\
10&1373&816&259&$-250$&$-760$&$-1253$&$-1745$&$-2238$&$-2731$&$-3171$&$-3610$\\
12&1387&839&291&$-219$&$-729$&$-1225$&$-1721$&$-2216$&$-2710$&$-3161$&$-3610$\\
\bottomrule
\end{tabular}
\end{center}

\section{The one-electron estimate}\label{sec:radial}

We construct the lower bound \eqref{eq:h} on the full
one-electron space. On its right side $u_j$ is the matrix on
the retained space $A$. The first positive term $L_{j,1}$
acts on a larger finite space $Y$. The second, $L_{j,2}$,
will control the components of $w$ outside $\wedge^2 Y$ in
Appendix~\ref{sec:dual}.

\subsection{Spaces and parameters}
For clarity we give the complete decomposition used in the
two estimates. As in Section~\ref{sec:outside}, letters for
spaces also denote their projections.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Space & Role & Dimension\\
\midrule
$P$ & primary shell & 10\\
$A=P\oplus V$ & retained orbitals & 364, 372 or 384\\
$Y=A\oplus C$ & auxiliary orbitals for pair tests & 1034, 1138 or 1164\\
$\hh=Y\oplus D$ & one-electron space & infinite\\
\bottomrule
\end{tabular}
\end{center}
Set $B=1-A=C\oplus D$. Thus $Q=1-P=V\oplus B$.

For each index fix $c_j\in\R$, $\omega_j>0$ and a nonnegative
nondecreasing concave function $f_j$ on $[0,\omega_j]$ with
$f_j(0)=0$. In fluorine use $f_j(x)=s_j x$, $0<s_j\le1$.
In the other four elements take
\[
 f_j(x)=x-\gamma_j(x-b_j)_+,\qquad 0\le \gamma_j\le1,\quad
 0<b_j\le\omega_j .
\]
Use bounded operators $0<M_j\le\omega_j I$ and
$\widehat M_j\le f_j(M_j)$ on $B$. Both are block diagonal
on $C\oplus D$. We take $\widehat M_{j,D}=f_j(M_{j,D})$.
The operator $M_j$ is injective but need not be bounded
below by a positive constant. Define the combined term
\[
 \mathcal M_j=(n-j)M_j+(j-1)\widehat M_j,\qquad \rho=n-j+s_j(j-1) .
\]
Take $s_j=1$ except in fluorine. The index $j$ and the particle number $n$ refer to Section~\ref{sec:outside}.
In \eqref{eq:tilt} we first omit the finite shift $kP_s$, then
add it to $u_j$. Take $g_0=\mathcal R=0$ for these tests and
$g_0=g_n$, $\mathcal R=\mathcal R_n$ for \eqref{eq:boost}.
For neutral boron take $g_0=\mathcal R=0$ and follow the
one-electron calculation for \eqref{eq:tilt} without any
shift on $P_s$.
For \eqref{eq:twelve} take $g_0=g_j^{(Z)}$, $\mathcal R=0$.
Except where needed to distinguish the partners, we
suppress $j$ on individual operators.

\subsection{Radial basis}
The radial scale in all five elements is $b=0.7 Z$.

By separation of variables we work in each angular momentum
$\ell$ with reduced radial space $L^2(0,\infty;dx)$, $x=br$.
Here $r$ denotes a radius. Spin and magnetic labels are left
implicit. We use an initial segment of the following basis for $Y$ in each channel.
Put $v=2\ell+2$ and
\[
 \phi_i(x)=\frac{x^{\ell+1}\ee^{-x/2}L_i^v(x)}{\sqrt{s_i}},
 \qquad s_i=\frac{(i+v)!}{i!},\qquad i=0,1,\ldots .
\]
The generalized Laguerre polynomials are normalized by
$L_i^v(0)=\binom{i+v}{i}$. In this orthonormal basis define
\[
 (\mathcal D f)_i
 =b^{-1/2}\left(\sqrt{i+v}\,f_i-\sqrt i\,f_{i-1}\right),
 \qquad f_{-1}=0.
\]
We use $\mathcal D$ only for this difference operator. The
projection $D=1-Y$ will keep its earlier meaning.

We apply an orthogonal rotation within $Y$ and take initial
columns for $A$ and $P$. We need four choices of dimensions,
listed in the following table. The row for $P$ is common to all.
\begin{center}
\begin{tabular}{l*{9}{r}}
\toprule
$\ell$&0&1&2&3&4&5&6&7&8\\ \midrule
$P$&2&1&0&0&0&0&0&0&0\\
$A$ in I&13&11&8&6&4&2&0&0&0\\
$A$ in IV&16&12&8&6&4&2&0&0&0\\
$Y$ in I and IV&24&20&16&12&9&7&5&4&3\\
$A$ in II and III&12&10&8&6&4&2&0&0&0\\
$Y$ in II&22&18&15&12&9&7&5&4&3\\
$Y$ in III&20&16&13&10&8&6&5&4&3\\
\bottomrule
\end{tabular}
\end{center}
Our one-body matrices use the first $N$ radial basis functions
and one boundary index. Here are the dimension choice and $N$
in each comparison. For neutral boron use IV with $N=90$.
The last entries for boron, nitrogen and fluorine refer to
\eqref{eq:twelve}.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 &\multicolumn{2}{c}{\eqref{eq:tilt}}&
 \multicolumn{2}{c}{Perturbed comparisons}\\
 & $Z+1$ & $Z+2$ & $Z+2$ & $Z+3$\\
\midrule
Boron & IV, 88 & --- & IV, 90 & IV, 90\\
Carbon & I, 83 & I, 88 & I, 88 & I, 88\\
Nitrogen & I, 88 & --- & --- & I, 91\\
Oxygen & I, 84 & II, 89 & II, 91 & II, 95\\
Fluorine & III, 84 & --- & II, 84 & II, 84\\
\bottomrule
\end{tabular}
\end{center}

\subsection{The exterior part of the charge}

In \eqref{eq:h} use $M=M_C+M_D$ supported on $C$ and $D$
respectively. The bounded matrix $M_C$ is tested
as described in Appendix~\ref{sec:dual}. The requirement on
$M_D$ is
\begin{equation}\label{eq:Mhigh}
 0<M_D\le\omega D,\qquad
 M_D^{-1}\ge DrD+aD+\tau E_D\quad\text{on }D.
\end{equation}
Here $a>0$, $\tau\ge0$ are constants and $E_D$ projects onto
the first radial index beyond $Y$ in each channel $\ell\le8$.
Inverses on infinite spaces are understood as quadratic forms.

For $0\le\ell\le13$ write $y=\dim_{\rm rad} Y$ in this channel.
Use a positive matrix on indices $y,\ldots,N-2$ with inverse
at least the compression of $r+a$, plus $\tau$ on the first
index and $(N-1)/b$ on the last. For $i\ge N-1$ use the
diagonal entries
\[
 x_i=\frac{4(i+\ell+1)}b,\qquad
 m_i=\frac{1}{x_i+2/b+a}.
\]
Indeed $r=\mathcal D^*\mathcal D$ by the Laguerre recurrence.
Bound each difference square of $\mathcal D$ from row $N-1$
on by twice the sum of the two squares. This yields the stated
last-index supplement and the diagonal upper bounds $x_i+2/b$
for $r$. The finite tests also check the cap $\omega$.
For $\ell\ge14$ take $M_D=(r+1/\omega)^{-1}$.
We use $a\le1/\omega$. For fluorine take $\widehat M=s_jM$. For $Z<9$,
on $C$ and on the finite block of
$D$ the program needs a lower bound for $f_j(M)$. Set
$A_0=M-b_jI$ on that block. A positive $L$ with $L^2\ge A_0^2$
satisfies $L\ge|A_0|$ by operator monotonicity. Thus we may
round down from $M-\gamma_j(L+A_0)/2$ there. On $D$ this
is only used to check \eqref{eq:h} with a smaller right-hand
charge inside $\mathcal M_j$. On $C$ we use the resulting
$\widehat M_C$ also for the finite pair subtraction.
For $Z<9$ we check $m_{N-1}<b_j$. Thus in all cases $\mathcal M_j$ has diagonal
entries $\rho m_i$ for $i\ge N-1$.

\subsection{A split in the radial kinetic energy}

Write $p$ for the constant value of $g_0$ at infinity and
$F=p-g_0$. Set
\[
 z=c+p>0,\qquad a_0=b^2/8-z,\qquad
 \alpha=a_0-\rho m_{N-1}>0,\qquad
 T_i=z x_i-Z+\rho x_i m_i .
\]
Let $U$ be an upper bound on $rF(r)$ with $U\ge0$. In this
subsection $U$ only denotes this local bound.
For \eqref{eq:tilt} take $U=\lambda=0$, and for
\eqref{eq:boost} and \eqref{eq:twelve} put $\lambda=(T_N-U)/2>0$. Define
\[
 X=x_N,\qquad d=\min\{z,(T_N-U-\lambda)/X\}>0 .
\]
These inequalities for the parameters are checked with rational
arithmetic. We give the finite and infinite parts of the estimate
separately.

Use subscripts $<$ and $>$ for indices below $N$ and from $N$
onwards. For a finitely supported vector $u$, write
$\psi=\mathcal D^*u$, $q=\mathcal D_<^*u_<$ with the leading
square matrix $\mathcal D_<$. Then $q_i=\psi_i$ for $i\le N-2$.
Write $e_i$ for the $i$th coordinate vector and $P_i=e_ie_i^*$.
Define
\[
 J=\mathcal D_<^*\mathcal D_<=r_{<<}-(N/b)P_{N-1},\quad
 C_x=\diag_{i\ge N}(x_i),\quad
 R_*=(\mathcal D\mathcal D^*)_{>>}+(N/b)P_N .
\]
For a multiplier $f$, $f_{<<}$ means its compression, including
any rotation within the first $y$ indices. Define the finite matrix
\begin{align}
 H_\ell={}&(h+z)_{<<}+(-a_0+2\rho m_{N-1})P_{N-1}
       +(\mathcal M_j)_{\le N-2}-F_{<<} \notag\\
 &\quad -\lambda^{-1}
       \big((rF^2)_{<<}-F_{<<}J F_{<<}\big) .
 \label{eq:Hrad}
\end{align}
Here $(\mathcal M_j)_{\le N-2}$ omits the last coordinate, and the last
line is omitted when $F=0$.

\begin{lemma}\label{lem:sturm}
For $0\le\ell\le13$ one has $0\le R_*\le C_x$ and
\begin{equation}\label{eq:sturm}
 \av{\psi,(h+c+g_0+\mathcal M_j)\psi}
 \ge q^*H_\ell q+
 \av{u_>,\big[d C_x+\alpha(C_x-R_*)\big]u_>} .
\end{equation}
\end{lemma}

\begin{proof}
The identity $L_i^v-L_{i-1}^v=L_i^{v-1}$ identifies
$\mathcal D^*e_i$ with a radial Laguerre function of parameter
$v-1$ normalized for the measure $dx/r$. Its equation gives
\[
 (h+b^2/8)\mathcal D^*e_i=
 \left(\tfrac b2(i+\ell+1)-Z\right)r^{-1}\mathcal D^*e_i .
\]
Consequently
\begin{equation}\label{eq:tridiag}
 \mathcal D(h+z)\mathcal D^*
   =\diag_i(b^2x_i/8-Z)-a_0\mathcal D\mathcal D^*.
\end{equation}
In the quadratic form with $\mathcal M_j$ added, each difference
square
\[
 b^{-1}\big|\sqrt{i+v}\,u_i-\sqrt{i+1}\,u_{i+1}\big|^2
 \qquad(i\ge N-1)
\]
has coefficient $-(a_0-\rho m_i)$. Bound the square above
by twice the sum of the individual squares. On the $N-1$
coordinate this changes the coefficient of $|q_{N-1}|^2$
from $-a_0$ to $-2a_0+2\rho m_{N-1}$. For $i\ge N$, use
$m_{i-1}\ge m_i$ to obtain the diagonal lower bound $T_i$.
The unused positive sum from rows $i\ge N$ is at least
\[
 \frac{\alpha}{b}\sum_{i\ge N}
   \big|\sqrt{i+v}\,u_i+\sqrt{i+1}\,u_{i+1}\big|^2
 =\alpha\av{u_>,(C_x-R_*)u_>} .
\]
This proves the asserted ordering as well.

It remains to subtract $F$. Its compression to the high $u$
indices is at most $U I$ by orthonormality for $dx/r$.
For $F\ne0$, bound the mixed term by
$\lambda\norm{u_>}^2+\lambda^{-1}\norm{(\mathcal D Fq)_>}^2$.
The latter squared norm is the difference of moments in
\eqref{eq:Hrad}. Finally $T_i-U-\lambda\ge d x_i$.
Indeed $z-(Z+U+\lambda)/x+\rho/(x+2/b+a)$ has its minimum
on $[X,\infty]$ at an endpoint, by differentiation.
\end{proof}

These finite sequences are a form core. Indeed, the leading
square matrices of $\mathcal D$ are invertible, so the span is
the full Laguerre span. After dividing a smooth compactly
supported radial test away from zero by $x^{\ell+1}\ee^{-x/2}$,
repeated integration by parts with
$-x\partial_x^2-(v+1-x)\partial_x$ gives Laguerre coefficients
decaying faster than any power of the index. The kinetic norms
of $\phi_i$ grow at most polynomially by the formulas below.
Smooth compactly supported tests away from zero are dense in
the reduced radial form domain by the half-line Hardy inequality.
The norm identity $\norm{\mathcal D f}^2=\av{f,rf}$ extends to
the weighted space by the same approximation.

\paragraph{The large angular momenta.}
For $\ell\ge14$ we use the simpler bound
\begin{equation}\label{eq:largeang}
 h+c+g_0+\mathcal M_{j,D}\ge\eta_\ell/r^2,\qquad
 \eta_\ell=\ell(\ell+1)/2-70 .
\end{equation}
Indeed, put $m(r)=1/(r+1/\omega)$. It suffices to bound
\[
 Zr-\big((n-j)m(r)+(j-1)f_j(m(r))+c+g_0(r)\big)r^2
\]
by $70$. Here and below the multiplier inequalities need only
hold almost everywhere.

For neutral boron, $c\ge0.110$ and $g_0=0$, so even
$5r-cr^2\le25/(4c)<70$. In all other tests for $Z<9$,
once $m(r)\le b_j$ and $g_0=p$ the expression is at most
$Z/\omega<70$ because $n-1\ge Z$ and $c+p>0$.
Up to that point in \eqref{eq:tilt}, discard the $f_j$ term
and use the monotonicity of $r^2m(r)$ and $cr^2$ to bound
both below on intervals of length $0.1$. In \eqref{eq:boost}
use intervals of length $0.01$ with all jumps on the mesh.
Bound $Zr$ above by its right endpoint value, $m,f_j(m)$ below
by theirs, and use the smaller of the two endpoint values
of $(c+g_0)r^2$ with the constant $g_0$ in the cell.
In \eqref{eq:twelve} use the same mesh and replace $g_0$ in
the cell by a lower bound. In the middle line of \eqref{eq:gj}
use the smaller endpoint value of $(r-R)^2\nu_j$ with the
cell's fixed coefficient and the right endpoint for $r/2$.
The same mesh supplies the bound on $rF$ in Lemma~\ref{lem:sturm}.

For fluorine the expression is
$9r-\rho r^2/(r+1/\omega)-(c+g_0)r^2$.
For $n=10$ and for $n=11$, $r\ge12.5$, we have
$\rho\ge9$, $c+g_0>0$ and $9/\omega<70$.
For $n=11$, $r\le12.5$, use
$9(12.5)/(1+0.132(12.5))+0.126(12.5)^2<70$.
For $n=12$ the routine \code{check_profile} in \code{twelve.py}
bounds this expression on intervals of length $0.01$ up to $12$.
Beyond $12$ the difference from $70$ multiplied by $r+1/\omega$
has nonnegative coefficients in $r-12$. The same interval
check supplies the upper bound on $rF$ used in
Lemma~\ref{lem:sturm}. For $n=11$ one can take $2.5$ there.

\subsection{A bound on the cost of high radial components}

For each $\ell\le13$ write $H_>=dC_x+\alpha(C_x-R_*)$.
We need a bound on its inverse which can be integrated
against the Coulomb interaction. Let $g$ now denote a test
function with $rg\in L^2$ and set $w=(\mathcal Dg)_>$.
Put
\[
 \gamma=0.07,\qquad
 y_0=\frac{\alpha}{d(\alpha+d)X^2},\quad
 c_1=\frac1{X(\alpha+d)}+\frac{y_0(1+1/\gamma)}{bN},\quad
 c_2=y_0(1+\gamma).
\]
Use $e=\mathcal D^*e_N$, $f=\mathcal D^*e_{N-1}$ and
$\kappa=\sqrt{N(N-1+v)}/b$. With $J$ extended by zero, put
\begin{align}
 K^0_\ell&=-c_1 J+
 c_2\big(\kappa(ef^*+fe^*)-J^2\big)
      +y_0(N/b)ee^*,\notag\\
 \av{w,H_>^{-1}w}&\le
 \mathcal T_\ell(g):=\av{g,(K^0_\ell+c_1r+c_2r^2)g}.
 \label{eq:highcost}
\end{align}
Only indices $0,\ldots,N$ enter $K^0_\ell$.

To prove \eqref{eq:highcost} use
 $0\le C_x^{-1/2}R_*C_x^{-1/2}\le I$ and a scalar chord bound
for $1/(d+\alpha-\alpha t)$ on $0\le t\le1$ to get
\[
 H_>^{-1}\le \frac{C_x^{-1}}{d+\alpha}+
       \frac{\alpha C_x^{-1}R_*C_x^{-1}}{d(d+\alpha)} .
\]
Extend $w$ by zero below $N$. One has
\[
 \norm{\mathcal D^* C_x^{-1}w}^2
 \le \frac1{X^2}\left((1+\gamma)\norm{\mathcal D^*w}^2+
          \frac{1+1/\gamma}{bN}\norm w^2\right).
\]
In fact, taking $x_i^{-1}$ outside the $i$th difference leaves
an error of magnitude
$\sqrt{(i+1)/b}\,(x_i^{-1}-x_{i+1}^{-1})|w_{i+1}|$
for $i\ge N$. Its coefficient is at most $1/(X\sqrt{bN})$.
Use $X^{-1}$ at the boundary, where the error is zero.
The two norms in this estimate satisfy
\begin{align*}
 \norm w^2&=\av{g,(r-J)g},\\
 \norm{\mathcal D^*w}^2
  &=\av{g,(r^2-J^2+\kappa(ef^*+fe^*))g}.
\end{align*}
For the second identity split $\mathcal Dg$ into low and high
parts. The only cross term of $\mathcal D\mathcal D^*$ uses
its entry $-\kappa$ between $N-1$ and $N$.
The boundary term $(N/b)P_N$ of $R_*$ supplies the last
term of $K^0_\ell$. This proves \eqref{eq:highcost}.

\subsection{Retaining the positive form from the radial equation}

For $Z<9$ in \eqref{eq:boost} take $\theta=0.205$.
We use a fraction $\theta$ of the high radial form to
turn \eqref{eq:defR} into a finite matrix on $q$. For every other test set $\theta=0$ and use no extra matrix.

Use reduced radial coordinates in $dr$ for a moment. Let
$\lambda_\ell=\ell(\ell+1)$ and let $P_*(r)=P_i(r)$, $J_*=J_i$
in cell $I_i$ of \eqref{eq:defR}. Choose continuous piecewise
polynomials $B_a$ vanishing at the ends of their combined support
inside those cells. With $f_a=r\sqrt b B_a$ use the two families
of linear tests
\begin{align*}
 U^{(1)}_a&=-f_a'+P_* f_a/r,&
 H^{(1)}_{ac}&=\int\frac{f_af_c}{0.99r J_*}\dd r,\\
 U^{(2)}_a&=\sqrt b B_a,&
 H^{(2)}_{ac}&=H^{(1)}_{ac}/\lambda_\ell .
\end{align*}
Omit the second family at $\ell=0$. Regard $U$ as the matrix
of the columns from these families and put
$H=\diag(H^{(1)},H^{(2)})$. Integration by parts in the first
family and square completion in both give
\[
 \mathcal R[\psi]\ge 2\re\av{U t,\psi}-t^*Ht
\]
for all coefficient vectors $t$. Here we use $0.99$ of the
available form and discard the remainder. For the angular tests
the weight in \eqref{eq:defR} is $\lambda_\ell J_*/r$.

Return to $dx$ using the unitary change of variable, in
particular dividing each column by $\sqrt b$. Write $U_<$ for
its first $N$ rows in Laguerre coordinates. By
\eqref{eq:highcost} the cost of eliminating the high part
of this functional is at most $\mathcal T_\ell(Ut)/\theta$.
In fact
\[
 \av{U t,\psi}=\av{U_<t,q}+
       \av{(\mathcal D U t)_>,u_>}.
\]
Consequently, for any matrix $X_0$ and $t=X_0 q$,
\begin{align}
 \mathcal R[\psi]+\theta\av{u_>,H_> u_>}
 &\ge q^*(U_<X_0+X_0^*U_<^*-X_0^*\mathcal B X_0)q,\label{eq:pulse}\\
 t^*\mathcal B t&=t^*Ht+\theta^{-1}\mathcal T_\ell(Ut).\notag
\end{align}
We add a verified lower bound for this matrix to $H_\ell$
of \eqref{eq:Hrad} and write $H_\ell^+$ for the result.
If $\theta=0$ put $H_\ell^+=H_\ell$.

Here are the functions used by \code{pulse.py}. Start at
$r_0=R+0.2$ and put $l_0=\lfloor 2(T-r_0)\rfloor-3$.
On $[r_0,r_0+(l_0+3)/2]$ use the cardinal cubic splines
\[
 B_i(r)=\tfrac16\sum_{a=0}^4(-1)^a\binom4a
               (2(r-r_0)-i-a)_+^3,\qquad 0\le i<l_0.
\]
Also use $B_{-1}-B_{-3}$, $B_{-2}-4B_{-3}$,
$B_{l_0}-B_{l_0+2}$ and $B_{l_0+1}-4B_{l_0+2}$ on that interval,
with the same formula for the shifted cubics. Each test vanishes
at both endpoints, so extension by zero introduces no boundary
term.

\subsection{Two positive terms}

For $\ell\le13$ let $D_f$ be the complement of $Y$ on the first
$N$ indices. The finite certificates consist of $u_j$, a
nonnegative matrix $L_1$ on $Y$, a map $T:D_f\to Y$, and a
matrix $G_\ell$ on $D_f$, with
\begin{equation}\label{eq:gram}
 PL_1=0,\quad PT=0,\qquad
 \begin{pmatrix}
 H_\ell^+-u_j-cA-L_1 & \binom TI\\
 (T^*,I) & G_\ell
 \end{pmatrix}\ge0 .
\end{equation}
The vertical block is in $Y\oplus D_f$. Extend $T$ and $G_\ell$
by zero outside $D_f$. In particular, the range of $T$ is in
$Y-P$.

In this test $u_j$ is taken before adding $kP_s$.
For $\ell\le13$ set
\begin{equation}\label{eq:cost}
 \mathcal I_\ell(g)=\av{g,G_\ell g}+\frac{\mathcal T_\ell(g)}{1-\theta},
 \qquad K_\ell=G_\ell+\frac{K^0_\ell}{1-\theta}.
\end{equation}
Thus $\mathcal I_\ell$ has finite part $K_\ell$ and the
coefficients of $r,r^2$ are $c_1/(1-\theta),c_2/(1-\theta)$.

\begin{lemma}\label{lem:dualH}
In \eqref{eq:h} one can take $L_{j,1}=L_1$ and a nonnegative
form $L_{j,2}=L_2$ annihilating $P$ such that
\begin{equation}\label{eq:dualH}
 \av{\psi,L_2\psi}
 \ge 2\re\av{Dg+Tg,\psi}-\mathcal I_\ell(g).
\end{equation}
For $\ell\le13$ this holds for all $g$ with $rg\in L^2$. In particular,
the cost uses $g$ before projection onto $D$. For $\ell\ge14$ take $T=0$ and
$\mathcal I_\ell(g)=\av{g,r^2g}/\eta_\ell$.
\end{lemma}

\begin{proof}
For $\ell\ge14$ use \eqref{eq:largeang} directly. Otherwise let
$S=h+c+g_0+\mathcal R+\mathcal M_j-u_j-cA-L_1$.
Use \eqref{eq:sturm}, \eqref{eq:pulse} when $\theta>0$, and test
\eqref{eq:gram} on $(q,-D_f g)$. With
$H_>=dC_x+\alpha(C_x-R_*)$ and $w=(\mathcal Dg)_>$ this gives
\[
 \av{\psi,S\psi}\ge 2\re\av{Dg+Tg,\psi}
       -\av{g,G_\ell g}-\frac{\av{w,H_>^{-1} w}}{1-\theta}.
\]
Indeed the low linear term uses $q$ and the high one is
$\av{w,u_>}$. Their sum includes the common boundary index
$N-1$ exactly once in the original $\psi$ coordinates.

Use \eqref{eq:highcost} for the last term.
Taking $g=0$ gives $S\ge0$. Define
$\av{\psi,L_2\psi}=\inf_{\xi\in P}\av{\psi+\xi,S(\psi+\xi)}$.
This is a quadratic form by finite-dimensional least squares in
the seminorm of $S$. It annihilates $P$. The estimate survives
the infimum because $P(Dg+Tg)=0$. The result on the form core
extends by continuity.
\end{proof}

\section{The two-electron estimate}\label{sec:dual}

We first specify the contribution $S_j$ that we retain from
the repulsion involving an omitted orbital. We then show
how the two positive terms of \eqref{eq:h} and the Coulomb
interaction give \eqref{eq:w}. Throughout this appendix
$j-2$ is the number of virtual spectators of the selected
pair. We use $P,V,B,C,D,Y$ as in Appendix~\ref{sec:radial}.

\subsection{Two choices of the pair operator}

Suppress $j$ on all quantities except $M_{j-1}$. The primary
block is always the first line of \eqref{eq:screen}.
Here are the remaining blocks, with the transpose understood.

\paragraph{Linear pair term.}
Use this choice for fluorine and for oxygen in the
nine-electron test. In the latter take $s_j=1$. Choose
$0<\chi\le s_jV$ on $V$ and $0\le\sigma\le1/2$.
Take
\begin{equation}\label{eq:linear}
 S_{VB}=\chi\otimes M,\qquad
 S_{BB}=(2\sigma/\omega) M\otimes M .
\end{equation}
Take $\mathcal X=\{0,\omega\}$ for fluorine and
$\mathcal X=\{0,b_j,\omega\}$ otherwise. Choose $D^V$ and $b^B$
by the conditions
\[
 D^V\ge f(x)V-x\chi\quad(x\in\mathcal X),\qquad
 2b^B=\max_{x,y\in\mathcal X}
       \{ f(x)+f(y)-(2\sigma/\omega)xy\}.
\]
The right sides are affine in each spectral variable separately
on the two pieces. This proves \eqref{eq:screen}.

For fluorine we use the explicit values
$D^V=\omega(s_j V-\chi)$ and
$b^B=\omega\max\{s_j-\sigma,s_j/2\}$.

\paragraph{Nonlinear pair term.}
Use this choice for all remaining tests. Take
$\mathcal X=\{0,b_j,\omega\}$ and $\xi$ as follows.
\begin{center}
\begin{tabular}{@{}lcccc@{}}
\toprule
 & \multicolumn{2}{c}{\eqref{eq:tilt}} &
 \multicolumn{2}{c}{Perturbed comparisons}\\
 & $Z+1$ & $Z+2$ & $Z+2$ & $Z+3$\\
\midrule
Boron&3.87&---&3.87&3.87\\
Carbon&3.15&3.20&3.25&3.25\\
Nitrogen&2.53&---&---&2.53\\
Oxygen&---&2.30&2.30&2.30\\
\bottomrule
\end{tabular}
\end{center}
For neutral boron use $\xi=3.87$ as well. Define
\[
 h_\xi(x,y)=\frac{xy}{x+y+\xi xy},\qquad h_\xi(0,0)=0 .
\]
For a positive matrix $R_V$ on $V$, choose $D^V,b^B$ by
\begin{align}
 D^V&\ge f(x)V-x(I+xR_V)^{-1}\quad (x\in\mathcal X),\label{eq:vertex}\\
 2b^B&=\max_{x,y\in\mathcal X}\{f(x)+f(y)-h_\xi(x,y)\}.\nonumber
\end{align}
Each right side is convex in each variable separately on
the two pieces. For the operator assertion diagonalize $R_V$.
Thus the inequalities extend throughout $[0,\omega]$.
On $V\otimes C$ and $C\otimes C$ take equality in
\eqref{eq:screen}. On the other blocks take
\begin{align}
 S_{VD}&=(R_V\otimes D+V\otimes M_D^{-1})^{-1},\label{eq:nonlinear}\\
 S_{CD}&=h_\xi(M_C\otimes D,C\otimes M_D),\qquad
 S_{DD}=h_\xi(M_D\otimes D,D\otimes M_D).\notag
\end{align}
The two arguments of each $h_\xi$ commute. Applying the scalar
bounds and $\widehat M\le f(M)$ proves \eqref{eq:screen}.
In either construction the operator on pairs with a coordinate
in $D$ is positive semidefinite. The more flexible values on $Y\otimes Y$
enter a finite matrix inequality directly.

\subsection{Testing the Coulomb interaction}

Write
$\mathcal Y=\wedge^2Y$, $\mathcal P^{(2)}=\wedge^2P$ and use the
same symbols for the orthogonal projections. Let $\iota_0$ include
$\mathcal P^{(2)}$ into $\mathcal Y$. We will test the interaction
against two kinds of functions. Tests in $\mathcal Y$ give a
lower bound involving the distance $|x_1-x_2|$. Additional
tests of the form $w v$ for $v\in\mathcal P^{(2)}$ recover
accuracy on the primary pairs. Their components outside
$\mathcal Y$ must be canceled exactly.

\subsection{The interaction with exterior orbitals}

Write $S_j=S_Y+S_H$, where $S_Y$ is its compression to
$\mathcal Y$. By construction
$S_H$ is supported on pairs with at least one coordinate in
$D$. In this subsection let $a,\omega,\tau$ refer to index $j$
and use $a',\tau'$ for $j-1$. Use $b_*=2.72,2.15,1.55,1.2$ for boron, carbon, nitrogen and
fluorine, respectively. For oxygen take $1.34$ or $1.35$ according
as $n=9$ or $n\ge10$. Put
\[
 \epsilon=\min(a,a')-b_*>0,\qquad \tau_*=\min(\tau,\tau').
\]
Let $\Pi_E$ project onto pairs with one label in $Y$ and one in
$E_D$. The required bound on the support of $S_H$ is
\begin{equation}\label{eq:SH}
 S_H^{-1}\ \ge\ r_1+r_2+\epsilon+\tau_* \Pi_E .
\end{equation}
We mean the compression of the right side to this support.

\paragraph{One coordinate in $D$.}
For ordered coordinates, on $Y\otimes D$ we will use
\begin{equation}\label{eq:mix}
 S_H^{-1}\ge
 I\otimes(DrD+\min(a,a')I+\tau_* E_D)+R_Y\otimes D .
\end{equation}
Here $R_Y$ is a positive semidefinite matrix on $Y$ vanishing
on $P$. On $P\otimes D$ the pair operator is
$P\otimes M_{j-1,D}$. Thus \eqref{eq:mix} follows on that
block from \eqref{eq:Mhigh}.

In the linear case \eqref{eq:linear} put
$F_0=P+\chi_j+(2\sigma/\omega)M_{j,C}$. This is a contraction
with positive inverse on its support, which is $Y$ if $\sigma>0$
and $A$ otherwise. On $(Y-P)\otimes D$ use
$S_H=(F_0-P)\otimes M_{j,D}$. Then \eqref{eq:mix} holds on
the support with $R_Y=(F_0^{-1}-I)/\omega$ since
$M_{j,D}^{-1}\ge I/\omega$. For the nonlinear case use
\eqref{eq:nonlinear}. This gives \eqref{eq:mix} with
\[
 R_Y=0_P\oplus R_V\oplus(M_{j,C}^{-1}+\xi I_C).
\]
The same estimates hold with the positions exchanged.

\paragraph{Two coordinates in $D$.}
On $D\otimes D$ the inverse dominates the compression of
$r_1+r_2+\sigma_0$ where
\[
 \sigma_0=
 \begin{cases}
  2a+(1/(2\sigma)-2)/\omega,&\text{linear case, }\sigma>0,\\
  2a+\xi,&\text{nonlinear case}.
 \end{cases}
\]
In the first case use $(\omega/(2\sigma))uv\ge
u+v+(1/(2\sigma)-2)/\omega$ for $u,v\ge1/\omega$ on the
two copies of $M_{j,D}^{-1}$. In the second case the inverse
is the sum of these two copies plus $\xi$. In the linear case
with $\sigma=0$ this part of the support is absent.

\paragraph{The finite radius test.}
The routine \code{geometry} in \code{kinetic.py} verifies
\begin{equation}\label{eq:radiuscheck}
 YrY+\frac{2YrDrY}{\sigma_0-a+b_*}\le b_* I+R_Y.
\end{equation}
When $\sigma=0$ in the linear case, restrict to $A$ and omit
the second term. In all other cases the denominator is positive.
Only the first omitted radial index in each angular channel
contributes to $YrD$. Use congruence by $F_0$ on its support
in the linear case and by $I_A\oplus M_{j,C}$ otherwise, to
clear the inverses. The program also checks \eqref{eq:vertex}
by congruence with $I+xR_V$ in the latter case.

There is no cross term of $r_1+r_2$ from $Y\otimes D$ to
$D\otimes Y$. If $D\otimes D$ is present, for each of the two cross terms with $D\otimes D$
use half the excess $\sigma_0-\epsilon$ on that space. On
the $Y$ coordinate this costs at most $2YrDrY/(\sigma_0-a+b_*)$.
Now \eqref{eq:mix} and~\eqref{eq:radiuscheck} give \eqref{eq:SH}.

\paragraph{Testing the distance.}
Use $d=|x_1-x_2|$ and put
\[
 D_1=\mathcal Yd\mathcal Y,\qquad D_2=\mathcal Y d^2\mathcal Y,\qquad
 E_d=\mathcal Yd\Pi_E d\mathcal Y .
\]
Define
\begin{equation}\label{eq:distance}
 \mathcal B=D_1+\frac{D_2-D_1^2-E_d}{\epsilon}
              +\frac{E_d}{\epsilon+\tau_*},\qquad
 W_0=\mathcal P^{(2)}w\mathcal P^{(2)},\qquad \mathcal Z=w\mathcal P^{(2)} .
\end{equation}
For every $z\in\mathcal Y$, $v\in\mathcal P^{(2)}$ and pair
state $\psi$,
\begin{align}
 \av{\psi,(w-S_H)\psi}
 &\ge 2\re\av{z+\mathcal Z v,\psi}-\av{z,\mathcal B z}
       -2\re\av{z,\iota_0v}-\av{v,W_0v} .\label{eq:dcharge}
\end{align}
Indeed, for $y$ in the form domain of $S_H^{-1}$ on its support,
expand $\norm{\sqrt w\,\psi-\sqrt d\,(z+\mathcal Z v+y)}^2\ge0$.
The term between $\mathcal Z v$ and $y$ vanishes since $d\mathcal Z v=v$.
For the other terms use $d\le r_1+r_2$, \eqref{eq:SH} and
\[
 2\re\av{y,dz}
 \le\epsilon\norm y^2+\tau_*\norm{\Pi_E y}^2
   +\av{z,(\mathcal B-D_1)z}.
\]
This last bound uses the full complement of $\mathcal Y$,
split at $\Pi_E$. The supremum of
$2\re\av{y,\psi}-\av{y,S_H^{-1}y}$ is $\av{\psi,S_H\psi}$.
This proves \eqref{eq:dcharge}. Hardy's inequality ensures that
the columns of $\mathcal Z$ are square integrable.

\subsection{Canceling high components}

The first and second kinds of positive forms in \eqref{eq:h}
play different roles here. First use only the second kind,
with coefficients $\alpha_{j,2}$ and $\beta_{j,2}$. For clarity
write $a_1=\alpha_{j,1}$, $a_2=\alpha_{j,2}$ and
$b_1=\beta_{j,1}$, $b_2=\beta_{j,2}$. All are positive in the
pair tests. We explain the basic construction before a
modification for eleven-electron fluorine.

View $\mathcal Z v$ as a tensor in the two ordered coordinates including
spin. For either index $i=j-1,j$, write $T_i$ for the transfer
of \eqref{eq:gram}, with zero values for $\ell\ge14$.
Let $Y'=Y-P$. Use the following linear tests on the first
coordinate of $\mathcal Z v$.
\begin{align}
 g_P(v)&=-(I\otimes P)\mathcal Z v, \notag\\
 g_Q(v)&=-\big[I\otimes(Y'+D/2-T_j/2)\big]\mathcal Z v .
 \label{eq:tests}
\end{align}
The corresponding linear amplitudes from \eqref{eq:dualH} are
\[
 d_P(v)=((D+T_{j-1})\otimes I)g_P(v),\qquad
 d_Q(v)=((D+T_j)\otimes I)g_Q(v).
\]
Use the same tests in the second coordinate. Their amplitudes
are $-\mathsf S d_P(v),-\mathsf S d_Q(v)$, where $\mathsf S$
exchanges the ordered coordinates. The minus sign follows
from antisymmetry of $\mathcal Z v$.

We spell out the second formula of \eqref{eq:tests}. The
component of the spectator in $D$ is taken at half amplitude
since the $DD$ output is shared between the two tests. The
component transferred from $D$ back to $Y'$ on the spectator
leg is canceled by the $-T_j/2$ term in tensor notation.
Equivalently, in a real coefficient basis, right multiplication
on the matrix of $\mathcal Z v$ uses the transpose of the operator in
the second tensor factor. With this convention the sum
\begin{equation}\label{eq:transfer}
 \mathcal T v=\mathcal Z v+(I-\mathsf S)(d_P(v)+d_Q(v))
\end{equation}
lies entirely in $\mathcal Y$.

To check the cancellation, the $DD$ part receives two
copies of $-\mathcal Z v/2$ on that block. On $D\otimes Y'$ the first
leg adds $-(D\otimes Y')\mathcal Z v+(D\otimes T_j)\mathcal Z v/2$ and the second
adds $-(D\otimes T_j)\mathcal Z v/2$. The $D\otimes P$ component cancels
in the first leg alone. The other cases follow by exchange.
The remaining $Y'\otimes Y'$ part is
$((Y'-T_j)\otimes(Y'-T_j))\mathcal Z v$. On outputs with at least one
primary orbital use $(Y-T_{j-1})\otimes(Y-T_{j-1})$ followed
by the output projection. Here $PT_i=0$.

Denote by $E_P(v)$ twice the cost of $g_P(v)$ in \eqref{eq:cost},
using index $j-1$, and by $E_Q(v)$ twice that of $g_Q(v)$ using
index $j$. The cost of a tensor is computed in the active leg
and summed in any orthonormal basis of the passive leg. We use
the matrix notation $E_P,E_Q$ as well. For example the
contribution from angular indices $\ell_1,\ell_2\ge14$ is
\begin{equation}\label{eq:angularcost}
 \frac14\int\left(\frac{r_1^2}{\eta_{\ell_1}}+
        \frac{r_2^2}{\eta_{\ell_2}}\right)|\mathcal Z v|^2
\end{equation}
in the sum over those ordered channels, all in $E_Q$.
For mixed channels use the estimate for each leg separately.
The input total orbital momentum $\Lambda$ is at most two, so
$|\ell_1-\ell_2|\le\Lambda$. When either index exceeds $20$,
both denominators can be replaced by $\eta_{21-\Lambda}$.
We include this upper estimate in $E_Q$.
Both costs are finite since $\mathcal Z v$, $r_1\mathcal Z v$ and $r_2\mathcal Z v$ are in
$L^2$, by Hardy's inequality in the other variable for each
radius. Tests can first be truncated on an orthonormal basis
of passive coordinates and then summed by Parseval's identity.

By scaling the two tests in \eqref{eq:dualH}, the total
cost to cancel all outputs outside $\mathcal Y$ is thus at
most $E_P(v)/a_2+E_Q(v)/b_2$. For an arbitrary pair $\psi$
let $u=\mathcal Y\psi$. On $\mathcal Y$ put
\begin{align}
 K&=\mathcal Y\cS(L_{j,1}\otimes Q)\mathcal Y,\notag\\
 L&=a_1\mathcal Y\cS(L_{j-1,1}\otimes P)\mathcal Y
      +b_1 K-S_Y,\qquad
 \mathcal F=W_0+E_P/a_2+E_Q/b_2 .
 \label{eq:LF}
\end{align}
The low terms involving $L_{i,1}$ commute with $\mathcal Y$
and are nonnegative before compression. Combining the preceding
estimates gives, for all $z,v$ as in \eqref{eq:dcharge},
\begin{align}
 \av{\psi,(w+\mathcal L_j-S_j)\psi}
 \ \ge\ &\av{u,Lu}+2\re\av{z+\mathcal T v,u}
    -\av{z,\mathcal B z}\notag\\
 &\quad -2\re\av{z,\iota_0v}-\av{v,\mathcal F v}.
 \label{eq:pbase}
\end{align}

\subsection{Three virtual electrons above a full shell}\label{sec:carpair}

For fluorine at $n=11$, $j=3$ we improve \eqref{eq:pbase} after summing
over pairs. The source with two primary members in the exposed
pair has ten primary electrons in all, so its primary space
is one-dimensional. This lets us exploit antisymmetry with
the third virtual electron without bringing a further unknown
coordinate into the pair tests.

\begin{lemma}\label{lem:carpair}
Let $\mathcal J:Q\to\mathcal K$ take the form domain of
a nonnegative one-body form $L_0$ annihilating $P$ into a
Hilbert space, with $\norm{\mathcal J f}^2=\av{f,L_0 f}$.
Let $B:\mathcal P^{(2)}\to\mathcal K\otimes Q$ be any bounded
map. In the component with three virtual electrons keep
$\gamma>0$ times the sum of $L_0$ on these electrons.
This dominates the sum, over pairs with one virtual spectator,
of the following form on the pair.
\begin{equation}\label{eq:carpair}
 2\re\av{(\mathcal J\otimes I)G_Q\psi_{QQ},B\psi_{PP}}
       -\gamma^{-1}\norm{B\psi_{PP}}^2 .
\end{equation}
Here $G_Q$ is $\sqrt2$ times the isometric inclusion of
$\wedge^2 Q$ into $Q\otimes Q$ and the subscripts indicate pair
components.
\end{lemma}

\begin{proof}
Write $x_3,x_1$ for the three- and one-virtual components.
Split a primary pair from $x_1$ by $c_{10}$, then apply $B$
to that pair. Write the resulting map in its last $Q$ factor
as $(B_l')_l$, leaving the eight primary spectators implicit.
With $a_i$ the virtual annihilation operators, complete the
square between
\[
 \sqrt\gamma (\mathcal J\otimes I)(a_i x_3)_i
 \quad\text{and}\quad
 \gamma^{-1/2}\sum_l B_l'a_l^*x_1 .
\]
The mixed term gives the sum of the first terms of
\eqref{eq:carpair}. Indeed $a_l a_i$ removes the two exposed
virtual electrons in that order, giving $G_Q$ on a normalized
pair, and $c_{10}$ supplies each unordered primary pair once.
As in \eqref{eq:crossed}, the squared norm of the second
vector is at most
$\gamma^{-1}\sum_l\norm{B_l'x_1}^2$. Here the crossed matrix
is positive since the source $\wedge^{10}P$ is one-dimensional.
This proves the cost in \eqref{eq:carpair}. The identity extends
to infinite $Q$ by finite sums in the creation field and
continuity. The maps $B_l'$ are square summable because their
source is finite dimensional.
\end{proof}

Take $\theta_1=0.86$, $\theta_2=0.90$ and write
\[
 \widehat b_a=(1-\theta_a)b_a,\qquad
 \gamma_a=2\theta_a b_a\qquad(a=1,2).
\]
In the ordinary pair test keep $\widehat b_a$ in place of $b_a$.
Each of the three virtual electrons has two virtual partners,
so the remaining one-body coefficient is exactly $\gamma_a$.
For $p_0=\iota_0^*u$ and arbitrary auxiliary maps
$Y_0:\mathcal P^{(2)}\to\mathcal Y$ and
$B_0:\mathcal P^{(2)}\to\mathcal P^{(2)}$, make the replacements below in
the right side of \eqref{eq:pbase}.
\begin{align}
 b_1\av{u,Ku}\quad &\longmapsto\quad
 \widehat b_1\av{u,Ku}
  +\gamma_1\big(2\re\av{u,KY_0p_0}-\av{Y_0p_0,KY_0p_0}\big),
 \label{eq:lowcar}\\
 \frac{E_Q(v)}{b_2}\quad &\longmapsto\quad
 \frac{E_Q(v-B_0p_0)}{\widehat b_2}
        +\frac{E_Q(B_0p_0)}{\gamma_2} .
 \label{eq:highcar}
\end{align}
In the second line the displayed costs are subtracted.

For \eqref{eq:lowcar} apply Lemma~\ref{lem:carpair} with
$\mathcal J=L_{3,1}^{1/2}$ and
$B p_0=\gamma_1(\mathcal J\otimes I)G_Q(Y_0p_0)_{QQ}$.
For \eqref{eq:highcar} let $\mathcal K$ be the completion of
the one-body form domain modulo null vectors in $L_{3,2}$.
The inequality \eqref{eq:dualH} represents the functional
$\av{Dg+Tg,\cdot}$ by a vector in $\mathcal K$ of squared
norm at most $\mathcal I_\ell(g)$, by scaling and the Riesz
representation theorem. Use in $B p_0$ the representing vector
of $\sqrt2\,g_Q(B_0p_0)$ with its passive coordinate. Its squared
norm is at most $E_Q(B_0p_0)$. The factor $\sqrt2$ together
with $G_Q$ gives both ordered linear amplitudes on an
antisymmetric pair. The ordinary test with coefficient
$\widehat b_2$ uses $g_Q(v-B_0p_0)$. By linearity these
amplitudes together cancel the same components as $g_Q(v)$.
This proves both replacements in the pair sum. Only the part
depending on $p_0$ uses Lemma~\ref{lem:carpair}.

\subsection{A finite comparison on pairs}

Write $L,\mathcal T,\mathcal F$ for the matrices in
\eqref{eq:pbase}, with the replacements just made in the one
exceptional case. Explicitly, \eqref{eq:lowcar} modifies $L$.
In \eqref{eq:highcar} replace $b_2$ in $\mathcal F$ by
$\widehat b_2$, add $\iota_0 B_0^*E_Q/\widehat b_2$ to
$\mathcal T$ and subtract
$(1/\widehat b_2+1/\gamma_2)\iota_0B_0^*E_Q B_0\iota_0^*$ from $L$.
Choose arbitrary linear maps $X:\mathcal Y\to\mathcal Y$ and
$V_0:\mathcal Y\to\mathcal P^{(2)}$ and set $z=Xu$, $v=V_0u$.
Then the lower matrix on $\mathcal Y$ is
\begin{align}
 Z_0={}&L+2\sym(X+\mathcal T V_0)
   -X^*\mathcal B X-2\sym(X^*\iota_0V_0)-V_0^*\mathcal F V_0,
 \label{eq:finalpair}
\end{align}
where $\sym(H)=(H+H^*)/2$. In \code{shorting.py} we propose
$W_j$ on $\wedge^2 A$ by a Schur complement of a slightly
decreased $Z_0$. Extend $W_j$ by zero and verify $Z_0-W_j\ge0$
on all of $\mathcal Y$. This includes a test of $Z_0\ge0$
for every symmetry absent from $\wedge^2 A$. When the whole
$\mathcal Y$ sector is absent, \eqref{eq:dcharge} with $z=v=0$
suffices. This proves \eqref{eq:w}. No guarantee about the
quality of an inverse used to choose a test is needed.

\section{Parameters for the lower bounds}\label{app:parameters}

The labels in Section~\ref{sec:calculation} specify both the
electron count and the choice of radial orbitals. In this
appendix all entries in a parameter list are exact integers
in units of $10^{-3}$.

\subsection{Distribution of the two positive forms}
Use the required number of entries in each list of scalar
parameters, repeating the last value as necessary. The neutral tests for carbon
and oxygen use the same parameters as the corresponding
$(Z+1)$-electron tests. For \eqref{eq:alpha} the entries are $1000 t_{j,a}$ starting
at $j=2$ and ending before $j=n$. At $j=1,n$ use $0,1000$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Job & $a=1$ & $a=2$\\ \midrule
B5 & $780,806,820$ & $930,950,950$\\
B6, N8 & $766,801,812,815,820$ & $930,956,955,950$\\
B7 & $700,690,735,750,773$ & $900,934,947,950$\\
B8, N10 & $726,720,736,750,773$ & $912,941,947,950$\\
\midrule
C7 & $753,784,801,814,820$ & $929,953,954,950$\\
C8 & $715,692,739,755,773$ & $902,936,943,954$\\
Ctilt & $715,722,759,770,787$ & $914,940,946,952$\\
C9 & $722,712,731,754,779$ & $909,932,945,950$\\
\midrule
O9 & $770,835,820,800$ & $940,973,965,950$\\
O10 & $695,683,734,751,766$ & $900,932,947,952$\\
Otilt & $700,700,740,765,780$ & $910,937,940,950$\\
O11 & $725,720,745,769,780$ & $907,933,945,950$\\
\midrule
F10 & $800,750$ & $950,750$\\
F11 & $650,830,830,770$ & $870,960,960,920,900$\\
F12 & $900,870,870,840,800$ & $970,980,970,950,920$\\
\bottomrule
\end{tabular}
\end{center}
\subsection{One-electron parameters}
The one-body parameters in \code{kinetic.py} and
\code{screen_data.py} use the same scale. Start at $j=1$, except in F12 where the
first index is two. For O9 the values of $1000\sigma$ in
\eqref{eq:linear} from $j=2$ on are $142,130,120,115,110$.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Job & Parameter & Successive values\\ \midrule
C7 & $a_j$ & $2350,2470,2740,3070,3620,4130,4900$\\
 & $c_j$ & $17,36,69,132,210,305,436$\\
 & $\omega_j,\tau_j$ & $127,120,116,116,114$ and $5610$\\
 & $\gamma_j$ & $0,670,558,466,431,391,370$\\
 & $b_j$ & $33,36,39,41,42,44,46$\\
\midrule
C8 & $a_j$ & $2360,2370,2530,2710,3100,3480,3930$\\
 & $c_j$ & $-84,-46,-19,21,82,167,217$\\
 & $\omega_j,\tau_j$ & $123,119,118,118,118,115$ and $4880$\\
 & $\gamma_j$ & $0,739,653,581,553,517,490$\\
 & $b_j$ & $35,36,36,37,39,42,44$\\
\midrule
Ctilt & $a_j$ & $2345,2372,2570,2870,3220,3590,3990$\\
 & $c_j$ & $7,7,30,67,118,177,240$\\
 & $\omega_j,\tau_j$ & $120$ and $5670$\\
 & $\gamma_j$ & $0,790,692,673,635,603,564$\\
 & $b_j$ & $18,17,23,25,29,31,33$\\
\midrule
C9 & $a_j$ & $2342,2365,2415,2555,2730,2960,3230,3610,4040$\\
 & $c_j$ & $-100,-92,-94,-56,-12,43,103,174,251$\\
 & $\omega_j,\tau_j$ & $120$ and $4780$\\
 & $\gamma_j$ & $0,735,724,675,641,601,587,570,536$\\
 & $b_j$ & $35,31,26,29,34,36,38,41,46$\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{cll}
\toprule
Job & Parameter & Successive values\\ \midrule
O9 & $a_j$ & $1545,1795,2000,2270,2630,3100$\\
 & $c_j$ & $25,53,95,172,260,380$\\
 & $\omega_j,\tau_j$ & $146,144$ and $4490$\\
 & $\gamma_j$ & $0,530,360,290,275,240$\\
 & $b_j$ & $75,65,71,74,75,80$\\
\midrule
O10 & $a_j$ & $1550,1540,1680,1885,2220,2430,2810$\\
 & $c_j$ & $-116,-61,-34,18,99,185,269$\\
 & $\omega_j,\tau_j$ & $150,140,138$ and $3480$\\
 & $\gamma_j$ & $0,733,668,618,561,535,511$\\
 & $b_j$ & $45,50,48,51,52,54,58$\\
\midrule
Otilt & $a_j$ & $1550,1560,1710,1870,2160,2460,2800$\\
 & $c_j$ & $9,12,45,89,160,235,318$\\
 & $\omega_j,\tau_j$ & $139$ and $4350$\\
 & $\gamma_j$ & $0,783,735,701,673,640,590$\\
 & $b_j$ & $20,20,26,30,34,37,40$\\
\midrule
O11 & $a_j$ & $1542,1564,1610,1687,1790,1950,2160,2430,2770$\\
 & $c_j$ & $-136,-128,-103,-69,-21,43,115,204,298$\\
 & $\omega_j,\tau_j$ & $139$ and $3470$\\
 & $\gamma_j$ & $0,713,732,656,630,615,595,568,550$\\
 & $b_j$ & $50,42,32,41,45,47,50,52,54$\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\small
\begin{tabular}{cll}
\toprule
Job & Parameter & Successive values\\ \midrule
F10 & $a_j$ & $1500,1900,2500,2950,3400$\\
 & $c_j$ & $34,85,170,280,390$\\
 & $\omega_j$ & $145,140$\\
 & $\sigma_j,\tau_j,s_j$ & $0$, $4700$, $1000$, respectively\\
\midrule
F11 & $a_j$ & $1420,1460,1620,1700,1820,2000,2400$\\
 & $c_j$ & $-106,-89,-62,-44,-21,23,80$\\
 & $\omega_j$ & $140,132,135$\\
 & $\sigma_j$ & $0,214,170,155,150,135$\\
 & $\tau_j,s_j$ & $3200$, $1000$, respectively\\
\midrule
F12 & $a_j$ & $1430,1460,1520,1580,1660,1750,1900,2050,2200,2400,2500$\\
 & $c_j$ & $-130,-90,-12,85,195,325,510,750,980,1350,1600$\\
 & $\omega_j,\tau_j$ & $138$, $3100$, respectively\\
 & $\sigma_j$ & $215,213,210,207,200,195,180,170$\\
 & $s_j$ & $458,488,520,502,490,510,530,550$\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Job & Parameter & Successive values\\ \midrule
B5 & $a_j$ & $3010,3200,3520,3870,4220$\\
 & $c_j$ & $110,135,176,222,279$\\
 & $\omega_j,\tau_j$ & $121,120,118$ and $5980$\\
 & $\gamma_j$ & $0,630,490,420,360$\\
 & $b_j$ & $35,39,43,45,48$\\
\midrule
B6 & $a_j$ & $2989,3123,3341,3740,4260,4910$\\
 & $c_j$ & $16,34,62,113,201,295$\\
 & $\omega_j,\tau_j$ & $117,111,110$ and $6295$\\
 & $\gamma_j$ & $0,698,591,517,450,394$\\
 & $b_j$ & $30,29,32,33,34,35$\\
\midrule
B7 & $a_j$ & $2963,3017,3162,3336,3701,4132,4725$\\
 & $c_j$ & $-84,-48,-23,16,66,134,218$\\
 & $\omega_j,\tau_j$ & $113,110,109$ and $5820$\\
 & $\gamma_j$ & $0,760,697,640,600,560,520$\\
 & $b_j$ & $30,27,30,31,32,33,34$\\
\midrule
B8 & $a_j$ & $2990,3020,3055,3191,3451,3760,4060,4480$\\
 & $c_j$ & $-119,-105,-77,-19,65,163,320,550$\\
 & $\omega_j,\tau_j$ & $115,111,109$ and $5750$\\
 & $\gamma_j$ & $0,675,738,733,681,632,590,545$\\
 & $b_j$ & $30,26,22,21,24,28,31,35$\\
\bottomrule
\end{tabular}
\end{center}

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Job & Parameter & Successive values\\ \midrule
N8 & $a_j$ & $1774,1854,2090,2411,2840,3331,3950,4610$\\
 & $c_j$ & $19,39,76,140,219,311,424,560$\\
 & $\omega_j,\tau_j$ & $140,130,130,129$ and $4850$\\
 & $\gamma_j$ & $0,653,550,420,384,360,320,300$\\
 & $b_j$ & $40,46,49,51,53,54,56,60$\\
\midrule
N10 & $a_j$ & $1785,1786,1821,1916,2044,2231,2461,2804,3150,3570$\\
 & $c_j$ & $-153,-135,-99,-22,80,189,311,499,705,935$\\
 & $\omega_j,\tau_j$ & $135,130,128$ and $4087$\\
 & $\gamma_j$ & $0,685,782,763,708,666,632,601,568,536$\\
 & $b_j$ & $40,40,34,34,37,39,41,43,46,49$\\
\bottomrule
\end{tabular}
\end{center}

\section{Integrals over the full radial and angular spaces}\label{app:integrals}

\subsection{Angular coefficients}

Use Condon--Shortley phases \cite{VMK}. For orbital labels
$a,b,c,d$ and total momentum $\lambda$ define
\[
 R(a,c,k)=\sqrt{(2a+1)(2c+1)}
 \begin{pmatrix}a&c&k\\0&0&0\end{pmatrix}.
\]
In coupled spherical harmonics the matrix element of the Legendre
polynomial $P_k(\hat x_1\cdot\hat x_2)$ is
\[
 \omega^{\lambda k}_{ab,cd}
 =(-1)^{a+c+\lambda}
 \begin{Bmatrix}a&b&\lambda\\d&c&k\end{Bmatrix}
 R(a,c,k)R(b,d,k).
\]
This follows by the addition theorem and the three-harmonic
integral. It is independent of the magnetic label. For a
nonzero term the two angular pairs have the same parity and
\[
 \max(|a-c|,|b-d|)\le k\le\min(a+c,b+d),\qquad
 a+c+k\equiv b+d+k\equiv0\pmod2 .
\]
No convergence estimate for a truncated multipole series is
needed for a fixed matrix element.

\subsection{One- and two-coordinate moments}

For convenience work with the unnormalized basis
$\xi_i=\sqrt{s_i}\phi_i$. The matrix of $1/x$ is
$A_{ij}=s_{\min(i,j)}/v$, by expanding in Laguerre polynomials
of parameter $v-1$. The kinetic matrix is
\[
 \frac{b^2}{2}
 \left[-\frac{s_i}{4}\delta_{ij}
    +\left(\ell+1+\frac{v\min(i,j)}{v+1}\right) A_{ij}\right].
\]
This also follows by multiplying on each side as in
\eqref{eq:tridiag}. The diagonal and upper off-diagonal of $r$
are $(2i+v+1)s_i/b$ and $-(i+v+1)s_i/b$. For $r^2$ include the
next index when multiplying these tridiagonal matrices and use
the inverse diagonal Gram matrix between them.

For two radial variables put $x=br_1$, $y=br_2$, and suppose
$x\ge y$. Writing $t=y/x$, the coefficients of $P_k$ for $w$
and $d$ respectively are
\begin{equation}\label{eq:wd}
 \frac b{x}t^k,\qquad
 \frac{x}{b}t^k\left(\frac{t^2}{2k+3}-\frac1{2k-1}\right).
\end{equation}
The first formula is the Legendre generating function. Multiply
by $d^2$ and use the three-term recurrence to obtain the second.
All powers in the finite matrix elements are nonnegative integers
after multiplication by the radial factors. Their elementary
moment is
\begin{equation}\label{eq:ordered}
 I(m,n)=\int_{x>y>0}\ee^{-x-y}x^m y^n\dd x\dd y
       =m!\sum_{j=0}^m\frac{(n+j)!}{j!\,2^{n+j+1}} .
\end{equation}
In particular \code{radial.py} can multiply integer polynomial
arrays before rounding once per radial multipole.

\subsection{Evaluation of the costs of the high-coordinate tests}

We detail the full radial sums in \code{completion.py}.
For a fixed output angular pair use $\mathcal Z$ for the two-coordinate
function $\mathcal Z v$ of \eqref{eq:distance}, and $\mathcal Z_f$ for its
projection on indices $0,\ldots,N$ in both coordinates.
Write $A(y)$ for the column of functions obtained by projecting
only the first coordinate onto these indices and $B(x)$ for
the column using only the second. Use rotated coordinates in
$Y$. The sums below use real columns and are polarized to
obtain matrix entries.

For $i=1,2$ write $K_i$ for the finite part of \eqref{eq:cost}
on coordinate $i$ and $R_i(r)=(c_1r+c_2r^2)/(1-\theta)$ for its multiplier.
Use $K_i=0$, $R_i(r)=r^2/\eta_{\ell_i}$ if $\ell_i\ge14$.
For the second leg put
\[
 J_2=\binom{I_{Y_2}}{-T_2^*/2},\qquad
 P'_2=J_2P_2J_2^*,\qquad
 Q'_2=J_2(Y_2-P_2)J_2^*-Y_2/4 .
\]
Here subscripts denote coordinates, and the transfer $T_2$ is
extended by zero through index $N$. For $P'_2$ use the data
at occupation $j-1$, and for $Q'_2$ the data at $j$. In
particular $P'_2=P_2$ since $P_2 T_2=0$.
For any finite matrix $F$ on the second coordinate set
\[
 \mathcal J_1(F)
 =\Tr(K_1 \mathcal Z_f F \mathcal Z_f^*)+
    \int R_1(r_1) B(x)^* F B(x)\dd x .
\]
The first-coordinate costs in \eqref{eq:tests}, before the
factor of two for the two legs, are
\begin{align}
 E_{P,1}&=\mathcal J_1(P'_2),\notag\\
 E_{Q,1}&=\mathcal J_1(Q'_2)
    +\tfrac14\left(\int A(y)^*K_1 A(y)\dd y+
          \int R_1(r_1)|\mathcal Z(x,y)|^2\dd x\dd y\right).
 \label{eq:finitecost}
\end{align}
Use data at $j-1$ throughout the first line and $j$ throughout
the second. Indeed, $g_Q$ takes half of every column with
spectator in $D$, and replaces the columns in $Y$ by the
columns with spectator operator $(Y_2-P_2)J_2^*$. Squaring
gives $Q'_2+I/4$. The first leg needs no projection before
computing \eqref{eq:cost}. This proves \eqref{eq:finitecost}.

The second-coordinate costs are obtained by exchange. In the
ordered angular basis the exchange phases at input and output
are equal by parity conservation. The program groups each
finite-by-finite term with the corresponding unweighted Gram
matrix and groups the term with $R_i$ on a projected spectator
with the opposite leg's weighted Gram matrix. The terms add
to \eqref{eq:finitecost} and its interchanged version. For
$\max(\ell_1,\ell_2)\ge14$ both $Y_i$ vanish whenever the
output contributes, since $|\ell_1-\ell_2|\le2$. In the
mixed cases such as $(12,14)$ use the full radial estimate
on the first leg and the angular one on the second.

\subsection{One unrestricted radial variable}

For an integer $k$ in \eqref{eq:wd}, projecting the first variable
of $w$ against a radial product $x^p\ee^{-x}$ gives, apart from
the factor $b$,
\[
 y^{-k-1}\int_0^y x^{p+k}\ee^{-x}\dd x
 +y^k\int_y^\infty x^{p-k-1}\ee^{-x}\dd x .
\]
The triangular conditions imply $p-k-1\ge0$. Expanding the
incomplete gamma functions and multiplying by the second
orbital gives each row function in the form
\[
 \ee^{-y/2}\big(C_0(y)+\ee^{-y}C_1(y)\big)
\]
with Laurent polynomials $C_i$. The negative powers cancel at
the origin in the sum. For the Gram products in
\eqref{eq:finitecost}, use the following linear rule for a
monomial $y^j\ee^{-sy}$ with $s=1,2,3$.
\begin{align}
 M_s(j)&=j!/s^{j+1} &&(j\ge0),\notag\\
 M_s(-m-1)&=\frac{(-s)^m}{m!}\big(H_m-\log s\big)
          &&(m\ge0),\qquad H_m=\sum_{i=1}^m 1/i .
 \label{eq:mom}
\end{align}
To justify the rule, multiply the whole integrand by $y^\epsilon$
and continue $\Gamma(j+1+\epsilon)s^{-j-1-\epsilon}$ from a
right half-plane. The integral is regular at zero in $\epsilon$.
The poles sum to zero, as do the terms with Euler's constant,
which are the same multiple of the residues. This proves the
formula for the sum. It also applies in \eqref{eq:ordered}
when $m$ is negative and $m+n\ge0$, by first integrating $y$.
\[
 I(m,n)=n!\left(M_1(m)-\sum_{j=0}^n M_2(m+j)/j!\right).
\]
This last rule evaluates the squared coefficients of $w$ with
one or two powers of radius.

\subsection{Infinite angular sum}

The numerator for the remaining angular tail in
\eqref{eq:angularcost} is the $\mathcal P^{(2)}$ matrix of $(r_1^2+r_2^2)w^2$
minus the squared projections through angular index $20$ in
both coordinates, with the same radial weights.
Set $u=(x^2+y^2)/(2xy)$. The only required Legendre coefficients
of $u/(u-z)$, $z=\hat x_1\cdot\hat x_2$, are $(2k+1)uQ_k(u)$
for $k=0,1,2$, with
\[
 Q_0=\log\frac{x+y}{|x-y|},\qquad Q_1=uQ_0-1,\qquad
 Q_2=\tfrac12(3u^2-1)Q_0-\tfrac32u.
\]
These follow by integration against $P_k(z)$. All powers that
multiply $Q_0$ in the complete radial integrals are nonnegative.
In the variables $x+y$ and $(x-y)/(x+y)$ the logarithm contributes
the moments $\int_0^1 t^j(-\log t)\dd t=1/(j+1)^2$.
Thus the entire angular remainder is computed by finite
arithmetic without extrapolating the last few partial waves.

\section{Angular reduction of the determinant spaces}\label{app:spin}

The finite problem commutes with orbital and spin rotations
and parity. We retain \emph{all} irreducible summands for the
lower bound. An index $(L,2S,p)$ records orbital momentum $L$,
twice the spin and parity $(-1)^p$. Its dimension is
$(2L+1)(2S+1)$. For a product use all orbital and spin triangles
and add parities modulo two. Matrices in the code act on the
multiplicity spaces. For fixed factor labels the second
multiplicity index varies fastest. An operator acting on one
factor is a direct sum of its matrices tensored with identities.

\paragraph{Exchange and recoupling.}
For a pair of labels $a,b$ coupled to $t$, exchanging the
factors contributes the phase
\[
 \epsilon=(-1)^{L_a+L_b-L_t+S_a+S_b-S_t}.
\]
For distinct radial orbitals the normalized wedge is the signed
combination $(|a,b\rangle-\epsilon|b,a\rangle)/\sqrt2$.
For identical radial and angular labels keep only the unit vector
when $\epsilon=-1$. This convention accounts for spin in
\code{pair_map}. The change of basis from $((ab)x)c$ to
$a((bc)y)$ at total momentum $d$ has coefficient
\[
 (-1)^{a+b+c+d}\sqrt{(2x+1)(2y+1)}
 \begin{Bmatrix}a&b&x\\c&d&y\end{Bmatrix}
\]
for each of orbital and spin angular momenta separately. Multiply
the two coefficients. The program \code{cgexact.py} evaluates the
Racah factorial sums as rationals times square roots, keeping signs
and rounding square roots by integer comparison.

\paragraph{Constructing $d_m$ and $c_m$.}
In $\pp_{m-1}\otimes P$ apply $d_{m-1}$ to the first factor,
recouple to the last two orbitals, then project these two onto
$\wedge^2P$ in the normalized pair basis. Write $V_m$ for the
resulting map. The projection onto $\pp_m$ is
\begin{equation}\label{eq:projection}
 R_m=\frac{2V_m^*V_m+(2-m)I}{m}.
\end{equation}
Indeed $2V_m^*V_m=(m-1)(I-\widetilde\tau)$, where
$\widetilde\tau$ is the compression of the last transposition.
The compressions of the $m-1$ transpositions exchanging the
last orbital with any earlier one are equal. The antisymmetrizer
on this space is $(I-(m-1)\widetilde\tau)/m$.
Choose orthonormal columns $U_m$ spanning $R_m$. Then
$d_m=\sqrt m\,U_m$ and $c_m=V_md_m/\sqrt2$. The last factor
accounts for the two orders of splitting off the pair.
At $m=1$ take $R_1=I$. These formulas generate all the primary
spaces in \code{coupling.py}.

\paragraph{Pair extraction for \eqref{eq:trial}.}
For the virtual orbitals, the analogue of \eqref{eq:projection}
uses the first two positions. At order two use the normalized
wedge basis above. At orders three and four use the projection
separately on each allowed multiset of radial labels. It acts
within each multiset, since a permutation preserves the labels.
The removal rule ensures that no term of the projection is
lost in the preceding order. The two maps now split off the
first virtual orbital or the first virtual pair. These are
the maps in \code{virtual.py}. At order four we need only
the angular labels that can couple with $s-4$ primary electrons
to give the total label of the trial state.

Fix the numbers $m,k$ of primary and virtual spectator electrons
with $m+k=s-2$. For $j=0,1,2$ take $2-j$ primary orbitals
from the right of the primary determinant and $j$ virtual
orbitals from the left of the virtual determinant. Use the
identity for zero removals. The resulting order is
\[
 \underbrace{P^m}_{a}\quad
 \underbrace{P^{2-j}}_{b}\quad
 \underbrace{V^j}_{c}\quad
 \underbrace{V^k}_{d} ,
\]
with exterior powers understood in this display. The middle
blocks are the extracted pair. Moving this pair past the
$k$ remaining virtual orbitals contributes $(-1)^{2k}=1$.
Hence the three maps enter with the same sign. They share
the spectator space, and their pair components can interact
through $J$.

Here is the recoupling used by \code{rec4} in \code{witness.py}.
The letters above also denote angular labels. At fixed total
label $t$ change the bracketing
\[
 ((ab)_x(cd)_y)_t\ \longrightarrow\
 ((ad)_w(bc)_h)_t .
\]
First couple $x$ and $c$ to $z$, then $b$ and $c$ to $h$.
In the resulting product $((ah)_z d)_t$, couple $h$ and $d$
to $u$, interchange them with the exchange phase, and finally
couple $a$ and $d$ to $w$. Sum over $z,u$. Each change uses
the real coefficients above, transposed for a reversed change.
The remaining labels $(m,k,w,h)$ identify orthogonal blocks.
Within a block $J$ acts only on the pair multiplicity.

\section{Certification details}\label{app:errors}

The small matrices and the radial moments use integer arithmetic.
The large matrices use operator-norm enclosures. In particular,
a matrix inverse or an eigensolver used to propose a witness
need not return any guaranteed digits. We detail the transition
between the two types of arithmetic since an error that is small
on a typical entry need not be small on an entire shell.

\subsection{Radial rotations and finite certificates}

The input arrays specify directions in normalized Laguerre
coordinates. In the unnormalized basis the program constructs
columns $F$ with denominator $2^{240}$. With
$S=\diag(s_i)$ it checks
\[
 \norm{F^*SF-I}_\infty\le2^{-135}
\]
in the maximum absolute row-sum norm. This includes the diagonal
extension to $N+1$ columns in the lower calculation. The exact
radial coefficients in the proof are $F(F^*SF)^{-1/2}$. By polar decomposition
the change as an operator into the one-body Hilbert space is at
most $\delta=2^{-134}$. The correction does not mix the initial
$Y$ block with higher indices. Any changes of sign or basis
introduced by the numerical proposals are therefore harmless.

Here are bounds for translating the rotation error into moment
errors. On the first 96 functions in every channel used with
radial tests, the operator norms of $r$ and $\nabla$ into the
full space are at most $2^7$ and $2^8$ respectively. For the
first bound use the absolute row and column sums in the normalized
tridiagonal matrix, including the next row. For the second use
twice the trace of the kinetic matrix given in Appendix~\ref{app:integrals}.
Indeed this trace bound for $\norm{\nabla}^2$ is
$b^2\sum_{i<96}(1/4+i/(2\ell+3))<2^{16}$.
The finite compression of $h$ has norm below $2^{19}$ by the
same bound and Hardy's inequality. On products of these spaces,
\[
 \norm w\le2^{10},\qquad
 \norm{r_i w}\le2^{16}.
\]
For $w$ apply Hardy's inequality about the other electron, and
for $r_iw$ apply it to the coordinate different from $i$.
These estimates apply before projection to any output channel.
The same bounds for an individual multipole follow from
$\abs{P_k}\le1$ and $1/\max(r_1,r_2)\le1/r_i$.
An error in a multilinear matrix element can now be estimated
by changing its factors one at a time.

The fixed point unit for the small matrices is $2^{-160}$.
Moments of $h,r,r^2$ in \code{basis.py} use exact rational
arithmetic up to the final rounding, before allowing for
the polar change. The operator errors in these three matrices
are less than $2^{-110}$, using the bounds just given.
In particular $J$ has error less than $2^{-124}$ from
the $r$ estimate.

\paragraph{Interval moments.}
For $Z<9$ the routine \code{moments} in
\code{profiles.py} integrates
powers on $[0,L]$ against $\ee^{-x}$ by
\[
 M_p(L)=p!\left(1-\ee^{-L}\sum_{i=0}^p L^i/i!\right).
\]
For $0<L<80$ sum the series for $\ee^L$ through term $1200$
and use twice the last term as an upper bound on the remainder.
The program verifies a width of $2^{-512}$ for each moment
through order $246$. The sums of absolute radial polynomial
coefficients are below $2^{100}$ on the full test space.
Thus these widths contribute less than $2^{-310}$ to an
integral of a product of two orbitals against any of the powers $r^i$, $0\le i\le5$, since $b>1$.

For the two functions $F=p-g_0$ and $rF^2$ in
\eqref{eq:Hrad}, the rounded moments on intervals starting at
zero are combined using the rational coefficients of the
multipliers. In \eqref{eq:twelve}, $F$ is piecewise quadratic.
At most four intervals and powers through five are needed,
with all coefficients in the formula for $F$ below eight in
absolute value. The bounds $|F|\le 1$ and $rF^2\le 21$ give
operator errors below
$2^{-126}$ including the polar change and final rounding to
units $2^{-160}$. For $\lambda>0$ the checks $d>10^{-4}$
and $X>50$ imply $\lambda^{-1}<2^8$. Using $\norm J\le2^7$,
the error in \eqref{eq:Hrad} before any intentional decrease
is below $2^{-100}$ in operator norm. Here the charge matrices
on the finite block are taken at their verified lower values.

\paragraph{Fluorine.}
The routine \code{moments} in \code{annulus.py} encloses all
$0\le p\le212$ in units $2^{-512}$. It uses the same
exponential series and remainder bound. The program verifies the width of
each final moment enclosure by rational comparison.
The sums of absolute radial polynomial coefficients are below
$2^{100}$ on the full radial test space, and $2^{90}$ for
the primary shell. The additional coefficient sum for the
directional test in Section~\ref{sec:removal} is below $2^{10}$
after scaling the radius. Even after rounding these moments
to the same units the resulting errors per matrix entry are
below $2^{-290}$ before the fixed point rounding.
The polar change in the compressed directional multiplier is
below $2^{-120}$ in norm since its absolute value is below $256$.
The $2^{-80}$ diagonal allowance dominates all these errors.
For the Ky Fan checks in \code{check_gains} the five-dimensional
Gram comparison subtracts four fixed point units after rounding
the candidate residual to nearest, more than the maximum row
error of $5/2$ units.

For \eqref{eq:Hrad} the matrices of $F$ and $rF^2$ are obtained
from such interval moments by dyadic and rational combinations
of powers up to five. The only weights before restricting to
bounded intervals are the constants $p$ and $p^2$ on
$[0,6]$. For example on $6\le r<12$ in the twelve-electron
test put $a=0.145\nu_j(r)$. Then
$F=p-a+(a/3+0.145/72)r-ar^2/36$.
Entry errors from the finitely many fixed point roundings are
below $2^{-146}$. For the polar changes use $|F|\le2$,
$rF^2\le 50$. The corresponding operator errors in $F_{<<}$
and $(rF^2)_{<<}$ are below $2^{-124}$. In \eqref{eq:Hrad}
$\lambda^{-1}<2^8$ when used, by $d>10^{-4}$ and $X>50$.
Using $\norm J\le2^7$, the product error and all preceding
errors in $H_\ell$ are together less than $2^{-100}$ in
operator norm.

\paragraph{Directional coefficients for $Z<9$.}
The routine \code{reduced_moments} in \code{flux.py} uses
$L=0.7 Z b$ with the cutoff $b=b_i$ or $R$ of Section~\ref{sec:vacancies},
$20<L<125$, and computes
\[
 m_j=\int_0^L (x/L)^j\ee^{-x}\dd x,\qquad
 m_{j-1}=(L/j)(m_j+\ee^{-L}).
\]
Start with $0\le m_{1300}\le1$. For $\ee^L$ the sum through
term $700$ is a lower bound and adding the last term gives an
upper bound. With outward rounding at denominator $2^{896}$,
the program verifies width $2\cdot2^{-576}$ at every required
index. The angular polynomials have coefficient sum below
$4096$ before rounding to $2^{-576}$. The sum for each
primary radial polynomial is below $2^{40}$. In the contraction
the two radial powers supply $L^i$ for $i\le50$, bounded by
$2^{350}$. Thus before the final fixed point rounding the
error per entry is below $2^{-120}$, even allowing a factor
of $32$ for the angular combinations and for rounding.
For the polar change use the bound $4096$ on each compressed
angular integrand after angular integration. The $2^{-30}I$
in both endpoint bounds covers these errors. In the Gram check
for the step potential with $m=6,7,8,10$ the program subtracts
five fixed point units, and in \code{check_gains} four units, after
rounding a five-dimensional residual to nearest. The maximum
row error is $5/2$ units.

\paragraph{The matrix of the derivative tests.}
The polynomials $U_a/\sqrt b$ in \eqref{eq:pulse} have
degree at most four on each cell, with coefficients below
$2^{28}$ in absolute value. The scaled moments now needed are
\[
 \int_0^{2y}x^i\ee^{-x/2}\dd x=2^{i+1}M_i(y),\quad
 14<y<63,\quad 0\le i\le130.
\]
Use the exponential series through term $800$ as before.
At denominator $2^{1550}$ the routine \code{moments} of
\code{pulse.py} propagates lower and upper bounds by
$M_i=iM_{i-1}-y^i\ee^{-y}$ and checks the scaled moments to
within two units of $2^{-448}$. The entries of $U$ in the
Laguerre basis through the boundary row $N$ use these moments
and coefficients rounded with unit $2^{-1600}$.
Since $2^{131}130!<2^{870}$ and at most $206$ cells contribute,
the resulting entry errors are below $2^{-290}$ before final
rounding and the polar correction. The integrals of products
of the test polynomials for $H$, $U^*rU$ and $U^*r^2U$ are
rational and rounded with unit $2^{-448}$ per cell. The
operator errors of these last three matrices after conversion
to $2^{-160}$ are less than $2^{-148}$.

The row sums of absolute values of these Gram matrices
are at most $2^{27}$. Since $r\ge5$ on the support, $\norm U$
is at most $2^{13}$. Thus the matrix of the projections of
$U$ has error less than $2^{-120}$ including the polar change.
The matrix $K_\ell^0$ has norm at most $2^{10}$ and error
below $2^{-112}$ by the $J$ estimate, $y_0<c_2<1/16$,
$c_1<1/16$ and rounding in the boundary terms. For example
$\norm{J^2-\widetilde J^2}\le(2^8+1)\norm{J-\widetilde J}$
for the computed $\widetilde J$. In $\mathcal B$ this costs
at most $2^{-112}(2^{13}+1)^2/\theta$, and the two occurrences
of the projection cost together at most
$2^{-120}2^{10}(2^{14}+1)/\theta$. Hence
$\mathcal B$ has error less than $2^{-82}$. The dyadic
matrix $X_0$ is checked to have Frobenius norm below $2^{14}$.
The program subtracts $2^{-48}I$ in \eqref{eq:pulse}, larger
than the combined error $2^{-82}2^{28}+2\cdot2^{-120}2^{14}$
and the final rounding together.

\paragraph{Checking the matrix inequalities.}
The finite entries of $M_C,M_D,\chi,R_V,D_j^V,u_j,L_1,T,G_\ell$
are dyadic choices. Positivity is proved by subtracting a rational
Gram matrix and checking positive diagonal and strict diagonal
dominance in integers. The code checks both row and column norms
of the finite certificates in \eqref{eq:gram} and \eqref{eq:cost}.
They are below $2^{10}$, and those of $T$ are below $64$.

For a positive definite matrix $M$ the test $M-MRM\ge0$ gives
$M^{-1}\ge R$. The routine \code{geometry} uses this in
\eqref{eq:Mhigh} and tests \eqref{eq:radiuscheck} by the
congruences described there. The radius matrices have error
below $2^{-124}$, the factor $2/(\sigma_0-a+b_*)$ is below
one, and all congruence matrices here have norm at most one.
Rounding $2\sigma M_C/\omega$ contributes less than $2^{-152}$
in norm. Thus, using $\norm r\le2^7$ on the finite columns,
the uncertainties are below $2^{-100}$.

In the test of \eqref{eq:vertex}, the congruence matrix
$I+xR_V$ is rounded with operator error at most $2^{-152}$,
and $\norm{R_V}\le2^{15}$, $\norm{D_j^V}\le1$.
The product errors are less than $2^{-120}$. In the test of
$L^2\ge A_0^2$ used to bound $\widehat M$ from below, only
$A_0$ is rounded before squaring and $\norm{A_0}\le1$.
The diagonal allowances $2^{-80}$ in these comparisons, in
the returned lower bound for $\widehat M$ when $\gamma_j>0$,
and in the tests of $H_\ell$ and $u_j+cA$ therefore suffice.
Rounding $K_\ell$ after multiplication by $1/(1-\theta)$
still gives error below $2^{-112}$, using $1/(1-\theta)<2$
and the sharper bound $2^{-116}$ from the $J$ product for
$K^0_\ell$.

\subsection{Precision of the Coulomb tests}

We give details of the bounds before the final rounding to
binary64 input matrices. In the next two moment calculations
the row precision $a$, kernel precision $b$ and magnitude exponent $c$
depend on the implementation. They are
\[
 (a,b,c)=(360,540,164)\quad\text{in fluorine},\qquad
 (a,b,c)=(396,592,196)\quad\text{otherwise}.
\]
Here $b$ is a bit count independent of the Laguerre scale.

\begin{enumerate}
\item For \eqref{eq:wd}, the radial matrix for each multipole
is rounded only after all monomial cancellations. The scaled
integer bound on each of its entries is $2^{15}$ in physical
units. Angular coefficients have error at most $2^{-160}$
by signed integer square roots. With fewer than 32 multipoles
per matrix element, the error from these steps and the
polar changes above is below $2^{-100}$ per entry. For $d^2$
use the one-coordinate matrices and the coefficient of $P_1$
in $r_1^2+r_2^2-2r_1r_2P_1$.

\item In \eqref{eq:mom}, use the first 700 terms of
$2\sum_{j\ge0} t^{2j+1}/(2j+1)$ with $t=(s-1)/(s+1)\le1/2$.
Round each term down at denominator $2^{1280}$. The geometric
remainder plus the rounding error is less than $2^{-1260}$.
In $I(m,n)$ with $m<0$, $n\le96$, the amplification of the log
error is bounded by $96!\ee^4$ from the factorial sum.
The program rounds the two-coordinate kernels for squared
Coulomb moments at denominator $2^{b}$. Each of the four
input polynomials has coefficient sum in absolute value below
$2^{60}$, checked in \code{angular_tail.py}. Hence these
kernel errors contribute less than $2^{-280}$ before the
rounding of the contracted moment at denominator $2^{160}$.

\item For the Laurent calculation in \code{moments.py}, scale
each coefficient of $y^j\ee^{-d y}$, $d=0,1$, by a power of
two $w_{dj}\ge1$ and divide the corresponding moment matrix
by the two scales. For $j>0$ use the power of two given by
the bit length of $\lfloor(2j)!/(2d+1)^{2j+1}\rfloor$, halved
and rounded up as the exponent. Take $w_{dj}=1$ for $j\le0$.
The size of a scale does not enter the following argument.
The code checks the required bounds on the scaled arrays.
A row has length at most 400, absolute sum below $2^{c}$
and entries rounded at denominator $2^{a}$. The matrices of
moments, including the weight $y$ or $y^2$ when needed, have entries
below $2^{24}$ in absolute value and error at most $2^{1-b}$
after rounding. The intermediate product of a row and the
moment matrix is rounded at denominator $2^{a}$ before the
last dot product. With $\epsilon=400\cdot2^{-a}$ and
$B=2^{c}+1$, the total error of a Gram entry is bounded by
\[
 2\epsilon B\,2^{25}+2^{1-b}B^2+2^{-a}B+2^{-160}
 <2^{-150}.
\]
This calculation treats the rotated columns and the rounded
angular coefficients as given. Their Laurent sums remain
regular at zero for every choice of these coefficients.

\item We record a combined bound for \eqref{eq:finitecost}.
In any output channel, the norms of a true column and of its
product with a radius are bounded by $2^{10}$ and $2^{16}$.
Replacing the two input factors changes their tensor product by
at most $3\delta$. Each projection onto a family of finite
test orbitals costs at most another $\delta$ times the norm of
the function being projected. The input momenta are $0,1$,
so there are at most two multipoles for each output and input.
Allowing also for their errors and the rounding above, the
unweighted column errors in the radial $L^2$ norms, or in
Frobenius norm for $\mathcal Z_f$, are bounded by $2^{-119}$. With
a radius the corresponding bound is $2^{-113}$.
In these statements the projected functions are compared
before taking the Gram products, with the separate entry
error $2^{-150}$ allowed in the products.
For the row Gram matrices the errors in physical units are
below $2^{-93}$ in trace norm, including moments with one
or two powers of radius. Indeed the partial trace of a
rank-one tensor has trace norm at most the product of the
two vector norms. The entry error contributes at most
$96^2\cdot2^{-150}$ after converting $y,y^2$ by $b,b^2$.
The same bounds apply to the scalar squared moments.

In \eqref{eq:finitecost}, $\norm{K_i}<2^{10}$,
$\norm{P'_i},\norm{Q'_i}<2^{11}$. The latter are formed by
integer products of the certificates. For example, the
$K_i$ error in the first trace contributes at most
$2^{-112}2^{11}(2^{10}+1)^2$, and replacing $\mathcal Z_f$ costs at
most $2^{10}2^{11}2^{-119}(2^{11}+1)$. The unweighted
and weighted Gram terms each have error less than
$2^{-93}2^{11}$ per moment before applying their scalar
coefficients. These coefficients are at most one.
There are at most $21^2$ ordered angular pairs in the
explicit squared moments and one full angular remainder.
The remaining products in \code{completion.py} are integer
products through each rounding to units $2^{-160}$.
Even allowing a factor of two for the exchanged leg and all
these terms, the error per entry of $E_P,E_Q$ is below $2^{-58}$.
For $\mathcal T$ one only needs $\norm{Y-T}\le65$ on
each leg and the $\mathcal Z_f$ error. For $W_0$ use the finite
multipoles as above.
\end{enumerate}

The final dyadic rounding units are $2^{-48}$ for
$D_1,w,\mathcal T,W_0,E_P,E_Q$, and the distance entries used
to compute $E_d$, except that boron uses $2^{-46}$ for $D_1$
and the distance entries in $E_d$.
The units are $2^{-42}$ for $D_2$ and the one-body
energies. Half a unit covers this last rounding and the preceding
errors fit within the other half. The dyadic numerators are
checked to fit within 53 bits.

In \code{pair_lifts} the two unscaled kinetic matrices
use $2^{-41}$ radial units with at most $48$ entries per
row or column. Each addition of two lifted entries has
absolute rounding error below $2^{-40}$ since the result is
below $2^{12}$ in magnitude. We use $2^{-32}$ for their
operator errors. The terms of $S_Y$ use $2^{-48}$ radial
units. In the linear case the only two nontrivial factors in a tensor
product are $\chi,M_C$ or $M_C,M_C$, with
$\sigma/\omega<2$ and $\norm{M_C}\le0.15$. In the other
tests each nontrivial factor multiplies a coordinate projection.
The checks give $\norm{D_j^V}\le1$, and the computed
$\widehat M_C$ is rounded before multiplying by a coordinate
projection, with no other nontrivial factor.
On $C\otimes C$ one must include the scalar subtraction
$b^B$ in each ordering. The error per ordered entry is below
$2^{-45}$, allowing for these additions and the rounding of
the scalar. After summing the two orderings, at most
$2\cdot24^2$ entries contribute in any row or column, so
the allowance $2^{-34}$ suffices.

\subsection{Primary-shell isometries}

In \eqref{eq:projection} use fixed point arithmetic with unit
$2^{-160}$ for the Wigner coefficients and matrix products.
The program constructs trial columns $\widetilde U$ with
\[
 \norm{\widetilde U^*\widetilde U-I}_\infty\le2^{-120},\qquad
 \norm{\widetilde U\widetilde U^*-\widetilde R_m}_\infty
     \le2^{-120}.
\]
The exact choice of $U_m$ is the polar factor of
$R_m\widetilde U$. For clarity let $e_{m-1}$ bound the operator
error of the preceding $d_{m-1}$ and put $\epsilon=2^{-120}$.
All intermediate orders here are at most $512$. Since
recoupling is unitary and projection onto the normalized wedge
has norm one, the error of $V_m$ is at most
$e_{m-1}+2^{-142}$. In fact each coefficient error matrix has
norm at most $512\cdot2^{-160}$ and
$\norm{d_{m-1}}=\sqrt{m-1}$. The same product bound in
\eqref{eq:projection} gives
$\norm{R_m-\widetilde R_m}\le4e_{m-1}+2^{-138}$.
Thus $\norm{(1-R_m)\widetilde U}\le4e_{m-1}+3\epsilon$.
The Gram error of $R_m\widetilde U$ is bounded by $\epsilon$
plus the square of the latter estimate. Its polar correction
is at most this Gram error. These estimates, with $R_1=I$, give
\[
 e_0=0,\qquad e_m\le16(e_{m-1}+\epsilon),\quad 1\le m\le10 .
\]
In particular the columns are independent after projection.
The dimension check over all labels gives $\binom{10}m$, proving
completeness. Both $d_m$ and $c_m$ have errors below $2^{-74}$
before rounding. The code uses $2^{-50}$ per entry after
rounding. For a recoupling matrix acting on larger multiplicity
spaces the row and column counts are at most 64, including entries
rounded to zero. The error allowance is $2^{-44}$ in operator norm.
For normalized pair embeddings at most two entries occur per row
or column, giving the allowance $2^{-49}$.

The same argument applies in \code{virtual.py} within each
allowed occupation. The initial pair map is explicit. The program
checks the two residuals for every following occupation block,
of order at most $1024$. In these products recoupling has at most
$64$ terms per row and column, since one of the three factors
is a single orbital with $\ell\le5$ and spin $1/2$.
The polar argument proves completeness within each block.
Indeed, a missing unit vector in the range of $R_m$ would be
orthogonal to $R_m\widetilde U$ and hence to $\widetilde U$.
This contradicts $\norm{R_m-\widetilde U\widetilde U^*}<1$.
The occupation blocks are orthogonal on both sides. Thus the
rounded one- and two-removal maps have errors at most $2^{-40}$
in operator norm, including entries rounded to zero.

\subsection{Large-matrix inequalities}

The remaining operations use binary64 arithmetic with rounding
to nearest. We state the numerical assumptions to make the
calculation reproducible. Scalar operations have the usual
round-to-nearest error with unit roundoff $u=2^{-53}$ and
gradual underflow. Matrix products use ordinary dot products,
allowing fused multiply-add and any summation order. In the
\texttt{-{}-loops} run, \code{products.py} implements the products
in the enclosures by explicit loops without fast-math
reassociation. Without this option one needs a BLAS and
sparse library using ordinary binary64 dot products. The
optimized routines for trial vectors and linear solves can be
used in either mode.

A pair $(X,e_X)$ encloses a matrix within operator norm $e_X$
of its stored center. An absolute entry bound $d$ on $s$
potentially affected entries gives radius $d\sqrt{s}$.
For a center let $m(X)$ bound the operator norm of its entrywise
absolute value. The code uses the smaller of the Frobenius norm
and the geometric mean of the maximum row and column sums, or
just the latter for sparse matrices. For a product of centers
with at most $k$ summands per entry use radius
\begin{align}
 e_{XY}={}&4(k+1)u\,m(X)m(Y)
           +e_Xe_Y+e_Xm(Y)+m(X)e_Y .
 \label{eq:round}
\end{align}
Indeed the entrywise rounding error in a dot product is at most
$2ku/(1-2ku)$ times the sum of absolute products, up to
underflow. Matrix dimensions do not exceed $2^{24}$.
For a dense dot product of length $n>48$ in loop mode, group
terms in groups of at most $32$ before adding the group sums.
Then $k=32+\lceil n/32\rceil$ suffices since the product of
rounding factors along any summand has the corresponding
depth. For sparse matrices the code uses the smaller of the available
row and column support bounds. A direct sum of operators acting
on distinct tensor blocks uses their maximum norm and maximum
error. This also proves \eqref{eq:round} for the batched block
multiplications in \code{evaluate}.

For addition take $e_X+e_Y+4u\,m(\mathrm{fl}(X+Y))$, using
the relative error with respect to the rounded result.
For a scalar $t$ rounded to relative error at most $4u$ take
$|t|(e_X+8u\,m(X))$. The scalar factors used in the calculation
are rationals, binary numbers or $\sqrt2$. For a general
assembly of blocks, sum their radii.
The function \code{up} increases bounds by a relative $10^{-5}$
and adds $10^{-100}$. This covers rounding of the scalar
bounds themselves, including the positive sums for norms with
at most $2^{28}$ terms, since
$2^{29}u/(1-2^{29}u)<10^{-7}$. Underflow in a single operation
contributes at most $2^{-1074}$ in addition to the relative
bound. Even $2^{30}$ such errors before a norm or square root
are covered by the absolute allowance. For the dyadic floor
in \eqref{eq:floor} the program subtracts $2^{-17}$ before
rounding to units $2^{-20}$ and compares the resulting
floor to the rational combination of the two inputs.

For a symmetric enclosure the code obtains a concrete lower
matrix by subtracting its radius and a rounding allowance
$8u\,m(X)$ on the diagonal. This is used after
\eqref{eq:finalpair} and \eqref{eq:step}. A spectral test
$Y\ge bI$ uses a scalar $a>b$ and any proposed factor $L$.
The check is
\[
 a-\norm{Y-aI-LL^*}>b ,
\]
with all errors included and an allowance for the final
subtraction. The right side of \eqref{eq:residual} uses the
verified positive floor~\eqref{eq:floor}. In particular the
preconditioner has no role in the proof of positivity.

\paragraph{Exchange corrections.}
For \eqref{eq:crossed}, the product of two columns of the trial
map with $S$ is first computed at a fixed intermediate angular
label $a$ of $\pp_m\otimes V$. The contraction pairs the two
values of $a$ by the identity on magnetic quantum numbers.
The two remaining virtual labels $u,v$ are exchanged between
the input and output indices of the resulting matrix.
For fixed source and target primary labels $c,e$ this is
a reshaping of the multiplicities followed by the change
\[
 ((a u)_c v)_t\ \longrightarrow\ ((a v)_e u)_t .
\]
Couple $u,v$ first, interchange with their phase, then reverse
the recoupling in the exchanged order. Its scalar coefficient
is computed in \code{move} with at most $128$ integer products
of two recouplings. The allowance after rounding is $2^{-49}$.
Reshaping preserves Frobenius norm. For an error matrix of
size $p\times q$ and norm bound $e$ a bound on this norm is
$\sqrt{\min(p,q)}\,e$. The program adds the resulting errors
over the reshaped blocks, including the errors in multiplying
by the scalar and accumulating the sum.

For \eqref{eq:gain}, the program \code{pauli.py} uses the same
reshaping rule for vectors, summing squared errors on orthogonal
blocks. In \code{Gate.orthogonal} it applies the recoupling,
then $\Pi$, then the inverse recoupling. The input error in
the middle step propagates with norm one by the exact projection
identity. The trial columns $X$ of \eqref{eq:reserved} are
binary64 choices. Their adjoints are applied with a common
norm bound across all spectator labels. In bounding the inverse
in \eqref{eq:rank}, include any positive addition
\eqref{eq:gain} inherited from the previous step in the residual,
and use the original floor \eqref{eq:floor}. For the resulting
upper matrix $D_0$, choose $C$ and check
$I-CD_0 C^*\ge0$. Then $C^*C$ can be used in place of
$D_0^{-1}$ in the lower bound by the contraction
$C D_0^{1/2}$. Equivalently one may apply Cauchy--Schwarz
directly to $CL^*$ in \eqref{eq:rank}. This latter argument
does not require $L$ to have independent columns.

\paragraph{Checking the trial energies.}
The code generates a candidate by a preconditioned subspace
iteration. For \eqref{eq:trial} it checks the form directly on
the resulting binary64 vector $v$, with $\norm v\le2$.
We bound the error in the sparse map $T$ before applying $J$.
The four-factor recoupling uses products of four fixed-point
coefficients and a signed sum over the intermediate labels.
There are fewer than $2^{16}$ summands since orbital momenta
in these products are at most 24 and spins at most 5. One can
also count $z$ from coupling to the extracted orbital or
pair, and $u$ from coupling to the pair. The sum is taken
in integers before rounding. Each resulting coefficient is
within $2^{-49}$ of its exact value. For fixed labels of
the four factors the recoupling has at most $1024$ rows
and columns, checked for the blocks used by the program.
Its operator error is at most $2^{-39}$, including coefficients
rounded to zero.

For each $j=0,1,2$ the corresponding part of $T$ is an
orthogonal sum over spectator counts. Within such a block
it factors into the two removal maps on separate coordinates
and the recoupling. The former have norms at most $7$ and
$3$, and their product has norm at most $7$ by the binomial
normalizations. Combining their $2^{-40}$ errors with the
recoupling error gives less than $2^{-35}$ for the block.
The three parts together, acting on $v$, therefore incur
error less than $2^{-30}$. Each entry retained in a sparse
matrix $R$ is a single product of three numbers, with
roundoff bounded by $4u$ times its stored absolute value.
In \code{certify} the code adds this allowance and the
dot-product errors \eqref{eq:round} for all pieces of $Tv$.

Let $e$ bound the resulting vector error. The code evaluates
the quadratic form of $I\otimes J$ on the stored vector,
including the radii of the matrices $J$. A group of rows
with the same pair coordinates can be stored as a matrix,
with its Euclidean vector norm equal to the Frobenius norm.
Multiplication of such a matrix on the right by a pair block
has the bound \eqref{eq:round} with the Frobenius norm on
the vector side. This follows by applying the dot-product
bound entrywise, then using $\norm{AB}_{\rm F}\le
\norm A_{\rm F}\norm B$. Unused zero entries of the stored
vector can be discarded. Finally, the error from the argument
of the quadratic form is at most
\[
 \norm J\, e\left(2\sqrt{\tbinom{s}{2}}\norm v+e\right).
\]

\paragraph{Replay.}
The loop checks were run on one CPU thread per process using Python
3.13.5, NumPy 2.1.3, SciPy 1.15.3, gmpy2 2.2.1 and Numba 0.61.0.
The archived replay ran all twenty-six jobs with the supplied
driver, which recomputes the comparisons without saved matrices.
Reproduction requires the certified signs. Different machines
may produce different witnesses. A failed assertion means that the run has not
certified the result.

\section{Geometric bounds for the quadratic weight}\label{app:geometry}

\subsection{The pair polynomial and its Fourier transform}

Use $r_i,d_{ij},S,V$ as in Section~\ref{sec:many}.
To get a positive coefficient here we allow signs in a radial
polynomial. Positivity of its Fourier transform in the logarithm
of the radius will control the sum over all pairs.

For radii $r,s>0$ let $v=4rs/(r+s)^2$ and let $z$ be the cosine
of the angle between the directions. With $y=(1+z)/2$ and
Legendre polynomials $P_\ell$, use the pair inequality
\begin{align}
 \frac{r^2+s^2}{(r+s)|x-x'|}
 &=\frac{1-v/2}{\sqrt{1-vy}}\ge B(v,y),\label{eq:pairpoly}\\
 B(v,y)&=0.822816+10^{-6}\sum_{\ell,j=1}^4
                    C_{\ell j}v^jP_\ell(2y-1),\notag\\
 C&=\begin{pmatrix}
 -424576&1605514&-931665&251107\\
 -271280&601414&-84108&6773\\
 -112389&276001&-78127&11804\\
 -12041&59050&-34165&9169
 \end{pmatrix}.\notag
\end{align}
Here $x,x'$ are the points with radii $r,s$. The polynomial
$(1-v/2)^2-(1-vy)B(v,y)^2$ is nonnegative on the unit square,
as verified below.

For each row of $C$ the kernel
$(r+s)\sum_j C_{\ell j}v^j$ is positive semidefinite. Indeed, put
$t=(\log r-\log s)/2$. The kernel is $2\sqrt{rs}$ times
$\sum_j C_{\ell j}(\cosh t)^{1-2j}$. The Fourier transform of
$(\cosh t)^{-p}$ for $p>0$ is
\[
 2^{p-1}\frac{|\Gamma((p+\mathrm i w)/2)|^2}{\Gamma(p)}
\]
by the beta integral. Thus it suffices to check the cubics
\[
 \sum_{j=1}^4 C_{\ell j}\prod_{i=1}^{j-1}
 \frac{(2i-1)^2+w^2}{(2i-1)(2i)}\ge0
\]
in $w^2\ge0$. Fourier inversion proves the kernel assertion.
Multiplying by $P_\ell(z)$ preserves positivity by the addition
theorem. Summing over distinct pairs therefore loses at most
half the sum of the diagonal values. Since
$\sum_{\ell,j}C_{\ell j}=872481$, this proves \eqref{eq:manygeo}.

\paragraph{Polynomial checks.}
For the cubics set $w^2=u/(1-u)$ and multiply by $(1-u)^3$.
For these four polynomials and the one in \eqref{eq:pairpoly}
after squaring, \code{many.py} checks nonnegativity by Bernstein
coefficients and subdivision. In degree $m$ the monomial $x^i$
has coefficients $\binom{k}{i}/\binom{m}{i}$, $0\le k\le m$.
Average adjacent entries repeatedly, retaining the two outer
edges of the resulting triangle to halve the interval.
For the bivariate test alternate the two axes. On every final
interval or rectangle all coefficients are nonnegative. The
four univariate tests use respectively $13,11,12,10$ intervals
and the bivariate test uses $74$ rectangles.

\subsection{A bound for arbitrary charges}\label{sec:anyz}

The logarithmic coordinate also gives a way to use a bound on
the geometry of $n$ points without a growing error in the
electron count. Put
\[
 b_n=\inf\frac{V}{S},
\]
where the infimum is over distinct points in three dimensions
with $S>0$. Sending one point far away shows $b_n\le n-1$.

\begin{proposition}\label{prop:arbitrary}
If $H_n$ has a ground state and $n\ge13$, then
\begin{equation}\label{eq:expgeo}
 Z>b_n-3 n^{3/2}\exp(2-n).
\end{equation}
For every real $Z\ge9$ a ground state with any number $n$ of
electrons satisfies
\begin{equation}\label{eq:upperlines}
 n<1+\frac{Z+B+0.0024}{A}
\end{equation}
for each row of the following table.
\begin{center}
\begin{tabular}{@{}rrcrr@{}}
\toprule
$10^9 A$ & $10^9 B$ & Degrees $(L,J)$ & Intervals & Rectangles\\
\midrule
823051021 & 875171067 & $(6,5)$ & 49 & 174\\
830197082 & 1000884512 & $(9,6)$ & 72 & 170\\
840317558 & 1338297788 & $(8,5)$ & 74 & 232\\
848776976 & 1735842870 & $(10,6)$ & 79 & 145\\
852542641 & 2049982900 & $(12,6)$ & 81 & 110\\
854420556 & 2354381952 & $(12,6)$ & 106 & 208\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}
Suppose $b_n-Z\ge\delta_n=3n^{3/2}\exp(2-n)$.
Use the logarithmic radius argument of Section~\ref{sec:many} with $n^{-3}$ in place of $1/500$.
Since $Z<n$, the sum of the first $n$ levels in the logarithmic
coordinate is bounded above by
\[
 3n/8+(n+26)/(18n).
\]
The new potential is $1/(8n^3r^2)+\delta_n r$. With Neumann
boundaries at $1/(3n^{3/2})$ and $1/\delta_n$, the exterior
potentials are at least one. The central interval has length
$n-2$ in $\log r$. As above, the sum is at least
\[
 n-2\sum_{j=0}^\infty
   \left(1-\frac{\pi^2 j^2}{2(n-2)^2}\right)_+ .
\]
For $13\le n\le50$, substituting $9.8$ for $\pi^2$ and summing
through $j=n-1$ already gives a contradiction. For larger $n$
bound the sum starting at $j=1$ by the integral starting at
zero. The loss including both spins is then at most
\[
 2+\frac{4\sqrt2}{3\pi}(n-2)<2+0.601(n-2).
\]
Subtracting this from $n$ leaves more than $3n/8+1/6$.
This proves \eqref{eq:expgeo}.

For each row we prove $b_n\ge(n-1)A-B$ by the pair polynomial
argument in \eqref{eq:pairpoly}. Use constant term $A$, rows
$\ell=0,\ldots,L$ and columns $j=1,\ldots,J$, with coefficients
given in units of $10^{-9}$ in \code{geometry.py}. The constant
spherical harmonic is allowed, since its angular kernel is
identically one. The sum of the coefficients other than the
separate constant $A$ is $B$. Apply the same Bernstein test to
the square difference and to the $L+1$ spectral polynomials,
now of degree at most $J-1$ after multiplying by $(1-u)^{J-1}$.
The last columns count the terminal intervals over all spectral
polynomials and the rectangles in the square test.
The program checks these inequalities and the sums for
$13\le n\le50$ with integer and rational arithmetic.

For $n\ge13$ we have $\delta_n\le\delta_{13}<0.0024$, using
the exponential series through degree 31 at 11. This proves
\eqref{eq:upperlines}. For $n<13$ that bound follows by
substitution of $Z=9$ in its right side.
\end{proof}

For illustration, taking the best row in \eqref{eq:upperlines}
gives the following upper bounds for point nuclei.
\begin{center}
\begin{tabular}{@{}lrrrrrrrrr@{}}
\toprule
$Z$ &10&13&18&26&36&54&79&92&118\\
Bound on $n$ &14&17&23&33&45&66&96&111&141\\
\bottomrule
\end{tabular}
\end{center}
These bounds address finite charges. For sufficiently large
$Z$ the smaller leading coefficient in \cite{HPS} gives a
better estimate, even before using the uniform result
of \cite{OAI}.

\section{Nuclear size and recoil}\label{sec:nucleus}

Two averages let us treat a small distribution of nuclear
charge. For a lower bound, translate the entire point-nucleus
inequality to each charge location and average. For an upper
bound, rotate the trial vector and average over its orientations.
In the exclusion proof we will also translate the radial
multiplier. This last step controls the effect of the charge
distribution on the motion of a distant electron.

Let $\mu$ be a probability measure supported on $|y|\le R_0$,
where $R_0=10^{-4}$ bohr. Replace the nuclear potential by
\[
 V_\mu(x)=-Z\int\frac{\dd\mu(y)}{|x-y|}.
\]
Allow the charge distribution to translate rigidly with mass
$M$ in electron masses. In coordinates relative to its center,
after separating center-of-mass motion, the internal Hamiltonian is
\begin{equation}\label{eq:recoil}
 H_n(\mu,M)=\sum_i\big(p_i^2/2+V_\mu(x_i)\big)+\sum_{i<j}w_{ij}
       +\frac1{2M}\Big(\sum_i p_i\Big)^2,\qquad p_i=-\mathrm i\nabla_i .
\end{equation}
The last term is zero at $M=\infty$. Write $E_n(\mu,M)$ for the
bottom of the internal spectrum.

\begin{theorem}\label{thm:spread}
For any such $\mu$ and $M=\infty$ we have
$E_{Z+1}(\mu,M)<U_0$ in all five elements and \eqref{eq:main}
with the same constants in the four indicated there.
For $M\ge20000$ we have
\[
 E_{Z+1}(\mu,M)<U_M<L\le E_Z(\mu,M)
\]
in the following cases.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Element & $U_M$ & $L$ & $L-U_M$\\
\midrule
Carbon & $-37.8845$ & $-37.876$ & $0.0085$\\
Oxygen & $-75.1072$ & $-75.103$ & $0.0042$\\
Fluorine & $-99.8440$ & $-99.8139$ & $0.0301$\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

We prove the exclusion results below. The model in
\eqref{eq:recoil} has no internal degrees of freedom of the
charge distribution.

\begin{proof}
The neutral point lower bound survives translation of the
nucleus. Average these translated operator inequalities against
$\mu$ and use nonnegativity of the recoil term to get
$H_Z(\mu,M)\ge L$. For an upper bound, average the energy of a
trial state over joint spatial rotations of its electrons.
Only the potential changes. By Newton's theorem the averaged
potential lies between
\[
 -Z/r \quad\text{and}\quad -Z/\max(r,R_0).
\]
Thus at least one orientation does as well as an upper bound
computed with the outer spherical shell. Recoil is largest at
the smallest allowed mass. The trial checks below use that mass
for the three moving ions, and infinite mass for the original
five comparisons. By the cluster form of HVZ \cite[Theorem XIII.17]{RS},
the threshold is again $E_{n-1}(\mu,M)$.
Indeed the center separates in every cluster containing the
nucleus, every cluster of electrons alone has nonnegative
energy, and electrons can be added at infinity. These pair
potentials are sums of an $L^2$ function and a bounded function
vanishing at infinity, by the corresponding decomposition of the
Coulomb potential and averaging.

In particular, the spectator comparison used for removal and
the $H^2$ regularity of eigenfunctions extend to this setting.

\paragraph{Trial checks for a spherical shell.}
Use \eqref{eq:trial} with the same vectors as before. The
one-electron increment in the potential is
$Z(1/r-1/R_0)_+$. It is nonnegative. In each radial matrix for
this increment replace $\ee^{-x}$ by $1$, an increase in
quadratic form. Thus with $a=bR_0$ the additional moment for
a monomial $x^q$ in the product of two radial polynomials is
\[
 Zb\int_0^a x^q(1/x-1/a)\dd x
    =\frac{Zb a^q}{q(q+1)},\qquad q\ge2.
\]
The integration in \code{nucleus.py} is rational. The new
operator on this finite space has norm at most twice that of
the compression of $Z/r$, since $\exp(a)<2$. The same rounding
unit and error bound as for the one-body energy suffice.

\paragraph{Trial checks for recoil.}
Add the kinetic matrix divided by $M$ to the one-electron
operator. Add $p_1\cdot p_2/M$ to the pair interaction. For
two radial orbitals with angular momenta $a,c$, write
\[
 D_{ac}=b\int_0^\infty
 \phi_a(x)\left(\partial_x+\frac{c(c+1)-a(a+1)}{2x}\right)\phi_c(x)\dd x .
\]
Here $\phi_a,\phi_c$ include the radial rotations. The matrix
of $\nabla$ is $D_{ac}$ times the angular matrix of the unit
vector $e=\mathbf x/|\mathbf x|$ in spatial coordinates. Indeed, applying
the spherical Laplacian to $eY_c$ expresses the spherical
gradient of $Y_c$ as
$(\Delta_{S^2}(eY_c)+(c(c+1)+2)eY_c)/2$. The extra unit in the
angular coefficient cancels the derivative of $1/r$ in the reduced radial
convention. Only $|a-c|=1$ occurs. Consequently, before
antisymmetrization, the product of the two radial matrices
for $p_1\cdot p_2$ has coefficient $-\omega^{\lambda 1}_{ab,cd}$
in the notation of Appendix~\ref{app:integrals}.

The derivative moments reduce to factorials. We check
$D_{ac}=-D_{ca}^*$ and a bound $2^9$ for the entries rounded
at unit $2^{-160}$. The rotation error in each radial derivative
entry is less than $2^{-119}$ by the gradient bound in
Appendix~\ref{app:errors}. For this estimate the radial derivative norm is at most
$2^8$. For $c\ge1$ the coefficient of $1/x$ is at most
$c+1$ in magnitude, so the centrifugal term gives a bound
of $2^9$ for the corresponding norm after rescaling. For
$c=0$ the half-line Hardy inequality gives the same bound. Thus rounding the two-coordinate matrix to units
$2^{-34}$ and allowing a full unit per entry suffices. The
additional terms enter $J$ in \eqref{eq:trial} before the same
certified evaluation. At infinite mass we again check the
five shifts by $U_0$. The three tests with recoil use the
outer shell as well, now shifting by $U_M$. All eight tests
give upper bounds below $-0.00004$ on the shifted forms.
This proves the theorem.
\end{proof}

\subsection{A lower bound on the recoil of neutral boron}\label{sec:boronmass}

For boron, dropping the positive recoil term from the neutral
atom would leave a gap of just $0.00005$ at $M=18000$. A
commutator lets us retain most of the gap found at infinite
mass. It requires no further Coulomb integrals.

\begin{lemma}\label{lem:recoil}
For a finite-rank one-body projection $A$ onto orbitals in
$H^1$, let $F_i=AF_i A$ be Hermitian for $1\le i\le3$ and let
$\partial_i$ denote the corresponding Cartesian derivative.
Put $B=1-A$ and
\[
 J=\sum_i\partial_i F_i,\quad
 K=\sum_i\big([F_i,\partial_i]-F_i^2\big),\qquad
 K_\eta=AKA-\eta^{-1}J^*BJ .
\]
For any particle number and $\eta>0$,
\begin{equation}\label{eq:recoilcost}
 \Big(\sum_a p_a\Big)^2\ge
 d\Gamma(K_\eta-\eta B)-2\sum_{a<b}\sum_i F_i^{(a)}F_i^{(b)} .
\end{equation}
\end{lemma}
\begin{proof}
Expand the squared norm of $d\Gamma(\partial_i-F_i)\Psi$,
sum in $i$, and integrate by parts. This gives the right
side with $K$ in place of $K_\eta-\eta B$. Operators
on distinct labels commute. Since $BKB=0$ and
$BKA=-BJ$, completing the square on $B$ gives
$K\ge K_\eta-\eta B$.
\end{proof}

For the test B5 take $\eta=600$. On the retained orbitals the
angular coefficients of $F_i$ are those of multiplication by
$e_i=x_i/|x|$. Its only radial blocks are $G$ from $s$ to $p$
and $G^*$ from $p$ to $s$. Use the first two columns of
$D=D_{10}$ from the recoil calculation, rounded to multiples
of $2^{-24}$, with all other columns zero. These dyadic numbers
define $G$ exactly. Let $T_s,T_p$ be the compressions of $p^2/2$
in the two retained radial spaces. The nonzero blocks of $K_\eta$ are
\begin{align*}
 K_{\eta,s}
 &=G^*D+D^*G-G^*G-\eta^{-1}G^*(2T_p-DD^*)G,\\
 K_{\eta,p}
 &=-\tfrac13(GD^*+DG^*+GG^*)
   -(9\eta)^{-1}G(2T_s-D^*D)G^* .
\end{align*}
Indeed the angular contractions through $p$ and through $s$
are $1$ and $1/3$, respectively, since $\sum_i e_i^2=1$
and the spherical averages of $e_i e_j$ are $\delta_{ij}/3$.
The contraction in $J$ preserves angular momentum.
For a reduced radial function $v$ the squared norms of
$b(\partial_x+1/x)v$ in the $p$ channel and
$b(\partial_x-1/x)v$ in the $s$ channel equal the respective
forms of $2T_p$ and $2T_s$, by integration by parts. Subtracting
the retained squared norms gives the two terms with $\eta^{-1}$.
The pair term uses $\omega^{\lambda 1}_{ab,cd}$ with the radial
blocks of $F_i$.

\begin{proposition}\label{prop:boronmass}
For every $\mu$ as in Theorem~\ref{thm:spread}, at $Z=5$
and $M=18000$ we have
\[
 E_6(\mu,M)<-24.65935<-24.65805\le E_5(\mu,M).
\]
For every $M\ge18000$ the affinity is greater than $0.00130$.
\end{proposition}
\begin{proof}
In B5, after the pair tests, apply \eqref{eq:recoilcost}
divided by $2M$. Add $K_\eta/(2M)$ to $u_j$ and
$-\sum_i F_i\otimes F_i/M$ to $W_j$. Increase $D_{r,j}$
by $r\eta/(2M)$. The code \code{boron_mass.py} uses units
$2^{-42}$ for $D$, and $2^{-40}$ for $2T_s,2T_p$ and the
unscaled pair products. One unit per entry suffices by the
same estimates as for the trial with recoil. The program
takes a concrete lower matrix for the modified pair operator
using the error bound in Appendix~\ref{app:errors}. The
tests \eqref{eq:finite} pass for $0\le r\le5$ with
$E_*=-24.65805$. As before we may translate and average the
neutral lower bound. The B trial with the outer shell and
recoil gives the upper bound.

For interpolation use the same trial vector for the outer
shell at both endpoints. Its energy is affine in $1/M$.
The lower bound for the neutral Hamiltonian also interpolates
by linearity of forms. The endpoint differences at $M=18000$
and $M=\infty$ are $0.00130$ and $0.00145$, respectively.
Rotation averaging gives the stated result for arbitrary $\mu$.
\end{proof}

\subsection{Removing an electron when the nucleus can move}

The cross terms of the last square in \eqref{eq:recoil} couple
an electron to the spectators even at large distances. We give
a criterion for the exclusion proof to persist. The improved
upper bound needed in this criterion concerns only a trial
state. The lower bounds in Proposition~\ref{prop:tests}
require no change.

\begin{proposition}\label{prop:moving}
Let $\mu$ be as in Theorem~\ref{thm:spread} and $M\ge15000$,
including $M=\infty$. At any of the five
charges of Proposition~\ref{prop:tests}, suppose
\begin{equation}\label{eq:movetrial}
 E_{Z+1}(\mu,M)<U-10/M-0.0003 .
\end{equation}
Then $H_n(\mu,M)$ has no ground state for any $n\ge Z+2$,
with the exception of the untested $n=9$ at $Z=7$.
For $Z\ne7$, if in addition the first attachment binds, the
corresponding maximum is $Z+1$.
\end{proposition}

\begin{proof}
Write $H_n^M=H_n(\mu,M)$. Let $y,w$ be independent points
with law $\mu$. An overbar denotes averaging over the
locations indicated by the subscripts. The distance from the
selected electron to $y$ is $r_y=|x_i-y|$. We have
$|r_y-r_w|\le h=2R_0$. If $\mathcal G$ denotes either of
the perturbations added to $H_n$ in \eqref{eq:boost}
and \eqref{eq:twelve}, then
\begin{equation}\label{eq:avgboost}
 H_n^M+\overline{\mathcal G_y}\ge U .
\end{equation}
The subscript translates \emph{every} electron coordinate
in the perturbation to the origin $y$. This is the average
of the translated operator inequalities, with recoil added.

\paragraph{The multiplier with recoil.}
Assume a ground state of energy $E$
at one of the excluded counts. As before $m=n-1$ and $H_m^M\ge E$
on the spectators. For electron $i$ let $V_i$ be the sum of
its nuclear attraction and its repulsions. We claim
\begin{equation}\label{eq:unit}
 H_n^M-E\ge \tfrac12 p_i^2+V_i+(1-\varepsilon)(H_m^M-E),
 \qquad \varepsilon=\frac{m}{M+m}.
\end{equation}
The inequality holds on the space antisymmetric in the $m$
spectators. In the Fourier variable $\xi$ of electron $i$ the
difference of the two sides is
\[
 \varepsilon(H_m^M-E)+\xi\cdot\sum_{j\ne i}p_j/M+|\xi|^2/(2M).
\]
This is $\varepsilon(H_m^M-E)$ with each spectator momentum
translated by $\xi/m$. The simultaneous translation is unitary
and preserves spectator antisymmetry.

Let $v=\chi_L\Psi$ with the permutation invariant cutoff of
\eqref{eq:quad}. Take $f=f(r_y)\ge0$ with $\sqrt f$ Lipschitz,
vanishing at $r_y=0$. Then
\begin{align}
 o(1) &=
 \re\av{fv,(H_n^M-E)v}\notag\\
 &\ge\re\av{fv,(\tfrac12p_i^2+V_i+(1-\varepsilon)(H_m^M-E))v}
  -\frac1{2M}\int |(\sqrt f)'|^2 |v|^2 .
 \label{eq:movingtest}
\end{align}
For the first line test with $\chi_L^2 f\Psi$. The difference
consists of terms bounded by a constant times
$f|\nabla\chi_L|^2+|\nabla f||\nabla\chi_L|$ on the transition
region against $|\Psi|^2$, so tends to zero. For the second
line apply \eqref{eq:unit} to $\sqrt f\,v$. In returning the
factor $f$ to one side the derivative costs of $p_i^2/2$
cancel, leaving only the term shown. All such identities are
form identities. Local integrations by parts also follow from
$H^2$ regularity by ellipticity and the Coulomb bound.

\paragraph{Four or more extra electrons.}
Take $f=r_y^2$ and include recoil in $T$. Put $q_*=1-4ZR_0$.
The dilation identity about the origin gives
\[
 2T+W= Z\sum_i\left\langle
  \overline{\frac{x_i\cdot(x_i-y)}{|x_i-y|^3}}
 \right\rangle \le 2Z\sqrt{D_n T}+8ZR_0 T .
\]
Use hydrogenic filling at each center on the $1/r_y$ term,
and Hardy's inequality on $R_0/r_y^2$. To justify the identity,
first differentiate the potential integral for a smooth
compactly supported density. The distributional first
derivatives of the Coulomb potential are locally integrable.
For dilations in a compact neighborhood of one, the forms
of the derivatives are uniformly bounded on $H^1$, also
uniformly in $y$, by the same Hardy inequality. Approximation
in $H^1$ thus gives the derivative identity for the ground
state. Minimizing under dilations, including the quadratic
recoil term, proves the displayed equality. We obtain
\[
 T\le Z^2D_n/q_*^2,\qquad W\le Z^2D_n/(2q_*).
\]

Use \eqref{eq:quad} about $y$, then average. The extra cost
in the attraction per electron, before the factor $Z$, is
\[
 \overline{r_y^2/r_w-r_y}
  =\tfrac12\overline{(r_y-r_w)^2(1/r_y+1/r_w)}
  \le h^2\overline{1/r_y}.
\]
For the sum, using $|v|\le|\Psi|$, the cost is bounded by
$2h^2Z^2D_n/q_*<n/200000$, since $D_n\le n/2$.
Recoil in \eqref{eq:movingtest} costs another $n/(2M)$.
The geometric bound holds about every $y$. Also
$\sum_{i<j}d_{ij}\le(n-1)\overline{S_y}$, and the spectral
test in logarithmic radius has the same lower sum at every
center. Thus in both arguments of Section~\ref{sec:many}
replace $3/8$ by $3/8+1/30000+1/200000$ and use the new
bounds on $T,W$ with $q_*$ decreased to $0.9964$.
The strict comparisons are checked in \code{many.py}.

\paragraph{Two or three extra electrons.}
For the stated $n=Z+2,Z+3$ cases use $f=r_y q(r_y)$. In the radial estimates
at center $y$ denote $r_y$ by $r$. First do the calculation
as if the selected nuclear term were $-Z/r$ and the
spectator projections in \eqref{eq:tilt} were translated to
$y$. We bound both errors below. Relative to
\eqref{eq:weighted}, the spectator term in $L_b(r)$ becomes
$(1-\varepsilon)r(H_m^M-E)$. The estimates \eqref{eq:affine}
still hold. In the proof of Lemma~\ref{lem:direction} replace
$F,a$ by $(1-\varepsilon)F,(1-\varepsilon)a$ and retain the
energy surplus. The change on the right of \eqref{eq:pay}
is at least
\[
 (1-\varepsilon)\frac a d(U-E)
 -\varepsilon\frac a d(md+4k-\Delta)
 \ge 0.0003(1-\varepsilon)a/d .
\]
Indeed $2\Tr F\le(10+4k/d)a$ and
$m(md+4k-\Delta)\le10$ in every row. In fluorine with
$n=11$ apply the same scaling to the lower bound on the
primary contribution in \eqref{eq:G11}, keeping
$m\beta-Z$ fixed. Here $a=6d=0.5946$ and the full primary
contribution $0.842+9-10\beta$ is below $10a$. This again
gives $\nu=0.239$. For \eqref{eq:twelve} one simply discards
the spectator energy as before.

We now bound the last term in \eqref{eq:movingtest}. For
\eqref{eq:twelve} use the same $q$ as in \eqref{eq:gj}.
Then $|(\sqrt f)'|^2\le25\lambda/(8R)<5/6$ by differentiation.
For the other rows a single step has a discontinuity, so we
must combine the steps \emph{before} testing. We will use
\[
 q(r)=\int_R^r\frac{2B(s)}s\dd s\quad (r\ge R),\qquad
 q(r)=0\quad (r<R).
\]
In the five open-shell rows needed here take $B$ from \eqref{eq:envelope}
and continue by $B(s)=sB(T)/T$ on $s\ge T$. For these additional
steps use $b_J=T$ and $p_J$. Then
\[
 (2p_J(s)-1)B(s)/s-B'(s)\ge p_0
\]
by \eqref{eq:envelope}. Moreover $B'\le1/3$ throughout.
To check this in a cell, use the same endpoint series as
in \eqref{eq:envelope}, now rounding up at $2^{-70}$ with
an upper estimate of the remainder contribution. The two upper
endpoints bound $B$ on the cell by monotonicity. Use their
maximum times $\max(\lambda_i,0)$ minus $g_n(b_i)$ for $B'$.
The script checks these bounds and $B(T)\le3$.

In fluorine with eleven electrons, let $\widetilde g$ be
\eqref{eq:gF} with $0.02$ decreased just enough that
$\int_R^\infty \widetilde g a=0$. This is possible by the
strict integral comparison proved there. Thus $\widetilde g\ge g$.
Set
\[
 B(s)=\frac{1}{a(s)}\int_s^\infty\widetilde g(t)a(t)\dd t,
 \qquad \lambda(s)=-a'(s)/a(s).
\]
Then $B(R)=0$, $B\ge0$ by the single sign change and
$\lambda B-B'=\widetilde g$. Also $B'\le1/3$. Indeed with
$z=\sqrt{32\nu s}>6$ the integration by parts bound for
$\int_s^\infty a(t)\dd t/a(s)$ is at most $1.5\cdot2s/z$
and $\lambda(s)\le z/(2s)$. Thus
$B'\le1.5\cdot0.18+0.02$.

In all these cases $B(R)=0$ and $0\le B(s)\le s/3$. We have
$q(r)\le2r/3$ and
$r q(r)\ge2\int_R^r B(s)\dd s\ge3B(r)^2$ by the slope bound.
Consequently
\[
 |(\sqrt f)'|^2=\frac{q}{4r}+\frac Br+\frac{B^2}{rq}\le\frac56
\]
where $q>0$, which suffices for Lipschitz continuity across $R$.

\paragraph{The displacement errors.}
We have $0\le q'\le2/3$ and $0\le q(r)\le2r/3$ for all our
choices, including \eqref{eq:gj}. Interchanging $y,w$ gives
\[
 Z\overline{q(r_y)(r_y/r_w-1)}
 =\tfrac Z2\overline{(r_y-r_w)
       (q(r_y)/r_w-q(r_w)/r_y)} \le 5\cdot10^{-8}.
\]
Indeed, if either multiplier is nonzero both radii are at
least $5$. The second factor is then bounded in modulus by
$4h/15$. This controls the nuclear error per selected electron.

For \eqref{eq:twelve} this is the only displacement error. In
the other comparisons set
\[
 S_y=d\Gamma_m(dP_y+kP_{s,y}).
\]
In the translated version of \eqref{eq:tilt} the two occupation
terms together are $md+4k-S_y$. Averaging thus gives the
spectator bound with $\overline{S_w}$ in place of $S_y$. We first show that
\begin{equation}\label{eq:displace}
 \|S_y-S_w\|\le 0.00075.
\end{equation}
The gradient norms of the first two $s$ orbitals and of a
$p$ orbital are at most $9,3,3$ in order. The check in
\code{spread.py} uses twice the kinetic diagonal entries in
\code{one} at zero charge, with slack $2^{-60}$ for rounding. This suffices by the
moment error bounds of Appendix~\ref{app:errors}.
For a unit orbital $\phi$ the difference of its two translated
rank-one projections has at most one positive and one negative
eigenvalue. Their moduli are at most
$h\|\partial_e\phi\|$, where $e$ is the displacement direction,
by the norm bound on the difference of the orbitals.
The same bound holds for the occupation difference by the
exclusion principle. The squared directional derivative norm
of an $s$ orbital is one third its squared gradient norm.
The same equality holds after summation over the three $p$
orbitals by rotation invariance. Cauchy--Schwarz and both
spins therefore give
\[
 \|S_y-S_w\|\le
 \frac{2h}{\sqrt3}\big(12(d+k)+9d\big)<0.00075.
\]

To reduce this first-order error, use that the same centers
enter the radial test and the spectator bound. For a step
starting at $s$ write
\[
 A_y(s)=\Id_{\{r_y\ge s\}}\,a(b/r_y)/d,
 \qquad
 D_y=\int_R^\infty q'(s)A_y(s)\dd s .
\]
Here $b$ is the left endpoint of the cell of $s$, or $T$
for $s\ge T$. For fluorine take $A_y(s)=6\Id_{\{r_y\ge s\}}$.
In all cases $0\le A_y(s)\le30$. At a fixed $b$ the ratio of any two positive
values is at most two. The job \code{spread} checks
this by comparing the largest and smallest of the sixteen
endpoint values of $a$ in \code{flux.py} before interpolation.
Thus when both are positive
$|A_y-A_w|\le(A_y+A_w)/3$. Only the steps between $r_y$
and $r_w$ can have just one positive coefficient. It follows
that
\[
 |D_y-D_w|\le (D_y+D_w)/3+20h .
\]
At fixed position of electron $i$, the error on the spectators
after summing the steps, apart from the factor $1-\varepsilon$,
is bounded by
\begin{align*}
 \left\|\overline{D_y(S_y-S_w)}\right\|
 &=\tfrac12\left\|\overline{(D_y-D_w)(S_y-S_w)}\right\|\\
 &\le0.00025\,\overline{D_y}+0.0000015 .
\end{align*}
The first term is covered by the retained surplus
$0.0003\,\overline{D_y}$. It is essential here that the estimate
is made at fixed Cartesian position of the selected electron,
so that the two translated operators act on exactly the same
spectator space.

\paragraph{Conclusion of the test.}
Apply \eqref{eq:movingtest}, summing over $i$ and averaging
over the centers. In its first
term decompose $q$ into the indicated steps. For each step
use the pair inequality with its own $b_i$, and complete the
radial square exactly as in \eqref{eq:drift}. All steps act on
the same compactly supported $v$. In particular there is no
boundary term at infinity. For each center, after multiplication by $2/n$ the flux
terms give $\int B(W'+\lambda W)$ with $W$ formed from
$v$, using the lower rate in each cell or $-a'/a$ for fluorine. This is at least $\int g_n W$
by integration by parts. The square terms give at least the
form \eqref{eq:defR} on $v$ where applicable. Thus
\[
 \av{v,\overline{\mathcal G_y}v}
 \le 5n/(6M)+2n(0.0000015+0.00000005)+o(1) .
\] Here the case of
\eqref{eq:twelve} follows directly with its continuous $q$, since the estimate
before dividing by two there contains $2g_j^{(Z)}$.
Send $L$ to infinity, using convergence in the form domain.
The translated perturbations have a common $H^1$ form bound,
since translations are isometries of that space. Since
$n\le12$, the resulting upper bound is less than $10/M+0.0003$.
This contradicts \eqref{eq:avgboost} and \eqref{eq:movetrial}.
\end{proof}

\begin{corollary}\label{cor:moving}
For any nuclear distribution supported on $|y|\le R_0$, the exclusion
of $n\ge Z+2$ ($n\ge10$ in nitrogen) holds for $M\ge M_*$ with the following
thresholds in electron masses.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Element & B & C & N & O & F\\ \midrule
$M_*$ &18000&21000&25000&29000&34000\\
\bottomrule
\end{tabular}
\end{center}
For boron, carbon, oxygen and fluorine the maximum counts are unchanged.
\end{corollary}

\begin{proof}
The last trial check in each element includes both the outer
shell and recoil at $M_*$. With the shift $U-10/M_*-0.0003$ it gives
a form value below $-0.00001$. In boron we use the smaller
shift $-24.65935$ instead. For larger masses the operator
decreases and the threshold in \eqref{eq:movetrial} increases.
Apply Propositions~\ref{prop:boronmass} and~\ref{prop:moving}.
For carbon, oxygen and fluorine the upper shifts at $M_*$
are also below $L$, which survives recoil and averaging.
\end{proof}

\section*{Data, code and provenance}
\markboth{Data, code and references}{}
\pdfbookmark[1]{Data, code and provenance}{p-data}
The \code{anc/python} directory contains all inputs and programs for
Section~\ref{sec:replay}. The \code{anc/data} directory contains the run logs,
the integer orbital data and tables of the results. See
\code{anc/README.txt} for a quick check and a full replay.
The radial trial spaces and the treatment
of omitted orbitals build on earlier project calculations
\cite{Nov,Dec}.

\paragraph{Use of generative AI.}
OpenAI Codex helped design the estimates, derive and revise proofs,
write and test the verification programs, and prepare the manuscript.
The computations assume the arithmetic model of Appendix~\ref{app:errors}.
The analysis and code await independent review.

\pdfbookmark[1]{References}{p-bib}

\end{document}